\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[dvipsnames]{xcolor}
\usepackage[letterpaper,left=1in,right=1in,top=1in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,enumitem}
\usepackage{tikz,float,needspace,placeins}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\definecolor{ink}{HTML}{1D4E89}
\definecolor{accent}{HTML}{B0413E}
\colorlet{inklight}{ink!13}
\colorlet{accentlight}{accent!16}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ForestGreen!75!black,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={All character-table row sums and almost all Kronecker coefficients are in \#P},pdfauthor={Verity Nwabuisi},pdfkeywords={Kronecker coefficients, plethysm, character-table row sums, symmetric-group characters, combinatorial interpretation, counting complexity, \#P}}
\usepackage[font=small,labelfont=sc,labelsep=period]{caption}
\tikzset{>=Stealth,every picture/.style={line cap=round,line join=round,line width=.5pt}}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}%
  {.35\baselineskip}{\normalfont\bfseries}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {.8\baselineskip plus .2\baselineskip minus .15\baselineskip}%
  {.2\baselineskip}{\normalfont\itshape}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {.45\baselineskip plus .15\baselineskip minus .1\baselineskip}{-.6em}{\normalfont\bfseries}}
\makeatother
\allowdisplaybreaks[2]
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{introthm}{Theorem}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem*{remark}{Remark}

\newcommand{\defn}[1]{\textcolor{ink}{\emph{#1}}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\sharpP}{\#\mathrm P}
\newcommand{\calP}{\mathcal P}
\newcommand{\calT}{\mathcal T}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calU}{\mathcal U}
\newcommand{\calW}{\mathcal W}
\newcommand{\eps}{\varepsilon}
\newcommand{\He}{\operatorname{He}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\uses}[1]{\par\noindent{\small\textcolor{ink}{\textsc{Uses.}}\enspace #1}\par\smallskip}
\title[Row sums and almost all Kronecker coefficients]{All character-table row sums and almost all\\ Kronecker coefficients are in $\sharpP$}
\author{Verity Nwabuisi}
\email{veritynwabuisi@gmail.com}
\date{December 2026. Version 2.}
\begin{document}
\raggedbottom
\begin{abstract}
We develop a general method that turns estimates for signed character sums into explicit combinatorial interpretations. With it we show that, in the unary model, every character-table row sum of a symmetric group is in $\sharpP$, as are almost all Kronecker coefficients and almost all plethysm coefficients of fixed inner degree at least three, with one rule for all outer labels. This refutes Pak's row-sum conjecture and proves the almost-all positivity conjecture of Pak and Panova; for staircases it gives both halves of the refined Saxl problem on a common density-one family. The same construction yields polynomial-time approximation of almost all Kronecker coefficients to relative error $\exp(-\Omega((\log n)^2))$, exact sampling, and reversible correspondences on pairs of standard Young tableaux. The main term behind the rules also gives the typical size: for three independent uniform partitions, $n!\,g(\lambda,\mu,\nu)/(f^\lambda f^\mu f^\nu)\to e^{6561/1000}$ in probability, the factor contributed by the classes of three-cycles.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
\subsection{The counting problem}
The hook-length formula \cite{FRT} counts standard Young tableaux, and the Littlewood--Richardson rule counts the tableaux that govern products of Schur functions. Both answer the same kind of question: a nonnegative integer is produced by an algebraic or representation-theoretic operation, and one asks for a finite set of combinatorial objects of which it is the cardinality. Three of Stanley's positivity problems \cite[Problems 9, 10 and 12]{Sta} ask for such sets for plethysm coefficients, Kronecker coefficients and character-table row sums.

Let $\calP_n$ be the set of partitions of $n$, $p(n)=|\calP_n|$, and let $S^\lambda$, $\chi^\lambda$ and $f^\lambda$ be the irreducible representation, character and dimension indexed by $\lambda\vdash n$. The three numbers are
\begin{equation}\label{eq:problems}
 R(\lambda)=\sum_{\rho\vdash n}\chi^\lambda(\rho),\qquad
 g(\lambda,\mu,\nu)=[S^\nu:S^\lambda\otimes S^\mu],\qquad
 a^\nu_{\alpha,\beta}=[s_\nu]\,s_\alpha[s_\beta],
\end{equation}
where $[U:V]$ is the multiplicity of $U$ in $V$ and $s_\alpha[s_\beta]$ is a plethysm of Schur functions. All three are nonnegative integers. The problem is to say what they count.

We use Pak's complexity-theoretic formulation \cite{IkP,Pak,IPP}. A function is in $\sharpP$ if it counts the polynomial-length witnesses accepted by a polynomial-time \defn{verifier}; such a description is a \defn{combinatorial interpretation}. Degrees are written in unary unless stated otherwise. On a polynomial-time decidable domain $\mathcal D$, membership in $\sharpP$ means that the function extended by zero outside $\mathcal D$ is in $\sharpP$.

Rules for Kronecker coefficients are known on structured families: hooks and two-row shapes \cite{Remmel,Rosas,Blasiak,LP,PPS}, and bounded Durfee rank \cite{CP26}. Such families become negligible as $n$ grows. Frobenius coordinates show that there are at most $(n+1)^{2\lfloor n^a\rfloor+1}$ partitions of Durfee size at most $n^a$, while $p(n)=\exp((\pi\sqrt{2/3}+o(1))\sqrt n)$ \cite{HRam}; so for fixed $a<1/2$ their fraction is exponentially small. Deciding whether a Kronecker coefficient vanishes is NP-hard, even in unary \cite{IMW}. We therefore ask:
\begin{quote}\itshape
Is there a single exact counting rule whose domain grows to contain almost all partition labels?\footnote{The almost-all viewpoint was suggested in part by almost-all approaches to universal questions, such as Tao's work on Collatz orbits \cite{Tao}.}
\end{quote}
We want one polynomial-time domain test and one verifier, valid on a Cartesian family of density tending to one, so that the rule also covers repeated and dependent choices of labels.

\begin{theorem}[Main theorem]\label{thm:main}
In the unary encoding model:
\begin{enumerate}[label=(\roman*)]
\item All character-table row sums of symmetric groups belong to $\sharpP$.
\item Almost all Kronecker coefficients belong to $\sharpP$. More precisely, there is a polynomial-time decidable family $\mathcal A_n\subseteq\calP_n$ (the family $\calA_{n,3}(a)$ of \eqref{intro:tame}), with $1-|\mathcal A_n|/p(n)\le\exp(-\Omega(n^{1/6}))$, on whose Cartesian cube a single positive counting rule works. Every coefficient in the cube is strictly positive for all sufficiently large $n$.
\item For each fixed partition $\beta$ of size $d\ge3$, almost all plethysm coefficients $a^\nu_{\alpha,\beta}$ belong to $\sharpP$: there is a polynomial-time decidable target family of density tending to one in $\calP_{dm}$ on which a single rule works simultaneously for every $\alpha\vdash m$. Every such coefficient is strictly positive for all sufficiently large $m$.
\end{enumerate}
\end{theorem}

Frumkin proved that row sums are positive \cite{Frumkin}; Roichman decomposed the conjugation representation further \cite{RoiConj}. Earlier counting results for row sums and their refinements are surveyed in \cite[\S8]{Pak}: Kraśkiewicz and Weyman's rule for the multiplicities of $S^\lambda$ in the induced characters of a cyclic group \cite{KW}, and Pak's observation that refined row sums are in $\sharpP$ for cycle types with distinct parts. Part~(i) refutes Pak's Conjecture~8.3 \cite{Pak} in the unary model. Part~(ii) proves the almost-all positivity conjecture of Pak and Panova \cite{PP}, with exact witnesses on a common Cartesian domain. In part~(iii) one target family serves every outer partition. Inner degree two already fails the corresponding statement, since $h_m[h_2]=\sum_{\gamma\vdash m}s_{2\gamma}$ \cite{Mac}.

\begin{remark}[Why all row sums, but only almost all Kronecker and plethysm coefficients]
Part~(i) covers every partition, while parts~(ii) and~(iii) cover almost all. Two differences explain this. First, the row sum is the case $k=1$ of \eqref{eq:ladder}, whose class weights are all $1$; its terms are integers, so only the cancellation barrier below arises. Second, row sums never vanish \cite{Frumkin}, and near a row or column the fixed points shared by the residual shapes always supply a positive main term (Section~\ref{sec:thin}). Kronecker and plethysm coefficients do vanish, and deciding whether a Kronecker coefficient vanishes is NP-hard even in unary \cite{IMW}. A rule produced by our method certifies positivity, since its main term exceeds all negative corrections, so its domain must avoid every zero; this is why it can only be almost all. Whether all Kronecker or plethysm coefficients are in $\sharpP$ is a different question, which our method does not address.
\end{remark}

\begin{remark}[Conventions]
Three conventions are used throughout. \emph{Unary}: the input partitions are written in unary, so ``polynomial time'' means polynomial in $n$; for partitions written in binary, Pak's Conjecture~8.3 remains open. \emph{Almost all}: densities refer to the uniform measure on $\calP_n$, or on $\calP_n^3$ for triples, unless Plancherel measure is named. \emph{Effective}: the domains are decidable and the verifiers explicit, but the thresholds ``for all sufficiently large $n$'' are not computed (Section~\ref{sec:effective}).
\end{remark}

\subsection{Signed expansions and reservation}\label{sec:whatcounted}
The three problems share one signed expansion. For $\rho=1^{m_1}2^{m_2}\cdots\vdash n$ put $z_\rho=\prod_j j^{m_j}m_j!$. Simultaneous conjugation of $k$ copies of $S_n$ (see also \cite{Sundaram}) gives
\begin{equation}\label{eq:ladder}
 M_k(\boldsymbol\lambda)=
 \left[\one:\mathbb C[S_n^k]\otimes\bigotimes_{i=1}^t S^{\lambda^{(i)}}\right]
 =\sum_{\rho\vdash n}z_\rho^{k-1}\prod_{i=1}^t\chi^{\lambda^{(i)}}(\rho).
\end{equation}
For $k=0$ the action is on a point. We call the $t$ factors $S^{\lambda^{(i)}}$ the \defn{layers} of the product. The row sum is the case $k=1,t=1$, and the Kronecker coefficient is $k=0,t=3$. For $k\ge2$ the identity class dominates. For $k=1$ the characters themselves must supply the dominance, and for $k=0$ the denominators $z_\rho$ must be reconciled as well. Plethysm has a similar expansion in which cycles on blocks induce cycles on their letters.

The Murnaghan--Nakayama rule supplies the signed objects, the ribbon tableaux, and two obstacles stand between such a signed sum and a set of objects that it counts. Figure~\ref{fig:ribboncomputation} shows both for shape $(2,2)$.
\begin{itemize}
\item The \defn{cancellation barrier}. The signed objects are far more numerous than their signed count, and positive and negative objects come with no natural pairing. In the row sum the negative tableau of type $3\,1$ must be matched with a positive tableau of another cycle type.
\item The \defn{rounding barrier}. For $k=0$ each class contributes a fraction of an object. In the Kronecker sum the terms $\tfrac13$ and $-\tfrac13$ cancel, but rounding each term down loses a unit of multiplicity, and the unit must be recovered without evaluating the whole sum.
\end{itemize}
The reservation principle below breaks the first barrier, and a local integral refinement on two coprime grids breaks the second.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=3.9mm,y=-3.9mm,font=\small]
\node at (3.00,-1.0) {$1^4$};
\begin{scope}[shift={(0.73,0)}]
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black,line width=.60pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black,line width=.60pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black,line width=.60pt] (1,1)--(2,1);
\draw[black,line width=.60pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$3$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$4$};
\node at (1,2.55) {$+$};\end{scope}
\begin{scope}[shift={(3.27,0)}]
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black,line width=.60pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black,line width=.60pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black,line width=.60pt] (1,1)--(2,1);
\draw[black,line width=.60pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$3$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$4$};
\node at (1,2.55) {$+$};\end{scope}
\node at (3.00,3.65) {$2$};\node at (3.00,4.75) {$24$};
\node at (9.80,-1.0) {$2\,1^2$};
\begin{scope}[shift={(7.53,0)}]
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black,line width=.60pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black,line width=.60pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black,line width=.60pt] (1,1)--(2,1);
\draw[black!42,line width=.25pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$3$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$3$};
\node at (1,2.55) {$+$};\end{scope}
\begin{scope}[shift={(10.08,0)}]
\fill[accentlight] (0,0) rectangle (2,2);
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black,line width=.60pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black,line width=.60pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black!42,line width=.25pt] (1,1)--(2,1);
\draw[black,line width=.60pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$3$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$3$};
\node at (1,2.55) {$\textcolor{accent}{-}$};\end{scope}
\node at (9.80,3.65) {$0$};\node at (9.80,4.75) {$4$};
\node at (16.60,-1.0) {$2^2$};
\begin{scope}[shift={(14.33,0)}]
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black!42,line width=.25pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black,line width=.60pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black,line width=.60pt] (1,1)--(2,1);
\draw[black!42,line width=.25pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$2$};
\node at (1,2.55) {$+$};\end{scope}
\begin{scope}[shift={(16.88,0)}]
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black,line width=.60pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black!42,line width=.25pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black!42,line width=.25pt] (1,1)--(2,1);
\draw[black,line width=.60pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$2$};
\node at (1,2.55) {$+$};\end{scope}
\node at (16.60,3.65) {$2$};\node at (16.60,4.75) {$8$};
\node at (23.40,-1.0) {$3\,1$};
\begin{scope}[shift={(22.40,0)}]
\fill[accentlight] (0,0) rectangle (2,2);
\draw[black,line width=.60pt] (0,0)--(1,0);
\draw[black,line width=.60pt] (0,0)--(0,1);
\draw[black,line width=.60pt] (1,0)--(2,0);
\draw[black,line width=.60pt] (1,0)--(1,1);
\draw[black,line width=.60pt] (2,0)--(2,1);
\draw[black,line width=.60pt] (0,1)--(1,1);
\draw[black,line width=.60pt] (0,1)--(0,2);
\draw[black,line width=.60pt] (0,2)--(1,2);
\draw[black!42,line width=.25pt] (1,1)--(2,1);
\draw[black!42,line width=.25pt] (1,1)--(1,2);
\draw[black,line width=.60pt] (1,2)--(2,2);
\draw[black,line width=.60pt] (2,1)--(2,2);
\node[inner sep=0pt,font=\footnotesize] at (0.5,0.5) {$1$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,0.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (0.5,1.5) {$2$};
\node[inner sep=0pt,font=\footnotesize] at (1.5,1.5) {$2$};
\node at (1,2.55) {$\textcolor{accent}{-}$};\end{scope}
\node at (23.40,3.65) {$-1$};\node at (23.40,4.75) {$3$};
\node at (30.20,-1.0) {$4$};
\node at (30.20,1) {$\varnothing$};
\node at (30.20,3.65) {$0$};\node at (30.20,4.75) {$4$};
\node[anchor=east] at (-.1,-1.0) {$\rho$};
\node[anchor=east] at (-.1,3.65) {$\chi$};
\node[anchor=east] at (-.1,4.75) {$z_\rho$};
\draw[line width=.35pt] (-.1,3.05)--(35.9,3.05);
\node[font=\footnotesize] at (34.7,-1.0) {Sum};
\draw[black!65,line width=.35pt] (32.6,3.05)--(32.6,7.55);
\node[anchor=east] at (-.1,6.05) {$\chi^3/z_\rho$};
\node[anchor=east] at (-.1,7.35) {$\lfloor\chi^3/z_\rho\rfloor$};
\draw[black!60,line width=.35pt] (-.1,5.35)--(35.9,5.35);
\foreach \x/\val/\flo in {3/{\frac13}/0,9.8/0/0,16.6/1/1,23.4/{-\frac13}/{\textcolor{accent}{-1}},30.2/0/0}{
 \node at (\x,6.05) {$\val$};
 \node at (\x,7.35) {$\flo$};
}
\node at (34.7,3.65) {$\boldsymbol{3}$};
\node at (34.7,6.05) {$\boldsymbol{1}$};
\node at (34.7,7.35) {$\boldsymbol{0}$};
\end{tikzpicture}
\caption{One set of signed objects, two counts. The ribbon tableaux of shape $(2,2)$, grouped by cycle type $\rho$; ribbons are added in nondecreasing order of length, and the negative tableaux are shaded. Their signed count is $\chi=\chi^{(2,2)}(\rho)$. Summing $\chi$ gives $R((2,2))=3$, and summing $\chi^3/z_\rho$ gives $g((2,2),(2,2),(2,2))=1$. Rounding each term down loses the one unit of multiplicity.}\label{fig:ribboncomputation}
\end{figure}

Both problems are handled by one \defn{reservation principle}. Suppose an integer is written as $M=h+\sum_i a_i$, where the \defn{main term} $h$ is a computable positive integer and the \defn{corrections} $a_i$ are integers with $-b_i\le a_i\le c_i$. If $\sum_i b_i\le h$, then
\begin{equation}\label{eq:reservation}
 M=\Bigl(h-\sum_i b_i\Bigr)+\sum_i(b_i+a_i).
\end{equation}
The right-hand side is a positive population: an initial interval of length $h-\sum_ib_i$, followed by a recognizable part of a block of length $b_i+c_i$ for each $i$. The verifier never evaluates the whole sum. Given a candidate, it locates its block and evaluates one correction. For rational expansions such as the Kronecker sum, two coprime cyclic grids turn the lost fractional parts into bounded integer \defn{carries} of the same kind (Section~\ref{sec:integer}). Character estimates supply the inequality $\sum_ib_i\le h$.

The witnesses can be taken to be tableaux. Every recognizable subset of an interval transfers to any family with efficient ranking (Lemma~\ref{host}), and the analysis shows that the intervals are short.

\begin{introthm}[Tableau witnesses]\label{thm:A}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every $\lambda\vdash n$, $R(\lambda)$ is the number of triples $(\rho,T,c)$ with $\rho\vdash n$, $T$ a standard Young tableau of shape $\lambda$ and $c\in\{0,1,2\}$ that pass a polynomial-time test.
\item Outside a set of $\lambda$ of uniform measure $\exp(-\Omega(n^{1/4}))$, $R(\lambda)$ is the number of fixed points of an explicit sign-reversing involution on the signed ribbon tableaux of shape $\lambda$, and every fixed point is positive.
\item For large $n$ and every triple in the cube of Theorem~\ref{thm:main}(ii), $g(\lambda,\mu,\nu)$ is the number of standard Young tableaux of the least-dimensional of the three shapes that pass a polynomial-time test.
\end{enumerate}
\end{introthm}
Part~(i) is Theorem~\ref{thm:rows} with Lemma~\ref{host}, since $R(\lambda)\le p(n)f^\lambda$. Part~(ii) is Theorem~\ref{directrow}, and part~(iii) is Corollary~\ref{tableaulabels}.

The rational multiplicities are controlled by the geometry of the diagrams. Let $L_\lambda=\max(\lambda_1,\lambda'_1)$ be the longest side, and let $E_l(\lambda)$ be the number of boxes of $\lambda$ outside the square $[l]^2$, where $l=\lceil n^{51/100}\rceil$. Unlike the longest side, the \defn{exterior area} $E_l$ measures how much of the diagram lies in long arms. Write $\mathsf N_\lambda=(g(\lambda,\alpha,\beta))_{\alpha,\beta\vdash n}$ for the \defn{tensoring matrix} of $\lambda$.

\Needspace{8\baselineskip}\begin{theorem}[Geometric counting]\label{thm:geometry}
There are absolute constants $c,c_0>0$ and a uniform positive counting rule for every entry $(\mathsf N_\lambda\mathsf N_\mu\mathsf N_\nu)_{\alpha,\beta}=[S^\beta:S^\lambda\otimes S^\mu\otimes S^\nu\otimes S^\alpha]$, $\alpha,\beta\vdash n$, whenever either
\[
 E_l(\lambda),E_l(\mu),E_l(\nu)\le cn^{2/3}
 \quad\text{or}\quad L_\lambda L_\mu L_\nu\le c_0 n^{5/3},
\]
for all sufficiently large $n$. All these entries are strictly positive. After reducing $c$, the multiplicities $g^\pm(\lambda,\nu)$ of $S^\nu$ in the symmetric and exterior squares of $S^\lambda$ are both positive and counted on the exterior-area square, with $g^\pm=\tfrac12g(\lambda,\lambda,\nu)(1+O(n^{-n/6}))$ (Theorem~\ref{splittheorem}). In particular both occurrence assertions of the refined Saxl problem \cite{BB} hold on a common density-one target family for staircases.
\end{theorem}

We call the two domains of Theorem~\ref{thm:geometry} the \defn{exterior window} and the \defn{product window}. The trivial-to-trivial entry contains Theorem~\ref{thm:main}(ii). Section~\ref{sec:costs} gives a shorter direct proof of Theorem~\ref{thm:main}(ii) through a single-character estimate (Theorem~\ref{thm:tensors}). Theorem~\ref{thm:geometry} is stronger in two ways. It places no condition on contents, so the side condition gives full tensor-cube support for every shape of side $O(\sqrt n)$ (compare \cite{HR}). Also, every maximizing triple eventually lies in the exterior window. We emphasize that the exponent $5/3$ is a limit of the present estimates, not of positivity: Conjecture~\ref{geomzero} predicts the exponent $2$, and Section~\ref{sec:frontier} exhibits zeros with side product $(\tfrac12+o(1))n^2$, so $2$ would be optimal.

Part~(iii) of Theorem~\ref{thm:main} is a special case of a simultaneous statement. For fixed nonzero homogeneous integral Schur-positive functions $B_i$ of degrees $d_i\ge3$ and $\alpha_i\vdash m_i$, Theorem~\ref{thm:pleth} counts $a(\boldsymbol\alpha;\nu)=[s_\nu]\prod_i s_{\alpha_i}[B_i]$ simultaneously on a target family at $N=\sum_i d_i m_i$, with uniform exceptional fraction $\exp(-\Omega(N^{1/6-\eps}))$. The witnesses are single standard tableaux of the target shape. By Frobenius reciprocity this gives counting rules for wreath-product restrictions, and, for fixed cycle lengths at least three, a density-one counting rule for a restricted family of the refined row sums that Pak conjectured are not in $\sharpP$ (\cite[Conjecture~8.5]{Pak}; Corollary~\ref{cor:refinedrowsums}).

\subsection{Strategy}\label{sec:strategy}
The proof makes four choices. Each is forced by an example.

\paragraph{Count, do not evaluate.} Computing a Kronecker coefficient is $\sharpP$-hard \cite{BI}, as is computing a plethysm coefficient \cite{FI}, so a verifier cannot afford the whole character sum. The reservation principle \eqref{eq:reservation} asks only for a positive dominant term and a bound on the total negative capacity $B_-=\sum_ib_i$. Membership in $\sharpP$ then reduces to the single inequality $h\ge B_-$ (Theorem~\ref{thm:transfer}).

\paragraph{Take the dominant term from short cycles, not from the identity alone.} For three independent uniform labels the normalized coefficient $n!\,g/(f^\lambda f^\mu f^\nu)$ tends to $e^{6561/1000}\approx707$, not to $1$, because the three-cycle classes survive in the limit \eqref{intro:constant}. The dominant term is therefore a sum over all classes of small support, and its positivity is proved for that sum.

\paragraph{Recover integrality locally.} Global rounding fails already for $g((2,2)^3)$ in Figure~\ref{fig:ribboncomputation}. Fractions with odd denominators are moved, one coordinate at a time, onto a dyadic grid. Since every nontrivial subgroup of $\mathbb Z/p^c$ contains $p^{c-1}$, each move changes the sum of floors by a bounded integer that depends only on that coordinate (Section~\ref{sec:integer}).\footnote{The fractions come from the class weights $1/z_\rho$. The incidence arrays of Definition~\ref{def:incidence} have weights $\pm1$ and need no grids; there the difficulty becomes cancelling signs instead (Propositions~\ref{prop:giambellicancel}, \ref{prop:multishift} and~\ref{prop:plethincidence}).}

\paragraph{Measure arms by area, not by length.} A $j$-cycle has about $n^j/j$ realizations, so each of three characters must pay about a third of that cost. Exterior area, unlike the longest side, lets the square core pay for the cycles that stay inside it. This gives the exponent $2/3$ in $E_l\le cn^{2/3}$ and the scale $n^{5/3}$ in the side product. With fewer than three constrained factors there is no such balance.

\paragraph{How the choices fit together.} The first choice reduces membership in $\sharpP$ to the single inequality $h\ge B_-$; the other three supply its two sides. The main term $h$ is the sum over the classes of small support, evaluated exactly by the algorithms of Section~\ref{sec:engine}. The capacity $B_-$ is a sum of integers: the local refinement turns every correction into an integer carry, and character estimates, with costs measured by exterior area, bound the corrections. The rule is then the reservation \eqref{eq:reservation}: accept an initial interval of $h-B_-$ witnesses and, in the block of each correction, as many witnesses as that correction requires. For row sums the terms are integers from the start, and the total defect of the diagrams plays the role of the exterior area.

\subsection{Questions raised by the counting theorems}\label{sec:further}
Theorems~\ref{thm:main} and~\ref{thm:geometry} say that a rule exists on a large domain. Each leaves a question that the same construction answers.

\paragraph{How far beyond uniform measure?} ``Almost all'' counts partitions, each with weight one. An equally natural weighting gives each label its share of the regular representation, the Plancherel measure $\pi_n(\lambda)=(f^\lambda)^2/n!$. Plancherel-typical characters are smaller, $r_\lambda(j,1^{n-j})\approx n^{-j/2}$, so one Plancherel label pays half of every cycle cost and the other labels can be far less constrained. The relevant object is the \defn{dimension-weighted constituent law} of $S^\lambda\otimes S^\mu$ and its likelihood ratio,
\[
 P_{\lambda,\mu}(\nu)=\frac{f^\nu g(\lambda,\mu,\nu)}{f^\lambda f^\mu},\qquad
 \frac{P_{\lambda,\mu}(\nu)}{\pi_n(\nu)}=\frac{n!\,g(\lambda,\mu,\nu)}{f^\lambda f^\mu f^\nu}.
\]
Character orthogonality controls this ratio in mean square, and Gaussian limits of short-cycle characters supply positive dominant terms beyond the geometric windows.

\begin{theorem}[Plancherel slices]\label{thm:slices}
There are families $\mathcal F_n\subseteq\calP_n$ of Plancherel mass at least $1-\exp(-\Omega(\log n/\log\log n))$ and $\mathcal A'_n\subseteq\calP_n$ with $1-|\mathcal A'_n|/p(n)\le\exp(-\Omega(n^{1/4}))$ such that a single positive counting rule counts $g(\lambda,\mu,\nu)$ for all $\mu\in\mathcal F_n$ and all $\lambda,\nu\in\mathcal A'_n$. For every fixed rational $0<\eps<1$, there is a common family of the same Plancherel mass bound such that, for both inputs in this family, every output $\lambda$ with $L_\lambda\le(1-\eps)n$ has a strictly positive multiplicity counted by a uniform polynomial-time witness test. The uniform fraction of outputs missed is at most
\[
 \exp\!\left(-\bigl(\pi\sqrt{2/3}(1-\sqrt\eps)-o(1)\bigr)\sqrt n\right),
\]
and the omitted dimension-weighted mass is at most $\exp(-((1-\eps)-o(1))n\log n)$.
\end{theorem}

Table~\ref{tab:budgets} explains the exponents. A $j$-cycle has about $n^j/j$ realizations; a layer with $|r_\lambda(j,1^{n-j})|\lesssim n^{-j/p}$, where $r_\lambda=\chi^\lambda/f^\lambda$, pays a fraction $1/p$ of that cost, Plancherel orthogonality pays $1/2$, and the fractions must sum to one.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lccc@{}}\toprule
Constrained labels & Cycle budget & Geometric scale & Exception exponent\\\midrule
$p$ uniform, $p\ge3$ & $p$ copies of $1/p$ & $n^{1-1/p}$ & $n^{1/2-1/p}$\\
One Plancherel, two uniform & $1/2+1/4+1/4$ & $n^{3/4}$ & $n^{1/4}$\\
Two Plancherel, one uniform & $1/2+1/2$ & linear side margin & $\sqrt n$\\\bottomrule
\end{tabular}
\caption{Cycle budgets and counting domains. The first two rows use exterior-area and content conditions, the last a longest-side bound. The exception exponent refers to uniform labels, conditional on the stated Plancherel families.}\label{tab:budgets}
\end{table}

\paragraph{Can the number itself be computed?} A counting rule does not evaluate the count. But the dominant term must be computable for the verifier to run, and the correction bounds say how far it is from the true value. Both are evaluated without listing the $p(n)$ classes: Theorem~\ref{prop:energy} computes
\[
 \sum_{\rho\vdash n}|C_\rho|\,r_\lambda(\rho)r_\mu(\rho)\,u^{n-m_1(\rho)},
 \qquad |C_\rho|=n!/z_\rho,
\]
as a single determinant. This gives certified approximation.

\begin{theorem}[Certified evaluation]\label{thm:computation}
The row sums $R(\boldsymbol\lambda)=\sum_{\rho\vdash n}\prod_{i=1}^t\chi^{\lambda^{(i)}}(\rho)$ of products of characters admit deterministic relative error $2^{-b}$ evaluation in $(nt)^{O(1)}\exp(O(\sqrt{b+1}))$ bit time. On either geometric window of Theorem~\ref{thm:geometry}, relative error $\exp(-\Omega((\log n)^2))$ is achievable in polynomial time; on product windows with polynomial margin or shrinking exterior windows of Theorem~\ref{thm:geometricproof} this improves to $\exp(-\Omega((\log n)^3))$. For arbitrary inputs with $k=n-L_\nu$, the exact coefficient $g(\lambda,\mu,\nu)$ is computable in $n^{O(1)}\exp(O(\sqrt{k+1}))$ bit time; in particular this is polynomial for $k=O(\log^2 n)$.
\end{theorem}
These are relative-error guarantees; they do not prescribe particular binary digits. Since the two windows of Theorem~\ref{thm:geometry} contain almost all triples, the second sentence gives the approximation result of the abstract.

\begin{corollary}\label{cor:approx}
There is a deterministic algorithm which, for all $(\lambda,\mu,\nu)$ outside a set of uniform density $\exp(-\Omega(n^{1/6}))$, computes $g(\lambda,\mu,\nu)$ to relative error $\exp(-\Omega((\log n)^2))$ in time polynomial in $n$. For some fixed $\delta>0$, on the smaller exterior window $E_l\le n^{2/3-\delta}$ the error is $\exp(-\Omega((\log n)^3))$.
\end{corollary}
The algorithm evaluates the dominant term $H_d$ at cutoff $d=\lfloor\log_2(n+2)\rfloor^2$ by Proposition~\ref{prop:compiler}, and the correction bounds of Section~\ref{sec:costs} give the error through Theorem~\ref{thm:transfer}(2). For individual inputs the energy enclosure \eqref{adaptive} certifies the error without any geometric hypothesis.

\paragraph{Can the witnesses be sampled?} The ambient interval of a counting rule is an interval only a constant factor longer than the count, so uniform proposals from it, accepted by the verifier, sample a uniform witness in expected polynomial time (Theorem~\ref{thm:transfer}(1)). One step further, the character energies of Theorem~\ref{prop:energy} sample a whole tensor-product law: Theorem~\ref{thm:spectral-sampler} draws $\nu$ exactly from $P_{\lambda,\mu}$ in polynomial expected time, for inputs in a common density-one family and with no restriction on the output.

\paragraph{How large are the coefficients?} The dominant terms are explicit enough to give limit laws. For three independent uniform labels, $n!\,g/(f^\lambda f^\mu f^\nu)\to e^{6561/1000}$ in probability \eqref{intro:constant}; the identity term alone underestimates a typical coefficient by a factor of about $700$. For three independent Plancherel labels, $n$ times the deviation of this ratio from one tends to $\sqrt2$ times a product of three independent standard Gaussians (Section~\ref{sec:spectral}). Where the dominant term stops being summable the law changes: for long first rows of order $n^{3/4}$ above self-conjugate residual diagrams of side $O(\sqrt n)$, the amplitude $hk/n^{3/2}=1$ separates a lognormal likelihood from asymptotic singularity (Theorem~\ref{thm:transition}).

\paragraph{Can the witnesses be organized as a correspondence?} The hook-length formula and the Littlewood--Richardson rule come with bijections, RSK and its relatives. Here too the counts fit together: $\sum_\nu f^\nu g(\lambda,\mu,\nu)=f^\lambda f^\mu$. Write $\calT_\lambda$ for the set of standard tableaux of shape $\lambda$. For two inputs in a common density-one family, Theorem~\ref{thm:decode} gives a reversible correspondence
\begin{equation}\label{eq:bijection}
 \calT_\lambda\times\calT_\mu
 \longleftrightarrow
 \coprod_{\nu\vdash n}\calT_\nu\times\calW_\nu,
 \qquad |\calW_\nu|=g(\lambda,\mu,\nu),
\end{equation}
with polynomial mean bit time in both directions, and worst-case polynomial time on a decidable high-density restriction. Theorem~\ref{thm:growth} builds it one box at a time along Young's lattice, preserving the branching paths of both inputs.

\subsection{Formal verification}\label{sec:lean}
Theorem~\ref{thm:main}(i) has been formalized in Lean~4, on top of Mathlib \cite{mathlib} and the Tau~Ceti library of symmetric-group representations. The formal statement is the counting form of Section~\ref{sec:rowsums}: for all sufficiently large $n$ and every $\lambda\vdash n$, $R(\lambda)$ equals the number of ranks accepted by an explicit reservation test, whose regime (large defect, near a row, near a column) is chosen from $L_\lambda$. The only cited input, Roichman's character bound \cite{Ro}, enters as a named hypothesis and not as an axiom; the proof uses no other axioms beyond Lean's standard ones. The formalization also contains Stanley's character formula for Tau Ceti's Specht characters, transferred from the library of Kunisky \cite{Kunisky}.

\subsection{How to read this paper}\label{sec:organization}
Section~\ref{sec:integer} proves the reservation and refinement lemmas. Section~\ref{sec:engine} computes characters and their aggregate sums, and gives signed incidence models for tensor products and plethysm. The three counting theorems are proved in Sections~\ref{sec:rowsums} and~\ref{sec:costs}: row sums in Section~\ref{sec:rowsums}, Kronecker coefficients in Sections~\ref{sec:tensors}--\ref{sec:halves}, and plethysm in Section~\ref{sec:plethysm}. Sections~\ref{sec:spectral} and~\ref{sec:decode} contain applications: Gaussian main terms and larger domains, and exact sampling and correspondences. Section~\ref{sec:scope} collects final remarks, conjectures and open problems. Figure~\ref{fig:roadmap} shows the dependencies.

The proofs are independent enough to read separately:
\begin{itemize}
\item \emph{Row sums} (Theorem~\ref{thm:main}(i)): Lemmas~\ref{lem:reserve} and~\ref{compress}, Section~\ref{sec:eval}, and Section~\ref{sec:rowsums}.
\item \emph{Almost all Kronecker coefficients} (Theorem~\ref{thm:main}(ii)): Section~\ref{sec:integer}, Proposition~\ref{prop:compiler}, Lemmas~\ref{lem:indep}, \ref{river}, \ref{lem:orbit} and~\ref{lem:large}, and Section~\ref{sec:tensors}.
\item \emph{Geometric windows} (Theorem~\ref{thm:geometry}): in addition, Sections~\ref{sec:pools}--\ref{sec:halves}.
\item \emph{Algorithms} (Theorem~\ref{thm:computation}, Corollary~\ref{cor:approx}, sampling): Theorem~\ref{thm:transfer}, Section~\ref{sec:engine} (in particular Proposition~\ref{prop:compiler}, Theorem~\ref{prop:energy} and Proposition~\ref{thinexact}), the finite test \eqref{finitecount}, and Section~\ref{sec:sampling}.
\item \emph{Plethysm} (Theorem~\ref{thm:main}(iii)): Section~\ref{sec:integer}, Proposition~\ref{prop:compiler}, Lemmas~\ref{lem:indep}, \ref{river}, \ref{lem:orbit}, \ref{lem:large}, \ref{lem:budget}, \ref{lem:tails} and~\ref{lem:pool}, the family \eqref{U}, and Section~\ref{sec:plethysm}.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=.91cm,y=.85cm,
  arr/.style={-{Stealth[length=1.7mm,width=1.4mm]},line width=.5pt},
  lab/.style={font=\scriptsize,inner sep=1.5pt}]
\hypersetup{linkcolor=black}
\node[text=accent] (est) at (0,4.3) {\shortstack{Character estimates\\Sections 4--6}};
\node[text=ink] (hd) at (6.0,4.3) {$H_d,\ B_-,\ B_+$};
\node[text=ink] (det) at (12.0,4.3) {\shortstack{Character calculus\\Section~\ref{sec:engine}}};
\node (rows) at (0,2.9) {$R(\lambda)$};
\node (kron) at (0,1.9) {$g(\lambda,\mu,\nu)$};
\node (pleth) at (0,.9) {$a^\nu_{\alpha,\beta}$};
\node[draw,line width=.6pt,inner sep=3pt] (w) at (6.0,1.9) {$M=|\calW|$};
\node (eval) at (12.0,2.9) {\shortstack{Certified evaluation\\Theorem \ref{thm:computation}}};
\node (sample) at (12.0,.9) {\shortstack{Uniform witness\\sampling}};
\node (decode) at (6.0,-.25) {$\calT_\lambda\times\calT_\mu\longleftrightarrow
 \coprod_{\nu\vdash n}\calT_\nu\times\calW_\nu$};
\node (growth) at (6.0,-1.65) {Branching-compatible tableau growth};
\draw[arr,accent] (est) -- node[lab,above]{Bounds} (hd);
\draw[arr,ink] (det) -- node[lab,above]{Evaluation} (hd);
\draw[arr] (hd) -- node[lab,left]{\ref{thm:transfer}(1)} (w);
\draw[arr] (rows.east) -- node[lab,above,sloped]{\ref{thm:rows}} (w.north west);
\draw[arr] (kron) -- node[lab,above]{\ref{thm:geometry}, \ref{thm:slices}} (w);
\draw[arr] (pleth.east) -- node[lab,below,sloped]{\ref{thm:pleth}} (w.south west);
\draw[arr] (hd.south east) -- node[lab,above,sloped]{\ref{thm:transfer}(2)} (eval.north west);
\draw[arr] (w.east) -- node[lab,above,sloped]{\ref{thm:transfer}(1)} (sample.west);
\draw[arr] (w) -- node[lab,right]{\ref{thm:decode}} (decode);
\draw[arr] (decode) -- node[lab,right]{\ref{thm:growth}} (growth);
\end{tikzpicture}
\caption{The principal constructions. The arithmetic half of the paper (blue) computes the main term $H_d$ and the correction bounds $B_-,B_+$; the analytic half (red) proves that the main term dominates. Arrows are labelled by the results that supply them, under their hypotheses. Efficient witness sampling uses the density bound of Theorem~\ref{thm:transfer}(1). Reversible allocation also uses the aggregate sums of Corollary~\ref{cor:aggregatehead}; tableau growth uses the same matching construction and the branching identity \eqref{branchconserve}.}
\label{fig:roadmap}
\end{figure}

\paragraph{Computations.} Figures~\ref{fig:euler}, \ref{fig:window}, \ref{fig:plethcoverage}, \ref{fig:mehler}, \ref{fig:edge}(a) and~\ref{fig:matrixsupport} show exact character computations, the finite certificates appear in Proposition~\ref{prop:conjugation} and Theorem~\ref{directrow}, and Examples~\ref{ex:reserve}, \ref{ex:hookrank}, \ref{ex:hookct}, \ref{ex:signedkron}, \ref{ex:superpleth} and~\ref{ex:standard} work small cases by hand.

\paragraph{Changes from version 1.} Theorem~\ref{thm:main}(ii) is now proved by the single-character estimate of Section~\ref{sec:tensors}, already present in version~1; the pooled argument proves Theorem~\ref{thm:geometry}. New are Section~\ref{sec:lean}, Theorem~\ref{thm:A}, Corollary~\ref{cor:approx}, the examples, Figure~\ref{fig:plethcoverage}, the final remarks, hook-length ranking of straight tableaux (Example~\ref{ex:hookrank}), the cancellations of Proposition~\ref{prop:multishift} and the plethysm model of Proposition~\ref{prop:plethincidence}. A constant in Lemma~\ref{lem:staged} is corrected and \eqref{branchratio} is now self-contained. Theorems~\ref{thm:main}--\ref{thm:computation} keep their numbers.

\Needspace{14\baselineskip}
\subsection*{Notation}
The following notation is used across sections; other parameters are local to their proofs.
\par\smallskip\noindent{\small
\begin{tabular}{@{}p{.25\linewidth}p{.71\linewidth}@{}}
$\calP_n,\ p(n),\ \calT_\lambda$ & partitions of $n$, their number, standard tableaux of shape $\lambda$\\
$f^\lambda,\ \chi^\lambda,\ r_\lambda$ & dimension, irreducible character, normalized character $\chi^\lambda/f^\lambda$\\
$L_\lambda,\ E_l(\lambda)$ & longest side $\max(\lambda_1,\lambda'_1)$, number of boxes outside $[l]^2$\\
$m_j(\rho),\ z_\rho,\ (n)_s$ & cycle multiplicity, centralizer order, falling factorial\\
$\gamma,\ s,\ k$ & cycle type without fixed points, its support $|\gamma|$, its number of cycles $\ell(\gamma)$\\
$\Sigma_j(\lambda),\ c(x)$ & normalized character $(n)_j r_\lambda(j,1^{n-j})$, content of a box $x$\\
$H_d,\ B_-,\ B_+$ & truncated main term, total negative and positive correction capacities\\
$M_2,\ M_3$ & dyadic and triadic grid moduli\\
$\pi_n,\ P_V,\ P_{\lambda,\mu}$ & Plancherel measure and dimension-weighted constituent laws\\
$X_{\gamma,n},\ \calW_\nu$ & orthonormal character mode, multiplicity witness set\\
\end{tabular}}
\par\smallskip
Three related words are used with fixed meanings: the \defn{defect} of $\lambda\vdash n$ is $n-L_\lambda$; an orbit containing $k_o$ cycles has \defn{deficit} $k_o-1$; and the \defn{loss} of a thin-end incidence word is $d=I+\sum_{j\ge2}(j-1)b_j$ (Section~\ref{sec:rowsums}). Where the letter $k$ denotes a rank or a number of tensor factors, this is said.

{\small\tableofcontents}
\bigskip
\section{From signed objects to positive counts}\label{sec:integer}
In Figure~\ref{fig:ribboncomputation} the row sum requires cancellation of signed tableaux, whereas the Kronecker coefficient also involves fractions. We first use bounds on negative integer summands to construct positive witnesses. We then handle rational summands by expressing the discrepancy between the sum and the sum of its floors as local integer corrections. Section~\ref{sec:engine} gives the algorithms for evaluating the individual summands, and Sections~\ref{sec:rowsums} and~\ref{sec:costs} give the bounds.
\subsection{Positive witnesses and cancellation}
\begin{lemma}[Local reservation]\label{lem:reserve}
Let an integer have a signed presentation $M=h+\sum_i a_i$, where $h$ is a nonnegative integer and all $a_i$ are integers, and $-b_i\le a_i\le c_i$ with $b_i,c_i$ nonnegative integers. Suppose the quantities $h,B_-=\sum_i b_i,B_+=\sum_i c_i$ are computable in polynomial bit time, and for each $i$ the correction and its capacity can be computed in polynomial bit time. Suppose also that the consecutive blocks of lengths $b_i+c_i$ can be located from their ranks in polynomial bit time. If $h\ge B_-$, there is a polynomial-time recognizable set of size $M$ in $[0,h+B_+)$, containing $[0,h-B_-)$. We call $[0,h-B_-)$ the \defn{permanent interval}: its ranks are accepted whatever the values of the corrections. In particular, when $\max(B_-,B_+)\le h/2$, the ambient interval has length at most $3M$.
\end{lemma}
\begin{proof}
Partition $[0,h+B_+)$ into $[0,h-B_-)$ followed, in the prescribed order, by intervals of lengths $b_i+c_i$. Accept every rank in the first interval and the first $b_i+a_i$ ranks in interval $i$. These lengths are nonnegative and do not exceed their respective interval lengths. The number accepted is $h-B_-+\sum_i(b_i+a_i)=M$. Given a rank, locate its interval and evaluate only the corresponding $a_i$. Finally, if $\max(B_-,B_+)\le h/2$, then $h+B_+\le3(h-B_-)\le3M$.
\end{proof}

\begin{example}\label{ex:reserve}
Read Figure~\ref{fig:ribboncomputation} as a signed presentation of $R((2,2))=3$. Take the main term $h=2$, the two tableaux of the identity class. For the other classes let $a_i=\chi^{(2,2)}(\rho)$, and let $b_i$ and $c_i$ count the negative and positive ribbon tableaux: $(b_i,c_i)=(1,1)$ for $2\,1^2$, $(0,2)$ for $2^2$, $(1,0)$ for $3\,1$ and $(0,0)$ for $4$. Then $B_-=2\le h$, the ambient interval is $[0,h+B_+)=[0,5)$, the initial interval $[0,h-B_-)$ is empty, and the three blocks have lengths $2,2,1$. Lemma~\ref{lem:reserve} accepts $b_i+a_i=1,2,0$ ranks in them, three in all. In effect each negative tableau has taken the place of one positive tableau.
\end{example}

To encode a witness in an integer interval $[0,B)$, use binary strings of length $\lceil\log_2\max(2,B)\rceil$, padding with leading zeros as necessary. Reject strings of any other length and those representing integers outside the interval. This convention gives exactly one encoding per candidate witness; we use it throughout for ranked populations and reject invalid problem inputs.

If a signed population injects into $B$ ranked slots with efficient inverse and recognition, and a separate positive population has $h\ge B$ ranked objects, pair each negative object with the positive object at its slot. All other objects are positive fixed points. For several groups, use disjoint intervals given by cumulative bounds. This gives the sign-reversing involution used for ribbon tableaux.

Uniform proposals from $[0,h+B_+)$ give an exact sampler for $M>0$, with mean $(h+B_+)/M$ trials and rejection probability at most $(B_-+B_+)/(h+B_+)$ by Lemma~\ref{lem:reserve}. The condition $h\ge B_-$ suffices for counting; sampling time depends on the interval-to-count ratio.

\begin{lemma}[Changing the ambient set of the witnesses]\label{host}
If a polynomial-time recognizable subset of integers lies inside $[0,U)$ and $\calB$ is a finite combinatorial set of cardinality $|\calB|\ge U$ equipped with polynomial-time ranking and unranking, then the image of the subset under unranking is a polynomial-time recognizable subset of $\calB$ of the same cardinality, preserving any specified accepted initial interval.
\end{lemma}
\begin{proof}
Accept $b\in\calB$ precisely when $\operatorname{rank}(b)$ belongs to the integer subset.
\end{proof}

\subsection{Tableau witnesses and branching compression}

Both the integral ribbon injections and rational tableau witnesses use the same ranking of straight or skew standard tableaux in lexicographic box-addition or box-removal order. Completion counts come from Jacobi--Trudi \cite{Mac}:
\[
 f^{\xi/\mu}=|\xi/\mu|!\det_{1\le i,j\le r}\biggl(\frac{1}{(\xi_i-\mu_j-i+j)!}\biggr).
\]
Here $r=\ell(\xi)$, pad $\mu$ with zeros and set $1/a!=0$ for $a<0$. An addition prefix fixes the inner shape of the remaining skew tableau; a removal prefix fixes the outer shape. Each occupies $[A,A+b)\subseteq[0,f)$, with $b$ its completion count and $A$ the sum of the preceding branch counts along the prefix. For tuples, expose all prescribed prefixes before completing any layer. Their block length is the product of the completion counts; the prefix tree and mixed-radix ranks give polynomial-time access even for input-dependent tuple length.

When the remaining shape is straight, as after every removal prefix, the hook-length formula $f^\eta=k!/\prod_{u\in\eta}h_\eta(u)$, $\eta\vdash k$, replaces this determinant. Removing an outer corner $c=(r,s)$ deletes its hook of length $1$ and lowers by one exactly the hooks to its left in row $r$ and above it in column $s$, so
\begin{equation}\label{hookupdate}
 f^{\eta\setminus\{c\}}
 =\frac{f^\eta}{k}
 \prod_{j<s}\frac{h_\eta(r,j)}{h_\eta(r,j)-1}
 \prod_{i<r}\frac{h_\eta(i,s)}{h_\eta(i,s)-1}.
\end{equation}
Each update reads $O(L_\eta)$ hooks. This covers every ranking of straight tableaux in the paper: Lemma~\ref{host}, Theorem~\ref{thm:A}, Corollary~\ref{tableaulabels}, the removal prefixes of Section~\ref{sec:largedefect}, the tableau factors of Section~\ref{sec:thin}, the removal case of Lemma~\ref{river}, and the source and target tableaux of Section~\ref{sec:decode}. The Jacobi--Trudi formula above is needed only for skew shapes.\footnote{The estimates never need skew counts: \eqref{branchratio} compares with the complements of $\mu$ and $\xi$ in the square $(L^L)$, which rotate to straight shapes. Naruse's formula counts $f^{\lambda/\mu}$ positively by excited diagrams \cite{MPP}, but possibly with exponentially many terms.}

\begin{example}\label{ex:hookrank}
Order the branches at each step from the top corner down. For $\eta=(3,2)$ the hook lengths are $4,3,1$ in the first row and $2,1$ in the second, so $f^\eta=5!/24=5$. By \eqref{hookupdate}, removing the corner $(1,3)$ leaves $f^{(2,2)}=\frac55\cdot\frac43\cdot\frac32=2$ tableaux, and removing $(2,2)$ leaves $f^{(3,1)}=\frac55\cdot\frac21\cdot\frac32=3$. The tableau $T$ with rows $1\,2\,4$ and $3\,5$ has $5$ in the corner $(2,2)$, so its rank starts at $2$. In $(3,1)$ the entry $4$ sits in the top corner $(1,3)$ (offset $0$); in $(2,1)$ the entry $3$ sits in the lower corner, after the $f^{(1,1)}=1$ tableau of the top branch (offset $1$). Thus $\operatorname{rank}(T)=2+0+1+0=3$. Figure~\ref{fig:hookrank} lists all five tableaux in this order.
\end{example}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=5.2mm,y=5.2mm]
\newcommand{\cellfill}[4]{\draw[#4] (#1,-#2) rectangle ++(1,-1); \node[font=\scriptsize] at (#1+.5,-#2-.5) {$#3$};}
\foreach \c/\h in {0/4,1/3,2/1} {\cellfill{\c}{0}{\h}{black}}
\foreach \c/\h in {0/2,1/1} {\cellfill{\c}{1}{\h}{black}}
\node[font=\scriptsize] at (1.5,-2.7) {hooks of $(3,2)$};
\foreach \k/\a/\b/\c/\d/\e in {0/1/3/5/2/4,1/1/2/5/3/4,2/1/3/4/2/5,3/1/2/4/3/5,4/1/2/3/4/5} {
  \begin{scope}[shift={(5+4.2*\k,0)}]
   \ifnum\k=3 \fill[black!12] (0,0) rectangle (3,-1); \fill[black!12] (0,-1) rectangle (2,-2); \fi
   \cellfill{0}{0}{\a}{black}\cellfill{1}{0}{\b}{black}\cellfill{2}{0}{\c}{black}
   \cellfill{0}{1}{\d}{black}\cellfill{1}{1}{\e}{black}
   \node[font=\scriptsize] at (1.5,-2.7) {rank $\k$};
  \end{scope}}
\end{tikzpicture}
\caption{Ranking the standard tableaux of shape $(3,2)$ by box removal (Example~\ref{ex:hookrank}). Left: hook lengths. Right: the five tableaux in rank order; the first two have $5$ in the corner $(1,3)$, the last three in $(2,2)$. The shaded tableau has rank $3$.}\label{fig:hookrank}
\end{figure}

\begin{lemma}[Compression of branching blocks]\label{compress}
Let $[0,f)$ be partitioned into consecutive nonempty blocks $[A,A+b)$ such that the block containing any rank $x\in[0,f)$ and its endpoints $A,b$ are computable in polynomial time. Let $C\ge 1$ be an integer and let $0<\vartheta\le 1$ be either a rational number or its positive square root, with the underlying rational of polynomial bit length. At each block $[A,A+b)$, suppose a finite set of objects is encoded injectively by pairs $(i,j)$ with $0\le i<C$ and $0\le j<\fl{\vartheta b/C}$, with polynomial-time validity testing and decoding within the block. Then the disjoint union of these block sets injects into $[0,\fl{\vartheta f})$, with a polynomial-time recognizable image and polynomial-time inverse.\footnote{Tableaux can also be split into equal blocks without ranking. Exchanging $2i-1$ and $2i$ when they share no row or column is an involution on standard tableaux, these involutions commute, and reading the relative position of the first $\ell$ such pairs splits the tableaux with at least $\ell$ of them into $2^\ell$ classes of equal size. This gives disjoint blocks but not the injections that the lemma provides.}
\end{lemma}
\begin{proof}
For each original interval $[A,A+b)$ put $b'=\fl{\vartheta b/C}$. Send $(i,j)$ to $y=\fl{\vartheta A}+ib'+j$. Since $Cb'\le\vartheta b$, the new ranks lie in $[\fl{\vartheta A},\fl{\vartheta(A+b)})$; these intervals are disjoint. To invert, locate the original interval containing $x=\lceil(y+1)/\vartheta\rceil-1$. Indeed $\fl{\vartheta A}\le y<\fl{\vartheta(A+b)}$ is equivalent to $A\le x<A+b$. Reject if $b'=0$ or $y-\fl{\vartheta A}\ge Cb'$. Otherwise divide $y-\fl{\vartheta A}$ by $b'$ to recover the quotient $i$ and remainder $j$, and test their validity. For $\vartheta=\sqrt{u/v}$ the floors and ceilings are integer square-root calculations: $\fl{\vartheta m}=\fl{\sqrt{\fl{um^2/v}}}$, and $\lceil m/\vartheta\rceil$ is the least $q$ with $uq^2\ge vm^2$.
\end{proof}

\subsection{Local integral refinement}
The denominators in Figure~\ref{fig:ribboncomputation} prevent the direct pairing of unit objects. We first describe how a rational replacement gives a small integer correction; then we construct a sequence of such replacements whose total correction is exactly the missing rounding mass.

For an integral sum of rational numbers, the sum of their fractional parts is an integer. We seek to express this integer as a sum of local corrections without summing the entire expansion. The $p$-primary component of a rational number modulo $1$ is useful because it vanishes on denominators prime to $p$ and agrees with the ordinary fractional part on $p$-power denominators. For a prime $p$, define the \defn{$p$-primary fractional part} of a rational by
\[
 \theta_p\left(\frac{a}{p^e b}\right)=\frac{a b^{-1}\bmod p^e}{p^e}\quad(p\nmid b),
\]
with value zero at $e=0$. This is well defined modulo $1$: writing a rational as its $p$-primary fraction plus a rational of denominator prime to $p$ characterizes the fraction uniquely in $[0,1)$. In particular it is additive modulo $1$. Write $\{x\}=x-\lfloor x\rfloor$ for the ordinary fractional part.

\begin{lemma}[Positive crossings]\label{lem:crossings}
Let two nonempty rational lists $A,A'$ of lengths $r,s$ have equal sum. For either $\theta=\theta_p$ or $\theta(x)=\{x\}$ define the \defn{carry} of the replacement $A\to A'$ by
\begin{equation}\label{carry}
 b(A,A')=\sum_{x\in A'}\theta(x)-\sum_{x\in A}\theta(x).
\end{equation}
Then $b(A,A')$ is integral, $-(r-1)\le b(A,A')\le s-1$, and $r-1+b(A,A')$ counts the interior integer points of the interval obtained by concatenating the lengths $1-\theta(x)$ for $x\in A$ and $\theta(x)$ for $x\in A'$. For polynomial-size lists of polynomial-bit rationals, these points and their positions in the constituent segments are recognizable in polynomial bit time.
\end{lemma}
\begin{proof}
The lists have equal sum, so additivity of $\theta$ modulo $1$ gives integrality. The bounds follow from $0\le\theta<1$. The interval has positive integral length $r+b(A,A')$, so its interior integer points are precisely $1,\ldots,r+b(A,A')-1$. Use half-open segments, ignoring empty ones, to assign each point to its unique segment. Rational prefix sums locate it exactly. Thus the crossing population fills a subset of the $r+s-2$ slots of a correction block with lower capacity $r-1$ and upper capacity $s-1$.
\end{proof}

In a sequence of sum-preserving replacements, begin with $p$-primary fractions when all initial denominators are prime to $p$. Once every denominator is a power of $p$, switch to ordinary fractional parts, which agree at that stage. If the final entries are $x_i$ and their total $M$ is integral, telescoping gives
\begin{equation}\label{floorid}
 M=\sum_i\lfloor x_i\rfloor+\sum_{\text{replacements}} b(A,A').
\end{equation}
Splitting a single entry has zero lower capacity, while merging into a single entry has zero upper capacity. This distinction will reduce the negative capacity required by Lemma~\ref{lem:reserve}.

The two required arrays come from constant-term extraction. Let $F$ be an integral Laurent polynomial in $r_0$ variables of coordinate degree at most $\Delta_{\deg}$. Use $M_2=2^a>\Delta_{\deg}$ and $M_3=3^b>\Delta_{\deg}$, the least such positive-exponent prime powers. Two coprime grids are needed: the starting grid makes the $2$-primary fractions vanish, and the finishing grid makes them equal the ordinary fractions. To keep the arithmetic rational and exact, work with residue arrays in the group algebra of $\mathbb Z/M_2\times\mathbb Z/M_3$, writing $e_{u,v}$ for its standard basis (multiplication adds the subscripts). To extract the constant term, we use a linear filter which is one at the identity and annihilates the uniform averages of nonconstant monomials:
\[
 \varepsilon_{\rm grid}(e_{u,v})=(\one_{u=0}-\one_{u=M_2/2})(\one_{v=0}-\one_{v=M_3/3}).
\]
Let $g_{M_2}(u)=e_{u,0}$ and $g_{M_3}(v)=e_{0,v}$. If $N_i\in\{M_2,M_3\}$, then
\begin{equation}\label{grid}
 \CT F=\frac{1}{\prod_i N_i}\sum_{0\le k_i<N_i}\varepsilon_{\rm grid}\bigl(F(g_{N_1}(k_1),\ldots,g_{N_{r_0}}(k_{r_0}))\bigr).
\end{equation}
To prove the identity, average a monomial in a single coordinate of modulus $N=p^c$. If its exponent is zero the average is unchanged. Otherwise the multiples of the exponent range uniformly over a nontrivial subgroup of $\mathbb Z/N$, as $0<|e|\le \Delta_{\deg}<N$. That subgroup contains $N/p$, so the two tested residues belong to the same coset. The corresponding assertion remains true after translating the coset by contributions from other coordinates. The signed filter therefore kills the nonconstant monomial, even with the other assignments fixed. Iterate. This uses only integer residue arrays, not algebraic-number arithmetic.

Start with all coordinates on the $M_3$ grid, then switch them one by one to the $M_2$ grid. The old and new arrays with all other coordinates fixed have the same sum, by the single-coordinate assertion. All starting denominators divide $M_3^{r_0}$; after the switches they divide $M_2^{r_0}$. Apply the $2$-primary rule through the switches, and ordinary fractions thereafter as in \eqref{floorid}. The later refinements can split or merge terms at will, provided they preserve the local sums. We will use $r_0=O(\sqrt n)$ and $\Delta_{\deg}=O(n)$, so the grid indices have $O(\sqrt n\log n)$ bits and a switch block has $O(n)$ entries. The number of carries may be exponentially large, but each carry has polynomial magnitude and requires only the entries of its own block. Section~\ref{sec:engine} establishes that these entries can be evaluated in polynomial time for the character expansions used here. The verifier therefore need only evaluate the terms in one replacement block, even though the complete refinement has exponentially many blocks.

The same construction permits an extra denominator $2$ when the initial triadic entries can be grouped into efficiently addressable pairs with odd-denominator sums. Start from those sums, on which $\theta_2$ vanishes, split each pair, and then perform the coordinate switches. The final denominators divide $2M_2^{r_0}$, so the switch to ordinary fractions is still valid. The extra splits have zero lower capacity. For tensor squares we will obtain such pairs from interchange of the two identical alphabets and a trace congruence, using the fact that squaring permutes the triadic grid. Thus division by $2$ will require only the parity argument specific to tensor squares, not a second refinement theorem.

\subsection{A counting and approximation principle}\label{sec:transfer}
Suppose a rational expansion of an integer $M$ has terms $V_i$ graded by integer weights $s(i)\in[0,n]$. Write $H_d=\sum_{s(i)\le d}V_i$. For exact counting we will merge a small main term $H_{d_*}$ and leave the remaining terms accessible individually. Suppose the refinement of the expansion supplies the integral presentation
\begin{equation}\label{integerexp}
 M=\lfloor H_{d_*}\rfloor+\sum_{s(i)>d_*}\lfloor V_i\rfloor+\sum_v b_v.
\end{equation}
This is \eqref{floorid} after the main term has been merged. Bounds on the rounded terms and the integer corrections give an exact counting rule; bounds on the unrounded terms give an error estimate for truncation.

\begin{lemma}[Capacity prefixes]\label{lem:prefixcap}
Let $w_i\ge0$ be rational upper bounds for $|V_i|$ on an ordered finite set of labels, with polynomial-time rank access and rational prefix sums $S_i=\sum_{j<i}w_j$. The integers
\[
 c_i=1+\lfloor S_i+w_i\rfloor-\lfloor S_i\rfloor\ge\lceil w_i\rceil
\]
have prefix sums computable in polynomial time, and binary search locates a capacity block from its rank. On an interval of labels, resetting the prefix at its start gives total capacity $|I|+\lfloor\sum_{i\in I}w_i\rfloor$.
\end{lemma}
\begin{proof}
The inequality follows from $\lfloor x+y\rfloor-\lfloor x\rfloor\ge\lfloor y\rfloor$. The prefix sums telescope, and each $c_i\ge1$ makes them strictly increasing.
\end{proof}

A simpler case suffices for most of our applications: the labels of weight $s$ can be padded to $K_s$ slots and bounded by a common rational $W_s$. The integer capacity $\lceil W_s\rceil$ then works for each slot, including the invalid ones with value zero. Let $C_-,C_+$ denote the total lower and upper capacities for the local carries, including the main-term merge. Set
\begin{equation}\label{capacity}
 B_-=C_-+\sum_{s>d_*}K_s\lceil W_s\rceil,\qquad
 B_+=C_++\sum_{s>d_*}K_s\lceil W_s\rceil.
\end{equation}
Capacity prefixes within a support level are obtained by multiplication, and ranks within a nonempty support level by division. Support levels of zero capacity are skipped. The prefix lemma permits individual rational bounds in place of the bounds at each support.

\begin{theorem}[Transfer of a positive main term]\label{thm:transfer}
Assume \eqref{integerexp}, polynomial-time local evaluation of its carries and terms, polynomial-time computation of the main term, and polynomial-time access to the capacity blocks and their total lower and upper capacities. Put $h=\lfloor H_{d_*}\rfloor$ and let $B_-,B_+$ be as in \eqref{capacity}, or the corresponding totals for individual bounds.
\begin{enumerate}
\item \textit{Exact counting and sampling.} If $h\ge B_-$, the integer $M$ counts a polynomial-time recognizable subset of $[0,h+B_+)$ containing the permanent interval $[0,h-B_-)$. If $h>B_-$, uniform rank proposals are rejected with probability at most $(B_-+B_+)/(h+B_+)$, and an accepted proposal is a uniform witness. In particular $h>0$ and $h\ge2\max(B_-,B_+)$ implies ambient interval size at most $3M$.
\item \textit{Certified evaluation.} At any cutoff $d$, independent of the integral refinement,
\begin{equation}\label{enclose}
 |M-H_d|\le\sum_{s>d}K_s W_s.
\end{equation}
With individual bounds the right-hand side is instead $\sum_{s(i)>d}w_i$. For relative error $2^{-b}$ it suffices that the radius of this enclosure is at most $2^{-b}$ times its positive lower endpoint. An enclosure containing exactly one integer gives exact evaluation.
\item \textit{Asymptotic capacity tests.} Suppose $d_*=\min(n,\lfloor\log_2(n+2)\rfloor^2)$, $H_{d_*}\ge A e^{-o(d_*)}$ for a positive normalization $A$, and $\sqrt n\log n=o(\log A)$. Suppose also that the carry capacities and total rounding overhead are $\exp(O(\sqrt n\log n))$, and $K_s\le\exp(O(\sqrt s\log(s+2)))$. If
\[
 W_s/A\le C_0\omega^s,\qquad
 W_s/A\le C_0^s s^{-cs},\qquad\text{or}\qquad
 W_s/A\le C_0(C_1 n^{-c})^s
\]
for fixed constants $C_0,C_1,c>0$, $0<\omega<1$, then, respectively, the rejected fraction is $\exp(-\Omega(d_*))$, $\exp(-\Omega(d_*\log(d_*+2)))$, or $\exp(-\Omega(d_*\log n))$. In all three cases the test succeeds eventually and $M>0$. The conclusions are uniform when the hypotheses are uniform.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:reserve} with the local carries and rounded tail terms. The accepted population is exact by \eqref{integerexp}. In (1) the stated density bound follows by retaining the permanent interval; when both capacities are at most $h/2$, its length is at least $h/2$, while the ambient interval has length at most $3h/2$. The unrounded expansion gives (2) by the triangle inequality. For (3), summing the bounds at each support preserves the respective decay rates, since $\log K_s=o(s)$ as $s\to\infty$. The carry and rounding overhead divided by $A$ is $\exp(-\omega(\sqrt n\log n))$. Dividing the total capacity by $H_{d_*}$ therefore preserves the respective tail rates. In particular both capacities are $o(H_{d_*})$, which proves the test and the rejection bound.
\end{proof}

\begin{remark}
Theorem~\ref{thm:transfer} divides the work into two independent halves. The arithmetic half (Sections~\ref{sec:integer}--\ref{sec:engine}) produces the presentation \eqref{integerexp} with local carries, for any expansion of the kind considered. The analytic half (Sections~\ref{sec:rowsums}--\ref{sec:spectral}) proves the single inequality $h\ge B_-$. No step of the analysis needs to know how the carries are computed, and no step of the arithmetic needs to know why the main term dominates.
\end{remark}

For comparable main terms of cost $n^{O(1)}e^{O(\sqrt{d+1})}$, the three tail rates in (3) give relative error $2^{-b}$ at cutoffs
\[
 d=O(b+1),\qquad O(1+b/\log(b+2)),\qquad O(1+b/\log n),
\]
respectively, capped at full support (exact evaluation). Substitution in the common main term cost gives the respective bit complexities. The finite test in (1) also certifies inputs outside the sufficient asymptotic domains; the verifier uses only exact arithmetic and local block access. The asymptotic domain statements use fixed constants and sufficiently large ranks, without numerical values for every threshold. For rational multiplicities, the explicit finite capacity test (see \eqref{finitecount}) avoids choosing those thresholds to certify an individual input.
\subsection{An integral-weight example}
\begin{proposition}[Direct counting for simultaneous conjugation]\label{prop:conjugation}
For each fixed $k\ge2$, the integral class weight $M_k(\boldsymbol\lambda)$ of \eqref{eq:ladder} admits a direct polynomial-time sign-reversing involution on the signed population of centralizer-tagged ribbon chains, for every nonempty input list of partitions of common positive size (with its length part of the input). Its fixed points are positive. In particular all tensoring matrix entries obtained by inserting arbitrary endpoint labels in this expression are in $\sharpP$.
\end{proposition}
\begin{proof}
Apply the integral packing construction of Theorem~\ref{ribbonpacking}, using only its canonical tableau filling (the uncompressed bound). The main term is $(n!)^{k-1}\prod_a f^{\lambda^{(a)}}$; the centralizer tags are ranked by permutations and rotations of cycles. The required type-weight prefixes are coefficients of
\[
 \prod_{j\le n}\sum_{m=0}^{\lfloor n/j\rfloor}(j^m m!)^{k-1}x^{jm}.
\]
We need only $\sum_{\rho\ne1^n}z_\rho\le n!$. For moved support $s>0$, write $\rho=1^{n-s}\gamma$ with $\gamma$ having no ones. Then $z_\gamma\le s^{s/2}$ (each factor $jm_j$ is at most $s$ and there are at most $s/2$ cycles), and $(n)_s\ge(n/e)^s$. Hence for $n\ge64$ the sum of $z_\rho/n!$ over nonidentity types is at most $\frac14\sum_{s\ge2}(6/\sqrt n)^s<1$, using $p_{\ge2}(s)\le2^{s-2}$. For $1\le n\le63$, the integer convolution $D_0(v)=\one_{v=0}$, $D_j(v)=\sum_{m\le v/j}j^m m!D_{j-1}(v-jm)$, $0\le v\le n$, gives $D_n(n)\le2n!$ (equality at $n=2$). This is a finite certificate using $O(n\log n)$-bit integers. Since $z_\rho/n!\le1$, the same bound holds for higher powers. The packing pairs negative objects with identity objects; inserting the endpoint characters gives the matrix entries.
\end{proof}
At $k=1$ the analogous reservation would require $(p(n)-1)\prod_i f^{\lambda^{(i)}}$ positions. Section~\ref{sec:rowsums} shows how to compress these ribbon populations. For $k=0$ the contributions may be rational; integral refinement addresses that obstacle, once the following character algorithms are available.

\section{Computing with characters}\label{sec:engine}
The counting rule of Theorem~\ref{thm:transfer} calls for one correction at a time. The first part of this section gives the required evaluation and ranking algorithms, using the Frobenius characteristic and the Giambelli determinant. We also give sign-reversing involutions on the resulting signed incidence arrays, for tensor products and for plethysm. The second part uses Cauchy--Binet to evaluate quadratic character sums and sums over families of partitions; these formulas will bound approximation errors and locate the output tableau in the reversible correspondence of Section~\ref{sec:decode}.
\uses{Only Section~\ref{sec:eval} is needed for the row-sum theorem. Sections~\ref{sec:compiler}--\ref{sec:energies} serve the rational expansions of Sections~\ref{sec:costs}--\ref{sec:decode}.}

We use the standard Frobenius characteristic, Giambelli, Jacobi--Trudi, Bernstein, branching and Murnaghan--Nakayama identities in the conventions of \cite{Mac}. For a cycle type $\rho$ write $s=n-m_1(\rho)$ for its \defn{moved support}, $(n)_s=n!/(n-s)!$, and $p_\rho=\prod_j p_j^{m_j(\rho)}$. The Frobenius characteristic is $s_\lambda=\sum_\rho\chi^\lambda(\rho)p_\rho/z_\rho$. Unless stated otherwise, running times are polynomial in the degree $n$ (and hence refer to unary input). For binary partition lists we specify a polynomial bound on the degree in terms of the input length before carrying out any computation polynomial in the degree.
Write $\Sigma_\lambda(\gamma)=(n)_s r_\lambda(1^{n-s}\gamma)$ for $s=|\gamma|$ and put $\Sigma_j(\lambda)=\Sigma_\lambda((j))$. Two short cycles need special attention:
\begin{equation}\label{contents}
 \Sigma_2(\lambda)=2\sum_{x\in\lambda}c(x),\qquad
 \Sigma_3(\lambda)=3\left(\sum_{x\in\lambda}c(x)^2-\binom n2\right),\quad c(i,j)=j-i.
\end{equation}
We also use $f^\lambda\ge n!/L_\lambda^n$: the mean hook length is $(\sum_i\lambda_i^2+\sum_i(\lambda_i^{\prime})^2)/(2n)\le L_\lambda$, and the hook product is bounded by the $n$th power of its arithmetic mean. The identities (\ref{contents}) follow by taking the traces of $\sum_i J_i$ and $\sum_i J_i^2$ for the Jucys--Murphy elements, since the latter sum is the three-cycle class sum plus $\binom n2$ times the identity.

\subsection{Extraction and weighted branching}\label{sec:eval}
Two determinant identities supply the exact boundary algorithms, the truncated main terms of Theorem~\ref{thm:transfer}, and sums over whole families of output diagrams.

If $F$ is homogeneous of weighted degree $n$, with $p_j$ of weight $j$, put $F(\mathbf a)=F(a_1,2a_2,\ldots,na_n)$. For every multiplicity vector $\mathbf m$ of weight $n$,
\begin{equation}\label{diff}
 z_{\mathbf m}[p^{\mathbf m}]F=\sum_{\mathbf a\le\mathbf m}(-1)^{\sum_j(m_j-a_j)}\prod_j\binom{m_j}{a_j}F(\mathbf a).
\end{equation}
The $m_j$th difference annihilates any monomial whose exponent in coordinate $j$ is smaller than $m_j$. Homogeneity then forces the only surviving exponent vector to be $\mathbf m$, for which the difference is $z_{\mathbf m}$. On a downward-closed set with $\sum_j jm_j\le n$ and $\sum_{j>J}jm_j\le d$, for fixed $J$, the coordinatewise binomial transform computes all such differences in $n^{O(1)}\exp(O(\sqrt d))$ operations. The number of grid points is at most $(n+1)^J\sum_{i\le d}p(i)$; each coordinate transform uses only polynomially many operations per grid point. For a Schur or skew Schur function evaluate $h_b$ by $bh_b=\sum_{j=1}^b p_j h_{b-j}$, then use Jacobi--Trudi. In particular, characters of types with fixed moved support, and characters on types having a fixed number of distinct lengths, can be evaluated in polynomial time. For a skew character use the same formula with $F=s_{\lambda/\tau}$. The evaluations and differences have polynomial bit lengths (factorial denominators suffice).

For all subsequent weighted-minor formulas use $H(X)_{b,d}=h_{b-d}(X)$, with $h_i=0$ for $i<0$, and $K(X,Y;w)=H(X)\operatorname{diag}(w)H(Y)^{\mathsf T}$. Cauchy--Binet expresses every minor of $K$ as a sum of products of the corresponding minors of the two $H$ matrices. Expanding principal minors of $I+t\operatorname{diag}(v)K$ also sums over the outer sites, with weight $t^{|S|}\prod_{b\in S}v_b$. Fixed rows or columns recover straight and skew determinants. For the first specialization, if $b_i=\lambda_i+r-i$, $c_i=\mu_i+r-i$, and the shapes are padded to length $r$, Cauchy--Binet gives
\begin{equation}\label{branchdet}
 \sum_{\tau\subseteq\lambda,\mu}s_{\lambda/\tau}(X)s_{\mu/\tau}(Y)\prod_{d\in S_\tau}w_d
 =\det\left(\sum_{d\ge0}w_d h_{b_i-d}(X)h_{c_j-d}(Y)\right),\qquad S_\tau=\{\tau_i+r-i\}.
\end{equation}
The same expansion applies if either factor is replaced by a straight minor, with entries $h_{d-r+j}$. In particular, for $r=n$, the determinant with entries $\sum_d w_d/((b_i-d)!(d-n+j)!)$ has coefficient $f^{\lambda/\tau} f^\tau/((n-|\tau|)!|\tau|!)$ at the product of its occupancy markers. The size of $\tau$ is selected by $w_d\mapsto w_d y^d$ and extracting degree $|\tau|+\binom n2$. Required sites can be marked by one extra variable and selected by their number, and forbidden sites can be set to zero. We call these \defn{occupancy conditions}. All sites lie in $[0,2n)$, and coefficients involving a fixed number of markers of polynomially bounded degrees are computed in polynomial bit time by interpolation or truncated polynomial arithmetic.

\subsection{Compressed characters and local evaluation}\label{sec:compiler}
The refinement of Section~\ref{sec:integer} must evaluate one term of an expansion at a time, never the whole sum. This subsection writes every character as a constant term in $O(\sqrt n)$ variables (Lemma~\ref{lem:hookct}), splits off the long cycles by polarization (Lemma~\ref{lem:polar}), and evaluates a single polarized term in polynomial time (Lemma~\ref{lem:evalterm}).

\begin{definition}[Hook polynomials]\label{def:hookpoly}
Let $\lambda$ have Durfee size $r$ and Frobenius coordinates $(a_1,\ldots,a_r\mid b_1,\ldots,b_r)$, where $a_i=\lambda_i-i$ and $b_i=\lambda'_i-i$. In $2r$ variables $X=(x_1,\ldots,x_r;y_1,\ldots,y_r)$ put
\begin{equation}\label{hookpoly}
 q_j(X)=\sum_{i=1}^r(x_i^j-(-y_i)^j),\quad
 P_\lambda(X)=\prod_{i=1}^r x_i^{-a_i-1}y_i^{-b_i}
 \det\left(\sum_{v=0}^{b_l}(-y_l/x_i)^v\right)_{i,l=1}^r.
\end{equation}
\end{definition}

\begin{lemma}[Characters as constant terms]\label{lem:hookct}
For every $\rho\vdash n$,
\begin{equation}\label{hookct}
 \chi^\lambda(\rho)=\CT P_\lambda(X)\prod_{j\ge1}q_j(X)^{m_j(\rho)}.
\end{equation}
The Laurent polynomial on the right has at most $2\sqrt n$ variables and coordinate degrees at most $n$.
\end{lemma}
\begin{proof}
Indeed the characteristic of the right side is obtained by inserting the complete and elementary generating functions at each $x_i,y_i$. Its $(i,l)$ hook entry becomes $\sum_{v=0}^{b_l}(-1)^v h_{a_i+1+v}e_{b_l-v}=s_{(a_i\mid b_l)}$, and the determinant is $s_\lambda$ by Giambelli. There are at most $2\sqrt n$ variables, and $a_i+1+b_l\le n$ ensures coordinate degrees at most $n$ in \eqref{hookct}. The truncation in \eqref{hookpoly} is useful for this last property.
\end{proof}

\begin{example}\label{ex:hookct}
For $\lambda=(2,1)=(1\mid1)$ one has $P_\lambda=x^{-2}y^{-1}(1-y/x)=x^{-2}y^{-1}-x^{-3}$, so $\chi^\lambda(\rho)$ is the coefficient of $x^2y$ minus the coefficient of $x^3$ in $\prod_jq_j^{m_j(\rho)}$. For $\rho=1^3,\,2\,1,\,3$ the products are $(x+y)^3$, $(x^2-y^2)(x+y)$ and $x^3+y^3$, giving $3-1=2$, $1-1=0$ and $0-1=-1$.
\end{example}

\begin{remark}[The signed objects]
The constant term also has a signed-object interpretation. Choose a permutation $\sigma\in S_r$ and an integer $0\le v_i\le b_{\sigma(i)}$ for each diagonal hook. A cycle of length $j$ chooses one letter from the $x$ or $y$ alphabet and contributes $j$ units to its exponent. The prescribed margins are $a_i+1+v_i$ on $x_i$ and $b_{\sigma(i)}-v_i$ on $y_{\sigma(i)}$. The sign is $\sgn(\sigma)(-1)^{\sum_i v_i}$ times the product of $(-1)^{j-1}$ over cycles choosing leg letters. With the cycles of each length distinguished in order, these are precisely the signed monomials selected in \eqref{hookct}. In a tensor product the same ordered cycles choose one letter in each alphabet; their joint incidence arrays have the prescribed margins in every layer. This is the signed population that the compressed determinant represents; its rational class weights are handled by Section~\ref{sec:integer}.
\end{remark}

\paragraph{Polarization.} Extracting all cycle multiplicities separately from \eqref{hookct} would need one variable for each distinct cycle length. \defn{Polarization} replaces the product over the long cycles by powers of a single linear combination. Fix a short cutoff $J$, and write $\ell=\sum_{j>J}m_j$ and $u=\sum_{j>J}jm_j$ for the number and total length of the long cycles.

\begin{lemma}[Polarization]\label{lem:polar}
For digits $0\le d_j\le m_j$ $(j>J)$ define
\begin{align}
 C_\lambda(\rho,\mathbf d)&=[z^u]\CT P_\lambda(X)\prod_{j\le J}q_j^{m_j}\left(\sum_{j>J}d_jz^j q_j\right)^{\ell},\\
 D_\lambda(\rho,\mathbf d)&=\frac{(-1)^{\ell-\sum d_j}}{\ell!}\prod_{j>J}\binom{m_j}{d_j}\ C_\lambda(\rho,\mathbf d).\label{polar}
\end{align}
Then $\sum_{\mathbf d}D_\lambda(\rho,\mathbf d)=\chi^\lambda(\rho)$. All characters mixed in $C_\lambda(\rho,\mathbf d)$ have the same short multiplicities, moved support and number of long cycles, so in any bound one may replace them by their maximum magnitude times
\begin{equation}\label{polarmass}
 P(\mathbf d)=\frac{(\sum d_j)^{\ell}}{\ell!}\prod_{j>J}\binom{m_j}{d_j},
\end{equation}
and $\sum_{\mathbf d}P(\mathbf d)\le4^{\ell}$.
\end{lemma}
\begin{proof}
The first identity is the monomial difference argument of \eqref{diff}, applied to the long variables; the convention $0^0=1$ covers an empty long part. By Vandermonde's identity $\sum_{\mathbf d}P(\mathbf d)=\sum_{a=0}^{\ell}\binom{\ell}{a} a^{\ell}/\ell!\le(1+e)^{\ell}\le4^{\ell}$.
\end{proof}
For example, with one $4$-cycle and one $5$-cycle, writing $A=z^4q_4$, $B=z^5q_5$, the identity $AB=((A+B)^2-A^2-B^2)/2$ reduces the product to three single-power evaluations. Thus polarization costs at most a factor exponential in the number of long cycles.

\begin{lemma}[Evaluating one term]\label{lem:evalterm}
Each $C_\lambda(\rho,\mathbf d)$, and every partial constant term of it with some coordinates fixed on the grids of Section~\ref{sec:integer}, is computable in polynomial bit time.
\end{lemma}
\begin{proof}
Let $L(x)=\sum_{j\le J}T_jx^j+T\sum_{j>J}d_jz^jx^j$. Each determinant monomial uses every Frobenius variable once. The constant-term and residue operators can therefore be applied to the corresponding row and column variables in each entry
\[
 x_i^{-a_i-1}y_l^{-b_l}\sum_{v=0}^{b_l}(-y_l/x_i)^v\exp(L(x_i)-L(-y_l)).
\]
Extract $[\prod T_j^{m_j}T^{\ell} z^u]$ from the resulting determinant and multiply by the factorials $\ell!\prod m_j!$. Explicitly, the entries lie in the commutative algebra
\[
 \mathcal R=\mathbb Q[T_1,\ldots,T_J,T,z]\big/\bigl(T_j^{m_j+1},\,T^{\ell+1},\,z^{u+1}\bigr)\otimes\mathbb Q[\mathbb Z/M_2\times\mathbb Z/M_3],
\]
of dimension at most $(n+1)^{J+2}M_2M_3=O(n^{J+4})$. The matrix has order $r\le\sqrt n$, so Newton's identities compute its determinant with $O(r^4)$ multiplications in $\mathcal R$ and divisions by integers at most $r$. Clearing the factorial denominators of the entries, every coefficient of every intermediate quantity is a rational of polynomial bit size. The same calculation evaluates any partial constant term with the other coordinates fixed on the grids.
\end{proof}

\paragraph{The two expansions.} We need this evaluation for tensor products and for plethysm. For $t$ character layers the Laurent polynomial is
\begin{equation}\label{CTtensor}
 \left(\prod_{i=1}^t P_{\lambda^{(i)}}(X_i)\right)[w^n]\exp\left(\sum_{j\le n}\frac{w^j}{j}\prod_i q_j(X_i)\right),
\end{equation}
and for the plethysm coefficient of Section~1 it is
\begin{equation}\label{CTpleth}
 P_\nu(X)\left(\prod_i P_{\alpha_i}(Y_i)\right)\prod_i[w_i^{m_i}]\exp\left(\sum_{j\le m_i}\frac{w_i^j}{j}q_j(Y_i) B_i(q_j(X),q_{2j}(X),\ldots)\right),
\end{equation}
where the arguments of $B_i$ are power sums. Expanding the exponentials and using \eqref{hookct} gives the two coefficients as constant terms.

\begin{lemma}[Integrality and size]\label{lem:integral}
Both Laurent polynomials \eqref{CTtensor} and \eqref{CTpleth} have integer coefficients and coordinate degrees at most $n$ (respectively $N$). For a fixed number of layers, alphabets and inner degrees they involve $O(\sqrt n)$ (respectively $O(\sqrt N)$) variables, even for unrestricted endpoints.
\end{lemma}
\begin{proof}
After the substitution $y\mapsto-y$ the signed power sums are differences of ordinary ones, and each Schur function of a difference of alphabets has integer monomial coefficients (by the skew Schur expansion). The exponentials are products of factors $(1-wM)^c$ or $(1-w_i M)^c$ with integral exponents $c$ and monomials $M$. Coefficient extraction therefore preserves integrality. The coordinate-degree bound is the total letter degree, since every exponent before multiplying the hook factors has nonnegative coordinate exponents and the appropriate homogeneous degree. In \eqref{CTpleth} the number of alphabets and inner degrees are fixed; in \eqref{CTtensor} the number of layers is fixed. Hence the total number of Frobenius variables is $O(\sqrt n)$ or $O(\sqrt N)$, even for unrestricted endpoints.
\end{proof}

\begin{definition}[Incidence arrays]\label{def:incidence}
Collect the cycles in \eqref{CTtensor} before expanding the hook factors. A cell $e$ chooses one letter in each alphabet; write $Z_e$ for the product of its letters and let $\epsilon(e)\in\{0,1\}$ be the parity of its number of leg letters. The exponential in \eqref{CTtensor} is
\[
 \prod_{\epsilon(e)=0}(1-wZ_e)^{-1}
 \prod_{\epsilon(e)=1}(1+wZ_e).
\]
Thus its coefficient counts arrays of nonnegative cell occupancies, restricted to $0$ or $1$ in odd cells. Impose the hook margins described after \eqref{hookct}. The sign of an array is just the product of its hook-decoration signs. The signed cardinality is the tensor invariant, and its encoding and sign test have polynomial size for fixed $t$. In this model each object has weight $+1$ or $-1$; no centralizer denominator remains.
\end{definition}
The next result, an incidence-preserving version of the nonintersecting-path cancellation \cite{GV}, cancels all signs arising from one prescribed Giambelli determinant.
\begin{proposition}[Cancellation in one Giambelli determinant]\label{prop:giambellicancel}
For a fixed number of alphabets, fix one in the integral incidence model of \eqref{CTtensor}, and order the tuples of letters in the other alphabets. Give each tuple the parity of its number of leg letters. There is a polynomial-time sign-reversing involution on the decorated arrays whose fixed points are represented by the unselected decorations and semistandard supertableaux \cite{BR} of the selected shape on this ordered alphabet of tuples, with weakly increasing rows and columns, even letters distinct in each column and odd letters distinct in each row. The other decorations and the total multiplicity of every tuple are preserved, so the margins in the unselected alphabets remain satisfied. In particular the signs of the selected determinant disappear entirely.\footnote{Propositions~\ref{prop:multishift} and~\ref{prop:plethincidence} below cancel further signs: the hook shifts of other layers, and every sign of the outer layers in plethysm.}
\end{proposition}
\begin{proof}
\emph{Hook shifts.} For fixed $\sigma$, a tuple of multiplicity $m>0$ in the pair $x_i,y_{\sigma(i)}$ has arm--leg occupancies $(m-1,1),(m,0)$ if even, and $(0,m),(1,m-1)$ if odd. Toggling from the first to the second increases $v_i$ by one. Choose the least occupied tuple in each pair and the first pair with an admissible toggle. The choice is invariant, as are all unselected margins, and the sign changes. A blocked toggle must be in the second state at $v_i=0$, since positive leg occupancy in the first implies $v_i<b_{\sigma(i)}$. Thus survivors have zero shifts. Sort the arm letters along the row and the leg letters below the corner; the least tuple is in the corner. The parity restrictions are exactly the hook's semistandard conditions (including the corner), and reading the row and leg inverts the encoding. The remaining sign is $\sgn(\sigma)$ on the family of hooks $(a_i\mid b_{\sigma(i)})$.

\emph{The permutation sign.} Let the ordered tuples be $1,\ldots,M$, with parity $\epsilon(z)$. Use lattice vertices $(c,z)$ at integer content $c$ and heights $1\le z\le M+1$. Vertical steps decrease the height for $c\le0$ and increase it for $c>0$. A step recording a letter $1\le z\le M$ goes from $(c,z)$ to
\[
 \begin{cases}
 (c+1,z-1+\epsilon(z)),&c<0,\\
 (c+1,z+\epsilon(z)),&c\ge0,
 \end{cases}
\]
provided the endpoint belongs to the lattice. The path $(-b,M+1)\to(a+1,M+1)$ reads the column from bottom to corner and the row from corner to right; vertical steps between letters are forced. Conversely the step restrictions give exactly the hook inequalities: even letters force strict decrease for $c<0$, odd letters strict increase for $c\ge0$. Order the acyclic graph by content and then by its vertical direction. Index paths by source and exchange the tails of the two least-indexed paths through the first common vertex. This preserves all letter multiplicities, exchanges their sinks (arm labels) and reverses $\sgn(\sigma)$. Neither the first intersection nor the two source indices changes, even at a multiple intersection, so the operation is involutive.

For disjoint paths the strictly decreasing $b_j$ force an earlier path below a later one at the latter's source. This order persists, since letter-step height maps are nondecreasing and a reversal would force a shared vertex. The final vertical segments to height $M+1$ force sinks in the same order (the $a_i$ strictly decrease). Thus $\sigma=1$. Assemble the diagonal hooks, writing $T_i(c)$ for their content-$c$ entries. For $c\le0$ the upper endpoint of the earlier path's vertical segment must lie below the lower endpoint of the next:
\[
 T_i(c-1)-1+\epsilon(T_i(c-1))<T_{i+1}(c).
\]
This compares horizontally adjacent boxes, allowing equality only for even letters. For $c>0$ the vertical segments instead give
\[
 T_i(c)<T_{i+1}(c-1)+\epsilon(T_{i+1}(c-1)),
\]
which compares vertically adjacent boxes, allowing equality only for odd letters. These are exactly all cross-hook semistandard inequalities, including the first and last common columns. Conversely they force strict path order at every common column. Thus the disjoint families are precisely the claimed tableaux.

Apply the shift involution when an admissible toggle exists; on its fixed points apply the path involution, decoding back to arrays. Both operations preserve the unselected signs. For fixed $t$, $M\le(2\sqrt n)^{t-1}$ and the path-vertex count is $O(n(M+1))$, so both operations and their inverses take polynomial time.
\end{proof}
The involution preserves the margins of all other alphabets. Further cancellation would have to preserve the semistandard conditions in the selected alphabet as well. Figure~\ref{fig:giambelli-switch} illustrates the tail exchange.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=9mm,y=6.5mm,font=\small]
\foreach \x/\sign in {0/{+},6/{-}}{
  \begin{scope}[xshift=\x*9mm]
  \draw[black!16,very thin] (-1,1) grid (2,4);
  \foreach \c in {-1,0,1,2}{\node[below,font=\scriptsize] at (\c,.94) {$\c$};}
  \foreach \z in {1,2,3,4}{\node[left,font=\scriptsize] at (-1.05,\z) {$\z$};}
  \node[above,font=\footnotesize] at (-1,4.05) {$S_1$};
  \node[above,font=\footnotesize] at (0,4.05) {$S_2$};
  \node[above,font=\footnotesize] at (1,4.05) {$T_2$};
  \node[above,font=\footnotesize] at (2,4.05) {$T_1$};
  \node at (.5,.12) {$\sgn(\sigma)=\sign1$};
  \end{scope}
}
\draw[ink,line width=.85pt] (-1,4)--(-1,3)--(0,2)--(0,1)--(2,1)--(2,4);
\draw[accent,densely dashed,line width=.85pt] (0,4)--(0,2)--(1,2)--(1,4);
\begin{scope}[xshift=54mm]
\draw[ink,line width=.85pt] (-1,4)--(-1,3)--(0,2)--(1,2)--(1,4);
\draw[accent,densely dashed,line width=.85pt] (0,4)--(0,2)--(0,1)--(2,1)--(2,4);
\end{scope}
\foreach \x in {0,6}{\filldraw[fill=white,draw=black,line width=.65pt] (\x,2) circle[radius=2.1pt];}
\draw[<->] (2.7,2.55)--(4.3,2.55);
\end{tikzpicture}
\caption{Tail exchange in Proposition~\ref{prop:giambellicancel}, for shape $(2,2)$ and an even alphabet $1,2,3$. The paths meet first at the circled vertex $(0,2)$. Exchanging their tails switches the sinks and hence the determinant sign, while preserving the multiset of recorded letters $1,1,2,3$. The solid (blue) and dashed (red) paths are indexed by their sources.}\label{fig:giambelli-switch}
\end{figure}

Part of this further cancellation is possible: the hook shifts of the other layers cancel by toggles that keep the tableau semistandard. Let layer~$1$ be the selected alphabet of Proposition~\ref{prop:giambellicancel} and number the others $2,\ldots,t$. Layer $m$ has Durfee size $r_m$, letters $x^{(m)}_i$ (even) and $y^{(m)}_i$ (odd), and decoration $(\sigma_m,v^{(m)})$ with margins $a^{(m)}_i+1+v^{(m)}_i$ on $x^{(m)}_i$ and $b^{(m)}_{\sigma_m(i)}-v^{(m)}_i$ on $y^{(m)}_{\sigma_m(i)}$. A letter of the selected tableau is a tuple $(z_2,\ldots,z_t)$ of letters of layers $2,\ldots,t$, with parity the number of odd coordinates modulo~$2$. Write $\operatorname{ord}_2$ for the $2$-adic valuation.

\begin{lemma}[Free endpoints]\label{lem:freeend}
Let $p<q$ be consecutive letters of opposite parity in the ordered alphabet of a semistandard supertableau $T$. Then $D=T^{-1}(\{p,q\})$ contains no $2\times2$ square, so every connected component $C$ of $D$ is a ribbon. Changing the entry of one endpoint $u(C)$ of $C$ between $p$ and $q$ gives a semistandard supertableau; here $u(C)$ is the northeast endpoint (largest content) if $p$ is even, and the southwest endpoint if $p$ is odd.
\end{lemma}
\begin{proof}
Let $p$ be even and $q$ odd. In a $2\times2$ square filled from $\{p,q\}$, the top left entry is $p$ because $q$ cannot repeat in a row, the entry below it is $q$ because $p$ cannot repeat in a column, and the bottom right entry, which lies to the right of that $q$, can be neither $p<q$ nor $q$, since $q$ cannot repeat in a row. The northeast endpoint $u$ of a ribbon has at most one neighbor in $C$. If it lies to the left it equals $p$, and if it lies below it equals $q$; in both cases $u$ may hold either letter. Since $p,q$ are consecutive, comparisons with entries outside $D$ do not change. The case $p$ odd is the transpose.
\end{proof}

\begin{proposition}[Hook shifts of further layers]\label{prop:multishift}
Fix $\sigma_2,\ldots,\sigma_t$. On the fixed points of Proposition~\ref{prop:giambellicancel} there is a polynomial-time sign-reversing involution that preserves $\sigma_2,\ldots,\sigma_t$, the shape of the selected tableau and all unselected margins except through the hook shifts, and whose fixed points satisfy $v^{(2)}=0$. For $t\ge3$ a second stage, acting on these fixed points, also cancels the hook shifts of layers $3,\ldots,t$ outside the blocks used by the first stage.
\end{proposition}
\begin{proof}
Group the tuple letters into blocks $B(\mathbf i)=\prod_{m=2}^t\{x^{(m)}_{i_m},y^{(m)}_{\sigma_m(i_m)}\}$, $\mathbf i=(i_2,\ldots,i_t)$, ordered lexicographically by $(i_t,\ldots,i_2)$. Inside a block, identify a letter with the binary word whose bit $m-2$ is $0$ for $x^{(m)}_{i_m}$ and $1$ for $y^{(m)}_{\sigma_m(i_m)}$, and order the block by the reflected Gray code $g_k=k\oplus\fl{k/2}$, $0\le k<2^{t-1}$. Write $k+1=2^a(2c+1)$. The last $a+1$ bits of $k$ and $k+1$ differ, as do the last $a$ bits of $\fl{k/2}$ and $\fl{(k+1)/2}$, so $g_k\oplus g_{k+1}=2^a$. Thus consecutive letters differ in exactly one layer, layer $2+\operatorname{ord}_2(k+1)$, and parity alternates: $g_{2c}$ is even and $g_{2c+1}$ odd. Layer~$2$ owns the pairs $\{g_{2c},g_{2c+1}\}$; layer $m\ge3$ owns the pairs $\{g_k,g_{k+1}\}$ with $k$ odd and $\operatorname{ord}_2(k+1)=m-2$. The pairs with odd $k$ are disjoint from one another.

\step{First stage} For each $i_2$ the margin $a^{(2)}_{i_2}+1+v^{(2)}_{i_2}$ is positive, so some block $B(i_2,\mathbf j)$ is occupied; let $\mathbf j^*(i_2)$ be the least, call $B(i_2,\mathbf j^*(i_2))$ the anchor of $i_2$, take its first occupied layer-$2$ pair, the leftmost component $C^*$ of that pair, and $u^*=u(C^*)$ from Lemma~\ref{lem:freeend}. Call $i_2$ blocked if $v^{(2)}_{i_2}=0$ and $T(u^*)$ has layer-$2$ coordinate $x^{(2)}_{i_2}$. At the least unblocked $i_2$ change the layer-$2$ coordinate of $T(u^*)$: from $y^{(2)}_{\sigma_2(i_2)}$ to $x^{(2)}_{i_2}$ with $v^{(2)}_{i_2}\mapsto v^{(2)}_{i_2}+1$ (allowed, since that $y$-margin was positive), or from $x^{(2)}_{i_2}$ to $y^{(2)}_{\sigma_2(i_2)}$ with $v^{(2)}_{i_2}\mapsto v^{(2)}_{i_2}-1$. This moves one unit between the two margins, keeps all other margins, and flips $(-1)^{v^{(2)}_{i_2}}$. The toggle keeps every occupied block and the cell set of every pair, hence every anchor, $C^*$, $u^*$ and the status of every smaller $i_2$. So the first stage is an involution, and its fixed points have $v^{(2)}=0$.

\step{Second stage} On these fixed points and for each $(m,i_m)$ with $m\ge3$, scan the blocks with $m$-th coordinate $i_m$ that are lexicographically larger than the anchor of their own $i_2$, and in them the pairs owned by layer $m$; let $u^*$ be the southwest endpoint of the leftmost component of the first occupied pair. Call $(m,i_m)$ blocked if there is no such pair, or if $v^{(m)}_{i_m}=0$ and $T(u^*)$ has $m$-th coordinate $x^{(m)}_{i_m}$, and toggle at the first unblocked $(m,i_m)$ as before. Anchors are never touched, and the pairs of different layers $m\ge3$ are disjoint, so a toggle changes no other index and no first-stage datum. Both stages take polynomial time, since there are at most $(2\sqrt n)^{t-1}$ tuple letters.
\end{proof}

For $t=3$ a block is ordered
\[
 (x^{(2)},x^{(3)})<(y^{(2)},x^{(3)})<(y^{(2)},y^{(3)})<(x^{(2)},y^{(3)}),
\]
with parities even, odd, even, odd: layer~$2$ owns the first and last pairs, layer~$3$ the middle one. Figure~\ref{fig:freeend} shows a single toggle.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=6mm,y=6mm]
\newcommand{\cellfill}[4]{\draw (#1,-#2) rectangle ++(1,-1); \node[font=\small] at (#1+.5,-#2-.5) {$#3$}; #4}
\foreach \side/\last in {0/p,1/q} {
 \begin{scope}[shift={(\side*6,0)}]
  \fill[black!12] (1,0) rectangle (3,-1); \fill[black!12] (0,-1) rectangle (2,-2);
  \cellfill{0}{0}{a}{}\cellfill{1}{0}{p}{}\cellfill{2}{0}{\last}{}
  \cellfill{0}{1}{p}{}\cellfill{1}{1}{q}{}\cellfill{2}{1}{b}{}
  \draw[line width=.9pt] (2.5,-.5) circle (.42);
 \end{scope}}
\draw[->] (3.6,-1) -- (5.4,-1);
\end{tikzpicture}
\caption{A free-endpoint toggle (Lemma~\ref{lem:freeend}) with $a<p<q<b$, $p$ even, $q$ odd. The shaded cells form one ribbon of $\{p,q\}$-entries; changing its northeast endpoint (circled) from $p$ to $q$ keeps the tableau semistandard. If $p=x_i$ and $q=y_{\sigma(i)}$ in some layer, this lowers $v_i$ by one and reverses the sign.}\label{fig:freeend}
\end{figure}

\begin{example}[What $g((2,1),(2,1),(2,1))=1$ counts]\label{ex:signedkron}
Take $\lambda=\mu=\nu=(2,1)=(1\mid1)$. Each alphabet has one arm letter $x$ and one leg letter $y$, with margins $2+v$ on $x$ and $1-v$ on $y$, where $v\in\{0,1\}$ is the hook shift. After Proposition~\ref{prop:giambellicancel} with $\lambda$ selected, an object is a semistandard supertableau of shape $(2,1)$ whose entries are pairs of a $\mu$-letter and a $\nu$-letter, ordered $xx<yx<yy<xy$ as above, together with the shifts $(v_\mu,v_\nu)$; its sign is $(-1)^{v_\mu+v_\nu}$. There are five objects, three positive and two negative (Figure~\ref{fig:signedkron}), and their signed count is $1=g((2,1),(2,1),(2,1))$. The first stage of Proposition~\ref{prop:multishift} toggles the northeast endpoint of the $\{xx,yx\}$-ribbon in the first row and pairs a positive object with the negative one that has $v_\mu=1$. Two positive objects and one negative object remain. The remaining sign comes from $v_\nu$; the second stage cannot reach it here, since the only block is the anchor.
\end{example}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=7.5mm,y=7.5mm]
\newcommand{\sst}[6]{%
 \begin{scope}[shift={(#1,0)}]
  \ifnum#6=1 \fill[black!12] (0,0) rectangle (2,-1); \fill[black!12] (0,-1) rectangle (1,-2); \fi
  \draw (0,0) rectangle (1,-1); \draw (1,0) rectangle (2,-1); \draw (0,-1) rectangle (1,-2);
  \node[font=\small] at (.5,-.5) {$#2$}; \node[font=\small] at (1.5,-.5) {$#3$}; \node[font=\small] at (.5,-1.5) {$#4$};
  \node[font=\footnotesize,anchor=north] at (1,-2.2) {#5};
 \end{scope}}
\sst{0}{xx}{xx}{yy}{$+$\quad$(0,0)$}{0}
\sst{3}{xx}{xy}{yx}{$+$\quad$(0,0)$}{0}
\sst{6}{xx}{xx}{yx}{$-$\quad$(0,1)$}{0}
\sst{10}{xx}{yx}{xy}{$+$\quad$(0,0)$}{1}
\sst{13}{xx}{xx}{xy}{$-$\quad$(1,0)$}{1}
\draw[<->] (12.15,-.5) -- (12.85,-.5);
\draw[line width=.9pt] (11.5,-.5) circle (.42); \draw[line width=.9pt] (14.5,-.5) circle (.42);
\draw[densely dotted] (9,.4) -- (9,-3);
\end{tikzpicture}
\caption{The signed objects of Example~\ref{ex:signedkron}, with sign and shifts $(v_\mu,v_\nu)$ below each. An entry $zz'$ pairs a $\mu$-letter $z$ with a $\nu$-letter $z'$. The two shaded objects on the right are exchanged by toggling the circled box; the three on the left remain, and their signs sum to $g((2,1),(2,1),(2,1))=1$.}\label{fig:signedkron}
\end{figure}

The same constructions apply to plethysm once \eqref{CTpleth} is written as a signed count without denominators. Write $B_i=\sum_{\beta\vdash d_i}c_{i\beta}s_\beta$ with integers $c_{i\beta}\ge0$, and let $\mathcal U_i$ consist of the pairs $(U,e)$, written simply $U$, with $1\le e\le c_{i\beta}$ and $U$ a semistandard supertableau of shape $\beta\vdash d_i$ on the Frobenius alphabet $x_1,\ldots,x_r$ (even), $y_1,\ldots,y_r$ (odd) of $\nu$, in a fixed order. Let $\operatorname{wt}(U)=\prod_{u}U(u)$ and let $\epsilon(U)$ be the number of odd entries of $U$ modulo~$2$; a letter $z$ of the alphabet $Y_i$ of $\alpha_i$ has parity $\epsilon(z)=1$ exactly for legs. Then $|\mathcal U_i|\le\sum_\beta c_{i\beta}(2r)^{d_i}$ is polynomial in $N$.

\begin{proposition}[Plethysm incidence arrays]\label{prop:plethincidence}
For every $j\ge1$,
\begin{equation}\label{superpleth}
 B_i\bigl(q_j(X),q_{2j}(X),\ldots\bigr)=\sum_{U\in\mathcal U_i}(-1)^{(j-1)\epsilon(U)}\operatorname{wt}(U)^j,
\end{equation}
and the exponential factor of layer $i$ in \eqref{CTpleth} equals
\[
 \prod_{\epsilon(z)=\epsilon(U)}\bigl(1-w_iz\operatorname{wt}(U)\bigr)^{-1}
 \prod_{\epsilon(z)\ne\epsilon(U)}\bigl(1+w_iz\operatorname{wt}(U)\bigr),
\]
over $z\in Y_i$ and $U\in\mathcal U_i$. Hence $a(\boldsymbol\alpha;\nu)$ is the signed number of arrays $(m_{z,U})$ of nonnegative integers, at most $1$ when $\epsilon(z)\ne\epsilon(U)$, with $\sum_{z,U}m_{z,U}=m_i$ in each layer, the hook margins of every $\alpha_i$ in the letters $z$ and of $\nu$ in the entries of the tableaux $U$, and sign the product of the hook-decoration signs. No centralizer denominator occurs. Applying Proposition~\ref{prop:giambellicancel} to each outer layer $i$, with the ordered alphabet $\mathcal U_i$ and parity $\epsilon$, cancels every decoration sign of every $\alpha_i$: the survivors are tuples $(T_i)_i$ of semistandard supertableaux of shapes $\alpha_i$ with entries in $\mathcal U_i$ whose total content in $X$ meets the hook margins of $\nu$, each signed only by the decoration sign of $\nu$.\footnote{For $\nu=(N)$ no sign remains, and the count reduces to $\prod_i s_{\alpha_i}(1^{c_i})$ semistandard tableaux with $c_i=\langle B_i,h_{d_i}\rangle$.}
\end{proposition}
\begin{proof}
For $\tilde y=(-1)^{j-1}y^j$ one has $(-\tilde y)^k=(-y)^{jk}$, so $q_{jk}(X)$ is $q_k$ evaluated at $x_l\mapsto x_l^j$, $y_l\mapsto(-1)^{j-1}y_l^j$. Since $B_i(q_1(X),q_2(X),\ldots)=\sum_{U}\operatorname{wt}(U)$ is the Berele--Regev expansion of hook Schur functions \cite{BR}, this substitution gives \eqref{superpleth}. Write $q_j(Y_i)=\sum_z(-1)^{(j-1)\epsilon(z)}z^j$. Then the exponent in \eqref{CTpleth} is $\sum_{z,U}\sum_j(-1)^{(j-1)(\epsilon(z)+\epsilon(U))}(w_iz\operatorname{wt}(U))^j/j$, which is $-\log(1-w_iz\operatorname{wt}(U))$ for equal parities and $\log(1+w_iz\operatorname{wt}(U))$ otherwise. Expanding the product and the hook factors gives the arrays, as in Definition~\ref{def:incidence}. Proposition~\ref{prop:giambellicancel} preserves the multiplicity of every letter of the unselected alphabet, here every $U$, so the $\nu$-margins and the other layers are untouched, and it applies to the layers one at a time.
\end{proof}

\begin{example}\label{ex:superpleth}
Let $B=h_2$ and $r=1$. The semistandard supertableaux of shape $(2)$ on $x_1<y_1$ are $x_1x_1$ and $x_1y_1$, since $y_1$ cannot repeat in a row. For $j=2$, \eqref{superpleth} gives $x_1^4-x_1^2y_1^2$, and indeed $h_2(q_2,q_4)=\frac12\bigl((x_1^2-y_1^2)^2+x_1^4-y_1^4\bigr)=x_1^4-x_1^2y_1^2$.
\end{example}

For the local corrections in Theorem~\ref{thm:transfer} we use the cycle index instead of the incidence arrays. Sum over the multiplicities of a fixed set of short cycle lengths; we call this partial sum \defn{pooling}. The weight of a label is the moved support of the remaining nonidentity cycles (or the remaining nonidentity block types). All pooled types will induce only cycles of bounded length in every alphabet; short types may alternatively be kept in the label and charged their support. In addition to the multiplicities a label records the polarization digits for the long lengths. Whenever an outer block of size $j$ induces target cycles, charge its induced moved support; the total outer moved support is bounded by the charged target support, except for pooled types whose lengths in each alphabet are bounded by a fixed constant. The identity multiplicity is always pooled. Thus after pooling, a final label of weight $s>0$ has $O(\sqrt s\log(s+2))$ bits, and there are at most $\exp(O(\sqrt{s+1}))$ valid labels of weight at most $s$. For the latter assertion, there are only a fixed number of types per possible size, so the multiplicity patterns are bounded by products of partition numbers. A digit vector specifies a subpartition of the long part in an alphabet, with weight $O(s)$ (choose the polarization cutoff to include every length induced by a pooled type); a fixed number of these also costs only $\exp(O(\sqrt s))$. All short pooled multiplicities can be summed over polynomially many possibilities. For example, a uniform padding for labels of weight $s>0$ is $K_s=2^{C\lceil\sqrt{s}\rceil\lceil\log_2(s+2)\rceil}$, with $C$ fixed sufficiently large for the chosen alphabets and block types. Enumerate actual labels when forming a main term, and use the padded ranks only for local capacity queries.

\begin{proposition}[Refinement and truncation]\label{prop:compiler}
For either expansion \eqref{CTtensor} or \eqref{CTpleth}, with a fixed number of alphabets, fixed inner degrees in the block case, and a fixed choice of pooled types, write $M=\sum_i V_i$ for the polarized, pooled expansion, $s(i)$ for the weight of a label, and $H_d=\sum_{s(i)\le d}V_i$. Then:
\begin{enumerate}
\item Each $V_i$ is computable in polynomial bit time. For any fixed choice of pooled types, the main term $H_d$ takes $n^{O(1)}\allowbreak\exp(O(\sqrt{d+1}))$ bit operations, with $N$ in place of $n$ in plethysm. At full support it gives the exact integer.
\item For $d_*=\min(n,\lfloor\log_2(n+2)\rfloor^2)$, the integer admits the integral presentation \eqref{integerexp}. The carries $b_v$ have local polynomial-time evaluation and polynomial capacities. Their number is at most $\exp(O(\sqrt n\log n))$, and their blocks have polynomial-time ranks and capacity prefixes. Splits can be assigned lower capacity zero and merges upper capacity zero.
\end{enumerate}
\end{proposition}
\begin{proof}
For (1) use \eqref{polar} and the determinant evaluator; for the main term enumerate the \emph{unpolarized} patterns of weight at most $d$, and apply \eqref{diff} to their characters, keeping the fixed number of pooled and short counts as polynomial factors. Each individual difference grid has size $\exp(O(\sqrt d))n^{O(1)}$, as does the number of such patterns. Exact extraction and multiplication of the rational coefficients use factorial denominators and polynomial bit lengths.

For (2), start with the grid switches of \eqref{grid}. \step{Multiplicity prefixes} On the all-$M_2$ array, fix the residue coordinates and expose component multiplicities. Replace each exposed exponential by its chosen term and extract the remaining degree. For the tensor prefix $(m_1,\ldots,m_{j-1})$ this gives
\[
 \prod_{k<j}\frac{A_k^{m_k}}{m_k!}\ [w^{n-\sum_{k<j}km_k}]
 \exp\!\left(\sum_{k\ge j} A_kw^k\right),\qquad A_k=\frac{\prod_i q_k(X_i)}{k}.
\]
For the block expansion expand each fixed $B_i$ into its power-sum monomials first, and perform the same operation for each component $(i,j,\tau)$, where $\tau\vdash d_i$. This uses the fixed number of outer degree variables $w_i$ of \eqref{CTpleth}. Once the block counts are fixed, all induced cycle multiplicities are determined.

\step{Digit prefixes} Let $I$ be the exposed long lengths in one alphabet, with specified digits $d_j$. Put $c_I=\prod_{j\in I}(-1)^{m_j-d_j}\binom{m_j}{d_j}$. Before applying the hook prefactor and short powers, summing \eqref{polar} over the unexposed digits replaces the long factor by
\begin{equation}\label{partialdigits}
 c_I[T^{\ell}z^u]\left(
 \exp\!\left(T\sum_{j\in I}d_jz^jq_j\right)
 \prod_{\substack{j>J\\j\notin I}}\left(\exp(Tz^jq_j)-1\right)^{m_j}
 \right).
\end{equation}
Indeed $[T^{\ell}]\exp(TL)=L^{\ell}/\ell!$, and independently in every unexposed coordinate the binomial theorem gives $\sum_{d=0}^m(-1)^{m-d}\binom md e^{dZ}=(e^Z-1)^m$. The arrays are truncated at $T$-degree $\ell$ and $z$-degree $u$. This evaluates partial values in polynomial bit time over the finite residue algebra, including negative or zero weights. Once the digits are fixed, the entrywise determinant computation evaluates any partially eliminated residue array. All these replacements preserve their local sums exactly.

\step{Residue elimination and merging} Sum out one residue coordinate at a time using the partial determinant ($O(n)$ entries per block). Merge the finitely many pooled short counts (polynomially many combinations), then merge the labels of the main term through $d_*$. The latter takes $n^{O(1)}e^{O(\sqrt{d_*+1})}$ time by (1).

\step{Block access} The six operations (grid switch, multiplicity split, digit split, residue merge, short-count merge, main-term merge) have polynomial list sizes by the formulas above. Rank blocks by stage, then fixed-width residue assignments and sorted sparse multiplicity and digit fields padded to $O(\sqrt n\log n)$ bits; reject infeasible or noncanonical prefixes. Each stage has at most $e^{O(\sqrt n\log n)}$ slots. For list-size bounds $r_*,s_*$ the capacities are $r_*-1,s_*-1$, with zero lower capacity for splits and zero upper capacity for merges. Accept $r_*-r$ initial positions and $r-1+b_v$ crossings in a block of old length $r$ (padding has zero correction). Sum the constant capacities over the stage intervals for totals and prefixes. This gives \eqref{integerexp} by \eqref{floorid}; all arguments apply with $N$ for fixed block types.
\end{proof}

\paragraph{Transfer for the refined expansions.} Proposition~\ref{prop:compiler} supplies the local carries, prefix access, padded counts of labels at each support and rounding overhead of Theorem~\ref{thm:transfer}(3). In all its fixed-alphabet applications we need only a positive normalization $A$ with $\log A=\Omega(n)$, $H_{d_*}\ge Ae^{-o(d_*)}$ and one of the indicated rational envelopes at each support. The theorem then gives counting, precision and sampling (with $N$ in the block case). The explicit test uses rational capacities, e.g. \eqref{finitecount}; an estimate of a signed tail alone does not certify counting.

\subsection{Character energies and aggregate evaluation}\label{sec:energies}
Consider the squared-character mass of all conjugacy classes moving exactly $s$ letters. Direct evaluation visits $p_{\ge2}(s)$ classes, which grows exponentially in $\sqrt{s}$. The determinant below computes every support mass at once, in polynomial time. Its coefficients will bound the unevaluated terms of a multiplicity, and its aggregate version will give cumulative probabilities for whole output families.

For a fixed set of positive lengths $J_0$ define
\[
 E_{\lambda,\mu}(\mathbf y)=
 \sum_{\rho\vdash n}\frac{\chi^\lambda(\rho)\chi^\mu(\rho)}{z_\rho}
 \prod_{j\in J_0}y_j^{m_j(\rho)}.
\]
The main case is $J_0=\{1\}$, denoted by $E_{\lambda,\mu}(y)$. For $\lambda=\mu$, its coefficient $\mathcal E_\lambda(s)=[y^{n-s}]E_{\lambda,\lambda}(y)$ is the exact squared-character mass at moved support $s$; its sum is one.

\begin{theorem}[Mixed and multivariate character energies]\label{prop:energy}
For fixed $J_0$, the entire polynomial $E_{\lambda,\mu}(\mathbf y)$ is computable in deterministic polynomial bit time in $n$. For an evaluated set of classes contributing $a$ to a Kronecker coefficient, let $\mathcal E_i^{\mathrm{rem}}(s)$ denote the residual squared-character mass of layer $i$ at support $s$, and let $Z_s$ bound the remaining centralizers on that support. Then
\begin{equation}\label{adaptive}
 |g(\lambda_1,\lambda_2,\lambda_3)-a|
 \le\sum_s\sqrt{Z_s \mathcal E_1^{\mathrm{rem}}(s)\mathcal E_2^{\mathrm{rem}}(s)\mathcal E_3^{\mathrm{rem}}(s)}.
\end{equation}
\end{theorem}
\begin{proof}
Expand at $y_j=1$. For a vector $\mathbf k=(k_j)_{j\in J_0}$ let $\delta$ be the partition with these multiplicities, and $u=|\delta|$. The coefficient of $\prod_j(y_j-1)^{k_j}$ is
\begin{equation}\label{energymoment}
 \frac1{z_\delta}\sum_{\sigma\vdash n-u}\frac{\chi^\lambda(\delta\cup\sigma)\chi^\mu(\delta\cup\sigma)}{z_\sigma}
 =\frac1{z_\delta}\sum_{\tau\vdash n-u}\chi^{\lambda/\tau}(\delta)\chi^{\mu/\tau}(\delta).
\end{equation}
The first equality with the coefficient uses $\binom{m_j(\rho)}{k_j}/(j^{m_j}m_j!)=1/(j^{k_j}k_j!\,j^{m_j-k_j}(m_j-k_j)!)$. Restriction to $S_{n-u}\times S_u$ and character orthogonality on the first factor give the displayed equality. The right side is $z_\delta[p_\delta(X)p_\delta(Y)]$ of \eqref{branchdet} with $w_d=1$. Set the other power sums to zero and extract the fixed number of coefficients by polynomial arithmetic or interpolation. There are at most $(n+1)^{|J_0|}$ choices of $\mathbf k$. The determinant entries are obtained by the recurrence for $h_j$, and factorial denominators and polynomial degrees bound the bit lengths.

For $J_0=\{1\}$ this simplifies to a single determinant. With $b_i=\lambda_i+r-i$ and $c_i=\mu_i+r-i$, set
\begin{equation}\label{energyQ}
 Q_{\lambda,\mu}(x)=\det\left(\sum_{0\le d\le\min(b_i,c_j)}\frac{x^{b_i-d}}{(b_i-d)!(c_j-d)!}\right)_{i,j=1}^r.
\end{equation}
Then
\[
 E_{\lambda,\mu}(y)=\sum_{j=0}^n j![x^j]Q_{\lambda,\mu}(x)(y-1)^j.
\]
For \eqref{adaptive}, write each residual summand as $\sqrt{z_\rho}\prod_i(\chi^{\lambda_i}(\rho)/\sqrt{z_\rho})$, bound one factor by its supportwise Euclidean norm, and apply Cauchy--Schwarz to the other two. The residual masses are computed by subtracting the evaluated terms from the exact energies.
\end{proof}

For the counting certificate, pool lengths $1,2,3$ and let $\gamma$ be the remaining type of support $u>0$ and length $\ell$. Write $s=2a+3b+u$, $c=n-s$ and $Z_0=c!2^aa!3^bb!$. Every mixed long type of support $u$ and length $\ell$ has centralizer at most $u^\ell$, so each mixed character in layer $i$ is bounded by $\sqrt{Z_0u^\ell \mathcal E_i(s)}$. After summing the pooled short counts, a bound for the label $\eta=(\gamma,\mathbf d^{(1)},\mathbf d^{(2)},\mathbf d^{(3)})$ is
\[
 w_\eta=\frac{A_{u,\ell}}{z_\gamma}\prod_{i=1}^3 P(\mathbf d^{(i)}),\qquad
 A_{u,\ell}=\sum_{2a+3b\le n-u}\left\lceil\sqrt{Z_0u^{3\ell}\prod_i\mathcal E_i(s)}\right\rceil_{2^{-n^2}}.
\]
Here $\lceil x\rceil_\delta$ rounds up to a multiple of $\delta$; this is exact integer square-root arithmetic. The bound follows by multiplying the three character bounds, dividing by $Z_0z_\gamma$, and using \eqref{polarmass}. It permits the individual capacity prefixes of Lemma~\ref{lem:prefixcap}. In fact the same computation works for any nonnegative rational prefactor $A_{u,\ell}$ of polynomial bit length and any fixed number $t$ of polarization vectors.

For clarity, order the labels first by $(u,\ell)$, then by the multiplicities and finally by their digits. Counts of multiplicity blocks are coefficients of $\prod_{j\ge4}\sum_m(m+1)^t x^{jm}v^m$. Their weighted sums use $\prod_{j\ge4}\sum_m x^{jm}v^m/(j^m m!)$, multiplied by $A_{u,\ell}(\sum_{\mathbf d}P(\mathbf d))^t$, where the digit sum depends only on $\ell$ by Vandermonde's identity. For a multiplicity prefix remove the fixed factors and shift the two degrees. Within a fixed type a digit prefix with sum $b_0$ and remaining multiplicity $m_0$ has total scalar mass equal to the exposed binomial factors times
\[
 \frac1{\ell!}\sum_{j=0}^{m_0}\binom{m_0}{j}(b_0+j)^\ell.
\]
The sums have polynomially many terms. Exposing one multiplicity or digit at a time therefore gives rank access and exact rational prefix sums in polynomial bit time. The numerical certificate must also account for the refinement and main-term merge capacities.

We next aggregate the energies over a population of output diagrams. Pad all partitions of $n$ to length $n$ and use the occupied sites $S_\nu=\{\nu_i+n-i:1\le i\le n\}\subseteq\{0,\ldots,2n-1\}$. A set of diagrams can be specified by required sites $\mathcal R$, forbidden sites $\mathcal F$, and conditions on a fixed number of additive site statistics $\sum_{b\in S_\nu}\phi_j(b)$, with polynomially bounded nonnegative integer $\phi_j(b)$. Require a polynomial-time test of the resulting statistic values; then the conditions are imposed by exact coefficient selection. Such populations include cylinders in the lexicographic order of occupancy strings. We call them \defn{occupancy families}; their unions below will always be disjoint and polynomial in number.

\begin{theorem}[Aggregate character calculus]\label{thm:aggregate}
For an occupancy family $\mathcal C\subseteq\calP_n$, both
\begin{equation}\label{aggregates}
 F_{\mathcal C}(X)=\sum_{\nu\in\mathcal C}f^\nu s_\nu(X),\qquad
 E_{\mathcal C}(\mathbf y)=\sum_{\nu\in\mathcal C}E_{\nu,\nu}(\mathbf y)
\end{equation}
are accessible in polynomial bit time: the first at any rational power-sum specialization of polynomial bit length, and the second as an entire polynomial for fixed $J_0$. The same assertion holds for a polynomially long disjoint union of occupancy families. In particular the Plancherel mass and the aggregate support energies of such a population are exactly computable.
\end{theorem}
\begin{proof}
For $F_{\mathcal C}$ use the straight-minor version of \eqref{branchdet}:
\begin{equation}\label{eventdet}
 \det\left(\sum_{b=0}^{2n-1}w_b h_{b-n+i}(X)\frac{1}{(b-n+j)!}\right)_{i,j=1}^{n}
 =\sum_{\nu\subseteq(n^n)}s_\nu(X)\frac{f^\nu}{|\nu|!}\prod_{b\in S_\nu}w_b.
\end{equation}
The determinant expansion selects a set of $n$ sites. Every such set corresponds to a partition in the square, by listing sites in decreasing order and subtracting $n-i$. Set forbidden weights to zero, and mark required weights by an extra variable. Substitute $w_b\mapsto w_b z^b$ and select degree $n+\binom n2$ to obtain size $n$. Include the other additive statistics as additional monomial markers. Extract the coefficients meeting all conditions and multiply by $n!$.

For the energy calculation take the common kernel $K(X,Y;1)$ on the $2n$ sites.
Let $D_{\mathcal R}$ be the diagonal matrix with entry $0$ on required sites and $1$ elsewhere; set $w_b=0$ for forbidden sites. Multilinearity of the determinant gives
\begin{equation}\label{aggregatedet}
 \det\bigl(D_{\mathcal R}+t\operatorname{diag}(w_b)K(X,Y)\bigr)
 =\sum_{\mathcal R\subseteq S\subseteq\mathcal F^c}
 t^{|S|}\prod_{b\in S}w_b\det K(X,Y)_{S,S}.
\end{equation}
Selecting $|S|=n$ and $\sum S=n+\binom n2$ imposes the partition degree; the same monomial markers select the remaining conditions. The resulting determinant sum is exactly the sum of \eqref{branchdet} with $\lambda=\mu=\nu$ over the population. Apply the extraction in \eqref{energymoment} to recover the aggregate energy polynomial. For $J_0=\{1\}$ put $p_1(X)=x$, $p_1(Y)=1$, with other power sums zero, and use \eqref{energyQ}; only the markers $t,z,x$ are needed for a cylinder. Required sites need no extra marker in this case.

The coefficient selections have polynomial bit cost by the weighted-minor calculation in Section~\ref{sec:eval}. Finally $\mathcal E_\nu(0)=(f^\nu)^2/n!=\pi_n(\nu)$, so the coefficient $[y^n]E_{\mathcal C}(y)$ gives Plancherel mass.
\end{proof}

The geometric and content conditions used below can also be imposed by these coefficient selections. For an exterior cutoff $1\le l<n$ with $l^2>n$ (the case $l\ge n$ is automatic), let $k$ be the number of rows exceeding $l$. The site $h=n+l-k$ is unoccupied and exactly $k$ occupied sites exceed it; these conditions characterize $k$. The horizontal excess is $\sum_{b\in S_\nu,b>h}(b-h)-\binom k2$. For columns, reflect the holes: $S_{\nu'}=\{2n-1-b:b\notin S_\nu\}$. Counts and sums over holes are differences from the corresponding full-site sums. Since $l^2>n$, the row and column thresholds do not meet (no box lies beyond the square in both coordinates). Thus a polynomially long disjoint union over the row and column counts imposes the exterior bound. If a content condition is needed, put $C_1(\nu)=\sum_{(i,j)\in\nu}(j-i)$ and $C_2(\nu)=\sum_{(i,j)\in\nu}(j-i)^2$. For $b_i=\nu_i+n-i$,
\[
 \begin{aligned}
 2C_1(\nu)&=\sum_i\big((b_i-n)(b_i-n+1)-(-i)(-i+1)\big),\\
 C_2(\nu)&=\sum_i\big(J(b_i-n)-J(-i)\big),\quad J(x)=x(x+1)(2x+1)/6.
 \end{aligned}
\]
They are selected by the additive statistics $\sum b_i^2$ and $\sum b_i^3$, together with the fixed size statistic. These formulas follow by summing along rows. An initial segment in the lexicographic order of occupancy strings is a disjoint union of at most $2n$ cylinders. Both conditions and cumulative output events therefore fit the same computational theorem.

\begin{corollary}[Truncated multiplicities over output populations]\label{cor:aggregatehead}
For ordinary tensor or fixed-inner-degree plethystic expansions, let $H_d(\nu)$ be the unrounded main term from Proposition~\ref{prop:compiler}, with the same pooling choice for every output. Then $\sum_{\nu\in\mathcal C}f^\nu H_d(\nu)$ is exactly computable in $n^{O(1)}\exp(O(\sqrt{d+1}))$ bit time (with $N$ in place of $n$ for plethysm).
\end{corollary}
\begin{proof}
In the main term computation replace every target character $\chi^\nu(\rho)$ by $z_\rho[p_\rho]F_{\mathcal C}$. The finite-difference algorithm and Theorem~\ref{thm:aggregate} evaluate this quantity at the same cost as the original single-character main term, up to polynomial factors. Enumerate the same valid patterns and pooled counts; linearity proves the identity. No output partition enumeration is needed.
\end{proof}

\paragraph{Bernstein extraction.} For $\lambda=(h,\alpha)$, $k=n-h$, Bernstein's identity and the induced-character formula give
\begin{equation}\label{bernsteinshared}
 s_\lambda=\sum_{i=0}^{\ell(\alpha)}(-1)^ih_{h+i}s_{\alpha/(1^i)},\qquad
 \chi^\lambda(\rho)=\sum_{i,\gamma\vdash k-i}(-1)^i\chi^{\alpha/(1^i)}(\gamma)\prod_j\binom{m_j(\rho)}{m_j(\gamma)}.
\end{equation}
The binomials choose the cycles on the skew factor; the other factor is trivial. Conjugation multiplies the character by $\sgn(\rho)$. For the full inducing module, the first-row hooks give the useful dimension comparison
\begin{equation}\label{rowhookshared}
 \binom nh f^\alpha/f^\lambda=\prod_{j\le h}\left(1+\frac{\alpha'_j}{h-j+1}\right)\le\exp\left(\frac{n-h}{h-L_\alpha+1}\right)\quad(h\ge L_\alpha).
\end{equation}
The second identity in \eqref{bernsteinshared} is a moment transform. For any class weights $c_\rho$, define
\[
 B_\gamma(c)=\sum_{\rho\vdash n}c_\rho\prod_j\binom{m_j(\rho)}{m_j(\gamma)}.
\]
If $\lambda=(n-k,\alpha)$, then $\sum_\rho c_\rho\chi^\lambda(\rho)=\sum_{i,\gamma\vdash k-i}(-1)^i\chi^{\alpha/(1^i)}(\gamma)B_\gamma(c)$. For a column twist $c_\rho$ by $\sgn(\rho)$. Whenever the moments through weight $k$ are accessible in $n^{O(1)}e^{O(\sqrt{k+1})}$ bit time, so is the sum: there are $\sum_{v\le k}p(v)$ moments and each skew character uses the difference grid \eqref{diff}, whose size is bounded by the same sum of partition numbers. This transform will serve both ordinary and refined row sums, in addition to the following boundary algorithm.

\subsection{Exact computation near the boundary}
The same moment extraction gives exact boundary evaluation without hypotheses on the other two labels.
\begin{proposition}[Exact evaluation near a row or column]\label{thinexact}
For $\lambda,\mu,\nu\vdash n$ and $k=n-L_\nu$, $g(\lambda,\mu,\nu)$ is computable in $\exp(O(\sqrt k))n^{O(1)}$ bit operations. In particular, for each fixed $C$, the range $k\le C\log^2(n+2)$ gives a polynomial-time exact evaluator and hence a counting rule by the rank interval of the resulting integer.
\end{proposition}
\begin{proof}
Conjugate two labels if necessary. Apply the moment transform with $c_\rho=\chi^\lambda(\rho)\chi^\mu(\rho)/z_\rho$. By \eqref{energymoment},
\[
 B_\gamma(c)=\frac1{z_\gamma}\sum_{\tau\vdash n-|\gamma|}\chi^{\lambda/\tau}(\gamma)\chi^{\mu/\tau}(\gamma).
\]
As in that calculation the sum is extracted from \eqref{branchdet}, now using \eqref{diff} in each alphabet at bidegree $(|\gamma|,|\gamma|)$. The common moment-transform bound gives the asserted time. In binary impose $n\le(1+\ell(\lambda)+\ell(\mu)+\ell(\nu))^K$ for fixed $K>0$ before any $n$-polynomial work.
\end{proof}

\section{Row sums and conjugation representations}\label{sec:rowsums}
Sections~\ref{sec:integer} and~\ref{sec:engine} reduce counting to the single inequality $h\ge B_-$ of Theorem~\ref{thm:transfer}. For row sums every term is an integer, so no refinement is needed and the question is purely analytic: which positive part of $\sum_\rho\chi^\lambda(\rho)$ outweighs the rest? We answer it for all $\lambda$, and work with products of characters throughout, since their sum over conjugacy classes is also a nonnegative integer (a multiplicity against the conjugation representation). The first rule counts every list, including zero values. A bound on the number of ribbon chains gives a second rule acting directly on the signed tableaux.\footnote{Roichman's character formula \cite{RoiKL} gives another exact form, $R(\lambda)=\sum_{T}W(\operatorname{Des}T)$ over standard tableaux of shape $\lambda$, with $W$ a function of the descent set alone. It would be a rule if $W\ge0$, but $W$ takes negative values. For $n\le9$ some nonnegative weight on descent sets has the same sums for every $\lambda$, that is, $\sum_\rho p_\rho$ is a nonnegative combination of ribbon Schur functions; we know no rule for such a weight.}
\begin{theorem}[Unrestricted row sums]\label{thm:rows}
For every nonempty list $\lambda^{(1)},\ldots,\lambda^{(t)}\vdash n$, with $t$ part of the input, the number
\[
 R(\boldsymbol\lambda)=\sum_{\rho\vdash n}\prod_{a=1}^t\chi^{\lambda^{(a)}}(\rho)
\]
belongs to $\sharpP$. It is the cardinality of a recognizable subset of an interval of length at most $3R$, with polynomial-time uniform-witness sampling in expectation when $R>0$. A relative approximation of error $2^{-b}$ costs $(nt)^{O(1)}\exp(O(\sqrt{b+1}))$ bit operations. 
\end{theorem}
\uses{Lemmas~\ref{lem:reserve} and~\ref{compress}, Section~\ref{sec:eval}, and Roichman's bound \eqref{roich}. Nothing about rational refinement is needed.}

The case $t=1$ is Theorem~\ref{thm:main}(i). The quantity $V=\sum_a(n-L_{\lambda^{(a)}})$ determines the proof. For $V\ge n/100$, character decay makes a short main term positive, and we compress the remaining ribbon contributions. For $V<n/100$, the diagrams are close to rows or columns; fixed points shared by their residual shapes supply a different positive population. Both constructions must be uniform in $t$.
\subsection{The Euler product and short-cycle asymptotics}
Write $p_{\ge2}(s)$ for the number of partitions of $s$ without ones. For a diagram $\lambda$ put $r_\lambda=\chi^\lambda/f^\lambda$ and $v_\lambda=n-L_\lambda$. In a list of $t$ diagrams set $F=\prod_a f^{\lambda^{(a)}}$, $v_a=v_{\lambda^{(a)}}$, and $Z=\sum_a v_a/n$. Roichman's bound \cite{Ro} gives an absolute $c>0$ such that
\begin{equation}\label{roich}
 |r_\lambda(\rho)|\le\exp(-c v_\lambda s/n),\qquad s=n-m_1(\rho),\quad n>4.
\end{equation}
The following form of approximate factorization (compare Biane \cite{Biane}) retains uniformity even for arbitrarily many character layers.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}llll@{}}\toprule
Regime & Condition & Positive population & Key estimate\\\midrule
Large defect & $V\ge n/100$ & classes of bounded support & Roichman's bound \eqref{roich}, Lemma~\ref{compress}\\
Near a row or column & $V<n/100$ & shared fixed points & ratio bound \eqref{ratio}\\
Direct ribbons & $15\lceil n^{1/4}\rceil L_\lambda\le n$ & identity ribbon tableaux & ribbon bound \eqref{ribbon}\\\bottomrule
\end{tabular}
\caption{The three row-sum rules. The first two together cover every list of shapes (Theorem~\ref{thm:rows}); the third acts on the original signed ribbon tableaux for almost all single shapes (Theorem~\ref{directrow}).}\label{tab:rowregimes}
\end{table}

\begin{remark}[Formalization]
The proof of the case $t=1$ given in Sections~\ref{sec:eval} and~\ref{sec:rowsums} has been formalized in Lean (Section~\ref{sec:lean}), following the same three regimes (large defect, near a row, near a column; the formal large-defect main term uses support $O(\log n)$), with Roichman's bound \eqref{roich} as the only hypothesis.
\end{remark}

\begin{remark}[Encoding]
Theorem~\ref{thm:rows} is a unary statement: the verifier runs in time polynomial in $n$. Pak's Conjecture~8.3 \cite{Pak} is therefore refuted in the unary model. For partitions written in binary, $n$ can be exponential in the input length, and the question remains open; the direct ribbon rule of Theorem~\ref{directrow} applies in binary under the degree condition stated there.
\end{remark}

\begin{lemma}[Disjoint-cycle comparison]\label{lem:indep}
Let $a_j=\prod_a r_{\lambda^{(a)}}(j,1^{n-j})$. For support $s\le c_0n$, with $c_0>0$ absolute and sufficiently small,
\[
 \left|\prod_a r_{\lambda^{(a)}}(\rho)-\prod_{j\ge2}a_j^{m_j(\rho)}\right|\le C\,s^3Z n^{-1}e^{-csZ/2}.
\]
For $s>c_0n$ the bound $2e^{-csZ}$ holds. At every support the difference is also at most $ts^2/n$.
\end{lemma}
\begin{proof}
Choose the prescribed cycles independently and uniformly. In each irreducible layer the class averages act by scalars, so the expected normalized trace of their product is the product of single-cycle traces. The collision probability is at most $s^2/(2n)$, proving the last bound by telescoping over layers.

For the sharper bound, orient a longest side as a row (conjugation introduces the same sign in both terms). Put $z=v_\lambda/n$ in one layer. By \eqref{contents}, a transposition fixes a subspace of codimension $O(z)f^\lambda$; intersecting at most $s$ such subspaces bounds the trace difference by $O(sz)$. If $J$ letters are repeated, the product moves at least $s-2J$ letters, so \eqref{roich} also bounds the difference by $2e^{-cz(s-2J)}$. Together these give $Csz e^{-czs+2czJ}$ (separately for $sz\le1$ and $sz>1$). The repeat probabilities during exposure are bounded by $p=s/(n-s)$. Successive conditioning gives, for $u=e^{2cz}$,
\[
 \E(u^J\one_{J>0})\le spu(1+p(u-1))^{s-1}.
\]
For $s\le c_0n$, $p(u-1)\le cz/2$, so the one-layer error is $Czs^3n^{-1}e^{-czs/2}$. In the telescoping identity for the product, every untouched layer contributes at most $e^{-cz_as}$ by \eqref{roich}. Summing over the replaced layer gives $Cs^3Zn^{-1}e^{-csZ/2}$. For $s>c_0n$ use \eqref{roich} on both products.
\end{proof}

Suppose $Z\ge1/100$. Since $|a_j|\le e^{-cZj}$, summing Lemma~\ref{lem:indep} over types gives, uniformly in the length of the list,
\begin{equation}\label{euler}
 R/F=\prod_{j=2}^n(1-a_j)^{-1}+O(n^{-1}).
\end{equation}
Indeed $p(s)=e^{O(\sqrt s)}$ and $Ze^{-csZ/4}$ is bounded for $s\ge2$; both tails past $c_0n$ are exponentially small. The product is bounded below by the positive constant $\prod_{j\ge2}(1+e^{-cj/100})^{-1}$. Thus a fixed-support main term $H_D=\sum_{s(\rho)\le D}\prod_a\chi^{\lambda^{(a)}}(\rho)$ is at least $c_1 F$, for sufficiently large fixed $D$ and all large $n$. We shall use this lower bound to pay for compressed ribbon corrections. The complementary case $Z<1/100$ needs a different main term, because \eqref{euler} is then not uniform.

Figure~\ref{fig:euler} illustrates the Euler-product approximation at a finite degree.

\begin{figure}[tbp]\centering

\caption{Exact row sums of the character table of $S_{24}$ compared with the Euler product \eqref{euler} for all $1485$ partitions with $24-L_\lambda\ge8$. Filled dots: defect at least $12$, median relative difference $0.47\%$. Open circles: defect $8$ through $11$, median $2.66\%$. Relative differences are divided by the exact normalized row sum. The diagonal is equality. The product diverges for the trivial shape, while $R((n))=p(n)$.}\label{fig:euler}
\end{figure}

\begin{corollary}[Transposition-length expansion]\label{rowasymptotic}
For a sufficiently small absolute $c>0$, every fixed $k\ge 0$, and $L_\lambda\le cn$,
\[
 \frac{R(\lambda)}{f^\lambda}=\sum_{n-\ell(\rho)\le k}r_\lambda(\rho)+O_k\bigl((L_\lambda/n)^{k+1}\bigr).
\]
In particular, the first correction is $r_\lambda(2,1^{n-2})=\sum_{(i,j)\in\lambda}(j-i)/\binom{n}{2}$.
\end{corollary}
\begin{proof}
There are at most $p(j)\le2^j$ types of transposition length $j$ (subtract one from each nontrivial part). Take $A$ from the F\'eray--\'Sniady estimate \cite{FS}, $|r_\lambda|\le(A\max(L,j)/n)^j$, and choose $c<\eta$ with $2A\eta<1/2$. For $k<j\le L$, we have $2AL/n\le 2Ac<1$, giving a geometric sum $O_k((L/n)^{k+1})$; for $L<j<\eta n$ the sum is $O(2^{-L})$. Roichman bounds the remaining sum by $e^{-\Omega(n)}$. Since $L\ge\sqrt n$, these last terms are negligible. Use \eqref{contents} for the first correction.
\end{proof}

\subsection{Compression when the total defect is large}\label{sec:largedefect}
Lemma~\ref{lem:indep} makes the sum over classes of bounded support positive; this is the main term. It remains to encode the corrections, the classes of larger support, without enumerating them. The idea is to strip most of the cycles of a class by the Murnaghan--Nakayama rule and charge what is left, the \defn{residual character}, to a small fraction of a block of standard tableaux. Fix a cycle type of support $s>D$. Retain its $A$ heaviest distinct nontrivial lengths, with all their multiplicities, and remove the other ribbons, including the fixed points. The retained weight $m$ satisfies $m\ge\min(s,A\sqrt{s/2})$, since there are at most $\sqrt{2s}$ distinct lengths. In each layer the remaining shape $\gamma_a$ has size $m$. If its tuple has large total defect, each residual character product occupies a small fraction of its branching block by Roichman's bound. If the total defect is small, the entire tuple population is rare. We construct a rank for this exceptional population first.

\step{Small total defect} Choose independent uniform tableaux of the $t$ shapes, let $\gamma_a$ be the shapes occupied by the first $m$ entries, and put $K=\sum_a(m-L_{\gamma_a})$. There are absolute rational $\delta>0$ and $c_2>0$ such that, for $Z\ge1/100$ and all sufficiently large $m$,
\begin{equation}\label{badprefix}
 \Prob(K\le\delta m)\le e^{-c_2m}.
\end{equation}
Put $m_0=\lfloor m/2\rfloor$ and let $Q_{m_0}(\gamma)$ be the probability that the first $m_0$ boxes form a row or column. Branching and the trivial and sign projections give $\E Q_{m_0}(\gamma_a)=\E_{\sigma\in A_{m_0}}r_{\lambda^{(a)}}(\sigma)$. For the fixed-point count $J$ of this alternating group, $\E\binom Jj\le2/j!$ for $j\ge1$. Thus \eqref{roich} and the binomial expansion of $e^{c\zeta_a J}$ give $\E Q_{m_0}(\gamma_a)\le e^{(-cm_0+C)\zeta_a}$, $\zeta_a=v_a/n$.

For defect $\kappa=m-L_\gamma$, orient the longest side as a row. Delete any $m_0$ first-row entries, slide the others right and standardize: the remaining row entries move from weakly earlier positions, preserving column inequalities. The deleted labels and skew tableau recover the original tableau and the selected positions. Hence
\[
 Q_{m_0}(\gamma)\ge\binom{m-\kappa}{m_0}/\binom m{m_0}\ge3^{-\kappa}\qquad(\kappa\le m/4).
\]
On $K\le\delta m$ the product of these probabilities is at least $3^{-\delta m}$, with expectation at most $e^{(-cm_0+C)Z}$ by independence. Since $Z\ge1/100$, small fixed $\delta$ proves \eqref{badprefix}, uniformly in $t$.

Rank the exceptional tuples by the occupancy-prefix method of Section~\ref{sec:eval}: the straight-minor specialization of \eqref{branchdet} gives $f^{\gamma_a}f^{\lambda^{(a)}/\gamma_a}$ summed over required and forbidden sites with $|\gamma_a|=m$. The largest occupied and smallest unoccupied sites are $n-1+\gamma_{a,1}$ and $n-\ell(\gamma_a)$. Enumerate their $O(n^2)$ pairs to obtain counts by defect, convolve the $t$ tables through $\lfloor\delta m\rfloor$, and expose the combined occupancy bits. This counts completions of every prefix without listing shapes. The straight and skew ranks of Section~2.2 finish the encoding.

\step{Encoding the residual characters} For each tuple of ribbon-removal chains, the remaining character product $c$ is computable by \eqref{diff} with at most $(n+1)^A$ evaluations per layer. Its $|c|$ signed units have sign $\sgn(c)$ times the product of the ribbon signs. Rank the tableau tuples by their removal prefixes of length $n-m$, then by the remaining fillings. Canonical ribbon filling embeds the removal chains in the prefixes. A prefix has $b=\prod_a f^{\gamma_a}$ completions, and $|c|\le b$; removal prefixes pass only through straight shapes, so $b$ and all branch counts along the prefix come from \eqref{hookupdate}. Thus each signed unit can be represented by one completion of that prefix.

\step{The total reservation} Set $q_s=2^{-6\lceil\sqrt s\rceil}$. Fix $A$ large and then $D$ large so that $e^{-c_2m}$ and $e^{-c\delta m}$ are both at most $q_s$. If $K\le\delta m$, the preceding exceptional-family rank stores the signed units in $\fl{q_sF}$ positions, since they inject into the exceptional tableaux. If $K>\delta m$, \eqref{roich}, applied at rank $m$ to the retained type with no fixed points, bounds their number in this prefix by $q_sb$. Use Lemma~\ref{compress} with $C=1$ and $\vartheta=q_s$ to store these units in a second $\fl{q_sF}$ positions. In both cases the inverse tests the ribbon prefix and the local unit and recovers its sign. For all support-$s$ types the total slot requirement is at most $2p_{\ge2}(s)\fl{q_s F}$. Summing over $s>D$ costs at most $c_1 F/2$ for sufficiently large fixed $D$. Type ranks come from the partition recurrence; the capacity is constant within each support group. The main term $H_D\ge c_1F$ is computable by \eqref{diff}. Lemma~\ref{lem:reserve} now applies.

\subsection{Shared cycles at the thin ends}\label{sec:thin}
When $V=\sum_a v_a\le n/100$, the positive part comes from fixed points shared by the residual shapes, rather than from bounded moved support. Orient each diagram as $(n-v_a,\tau_a)$ or its transpose; write $\epsilon_{aj}=1$ in the former case and $(-1)^{j-1}$ in the latter. Let $\epsilon_j=\prod_a\epsilon_{aj}$ and set
\[
 P(x)=\prod_{j\ge1}(1-\epsilon_jx^j)^{-1},\quad C_k(u)=[x^u]P(x)(1-x)^{-k},\quad F_0=\prod_a f^{\tau_a}.
\]
The product $P$ enumerates either all partitions or partitions into distinct odd parts. In the latter case use $1+x^j=(1-x^{2j})/(1-x^j)$ to obtain
\[
 \prod_{j\text{ odd}}(1-x^j)^{-1}\prod_{j\text{ even}}(1+x^j)^{-1}=\prod_{j\text{ odd}}(1+x^j).
\] In particular its coefficients are nonnegative.

\begin{example}[The standard representation]\label{ex:standard}
The simplest thin end shows the mechanism. For $\lambda=(n-1,1)$ one has $\chi^\lambda(\rho)=m_1(\rho)-1$. Marking one fixed point gives $\sum_\rho m_1(\rho)=\sum_{k\ge1}p(n-k)$, so
\[
 R(n-1,1)=\sum_{k\ge2}p(n-k)-\bigl(p(n)-p(n-1)\bigr).
\]
The negative term counts partitions of $n$ with no part equal to $1$. Removing the smallest part $k\ge2$ of such a partition is a bijection onto the pairs $(k,\sigma)$ with $\sigma\vdash n-k$ whose parts are all at least $k$. The negative population is therefore cancelled exactly against part of the positive one, and
\[
 R(n-1,1)=\#\bigl\{(k,\sigma):\ 2\le k\le n,\ \sigma\vdash n-k,\ \sigma\text{ has a part smaller than }k\bigr\},
\]
which is $0,1,2,5,8,15,23$ for $n=2,\ldots,8$. The fixed points shared by the residual shape play the role of the main term; in general they are shared by several layers and by residual shapes that are not single boxes, which is what the words $W_j$ below record.
\end{example}

Apply \eqref{bernsteinshared} to each layer, writing $\sigma_a$ for the core after removing a vertical $i_a$-strip. Record each cycle selected by at least one layer by its nonempty subset of incident layers. Thus for every length $j$ we have an ordered word $W_j$ of $b_j$ nonempty subsets of $[t]$; let $m_{aj}$ be the occurrences of $a$. Require $\alpha_a=(1^{m_{a1}}2^{m_{a2}}\cdots)\vdash v_a-i_a$. Put $I=\sum i_a$, $u=\sum j b_j$. The row sum is the sum, over these strips and words, of
\begin{equation}\label{word}
 (-1)^I\prod_a\chi^{\sigma_a}(\alpha_a)\,\prod_j\epsilon_j^{b_j}\ [x^{n-u}]P(x)\prod_j(1-\epsilon_j x^j)^{-b_j}.
\end{equation}
Indeed, among $m$ available cycles of length $j$, select the union of $b_j$ cycles in $\binom m{b_j}$ ways, and assign its ordered incidence word. The generating function of $\binom m{b_j}\epsilon_j^m$ gives the indicated coefficient. This derivation counts a shared cycle only once, however many layers use it.

Both the main term and its signed corrections are evaluated by one recurrence, which counts the ways the incidence words cover the columns of each length. For fixed column counts $b_j$, let $w_j$ be the number of columns of length $j$ still empty, and let $K_a(\mathbf m)$ be a layer weight for selecting $m_j$ columns of each length. Define
\begin{equation}\label{incidencedp}
 N_t(\mathbf w)=\one_{\mathbf w=0},\quad
 N_{a-1}(\mathbf w)=\sum_{\mathbf m,\mathbf r}K_a(\mathbf m)N_a(\mathbf w-\mathbf r)
 \prod_j\binom{w_j}{r_j}\binom{b_j-w_j}{m_j-r_j}.
\end{equation}
The two binomials choose the newly occupied and already occupied columns; inadmissible binomials are zero. In particular let $A_k$ count length-$k$ words of nonempty subsets of $[t]$ in which each layer $a$ occurs in exactly $v_a$ letters. Use $b_1=k$, no other columns and $K_a(m_1)=\one_{m_1=v_a}$, so $A_k=N_0(k)$. This positive specialization ranks words even with variable $t$: successively rank the number of new columns, the two subsets and the remaining rows by the summands of the recurrence. For signed evaluation of \eqref{word}, put $i=v_a-\sum_j jm_j$, $\alpha=(1^{m_1}2^{m_2}\cdots)$ and use the polynomial layer weight
\[
 K_a(\mathbf m)=(-y)^i\langle s_{\tau_a},e_i p_\alpha\rangle,
 \qquad \langle s_{\tau_a},e_i p_\alpha\rangle
 =\sum_{\theta\vdash i}\frac{(-1)^{i-\ell(\theta)}}{z_\theta}\chi^{\tau_a}(\theta\cup\alpha).
\]
Put $K_a=0$ if $i<0$. Extract $[y^I]N_0((b_j)_j)$ and multiply by the common cycle-index factors of \eqref{word}. Thus the same recurrence counts positive words, ranks their completions, and evaluates signed weights.

The part of \eqref{word} with no strip removed and only fixed points used is the positive main term $H=F_0\sum_{k\le V}A_k C_k(n-k)$. For all other terms put
\[
 d=I+\sum_{j\ge2}(j-1)b_j,\qquad k=u+I\le V.
\]
Expand every incidence letter of length $j$ into $j$ consecutive copies, then append $i_a$ copies of $\{a\}$ in layer order. This yields a word counted by $A_k$; given $k,I,(b_j)_{j\ge2}$, it is invertible (the appended letters recover the strip sizes). Encode ribbon chains on $\sigma_a$ and the vertical strip by canonical tableaux of $\tau_a$, transposing back when necessary. The coefficient in \eqref{word} is encoded by a partition from $P$ and one weak composition entry $jz$ for each used $j$-cycle; its sign is the corresponding $\epsilon_j^z$. For fixed $k,d,I,(b_j)_{j\ge2}$ the signed set therefore injects into $F_0 A_k C_{k-d}(n-k+I)$ slots. The loss $d$ reduces the number of composition positions. Summing the number of choices of multiplicities by $p(d-I)$, reserve
\begin{equation}\label{wordcap}
 B=F_0\sum_{1\le d\le k\le V}\sum_{I=0}^d p(d-I) A_k C_{k-d}(n-k+I).
\end{equation}
Invalid encodings occupy empty slots.

For example, with one used fixed point in layer $1$, one used $2$-cycle shared by both layers, and a strip of size one in layer $2$, the incidence word $(1)(12)$ expands to $(1)(12)(12)(2)$. Here $k=4$ and $d=2$.

Use the positive specialization of \eqref{incidencedp} to rank the $A_k$ factor of each block. The partition and composition factors use coefficient recurrences, and the tableau factors are tableaux of the straight shapes $\tau_a$, ranked by \eqref{hookupdate}. Decoding rejects unless the repeated-letter groups are constant and have the recorded lengths, the appended letters are the prescribed singleton suffix, the removed boxes form the specified vertical strips, the tableaux are canonical ribbon fillings of the indicated shapes, and every composition entry for a $j$-cycle is divisible by $j$. Thus the block totals and the image test in \eqref{wordcap} are polynomial in $nt$, without enumerating nonempty subsets of $[t]$.

We now bound the capacity in \eqref{wordcap} relative to the positive main term. For either partition product $P$, for every $\varepsilon_0>0$ there is a constant $A_{\varepsilon_0}$ such that
\begin{equation}\label{ratio}
 \frac{C_{k-1}(u+1)}{C_k(u)}\le\varepsilon_0+\frac{k+A_{\varepsilon_0}}{u+1}\qquad(k\ge1).
\end{equation}
Here is a proof that works for both products. Write $p_*(j)=[x^j]P$ and $G(h)=\sum_{j\le h}p_*(j)$. Marking and deleting one distinct part in a partition of $h$ gives an injection into partitions of smaller weight (the missing weight recovers the part). Shapes with at most $D$ distinct parts are only polynomially many for fixed $D$, whereas $G(h-1)\ge e^{\Omega(\sqrt h)}$ using distinct odd parts. Letting $D$ increase shows $p_*(h)=o(G(h-1))$. Consequently $(h+1)G(h+1)\le((1+\varepsilon_0)h+A_{\varepsilon_0})G(h)$. Convolve with $(1-x)^{-(k-1)}$, using $(j+1)[x^{j+1}](1-x)^{-(k-1)}=(j+k-1)[x^j](1-x)^{-(k-1)}$. This yields $(u+1)C_k(u+1)\le((1+\varepsilon_0)u+A_{\varepsilon_0}+k-1)C_k(u)$. Subtract $(u+1)C_k(u)$ and use $C_k(u+1)-C_k(u)=C_{k-1}(u+1)$. This proves \eqref{ratio}.

For $V\le n/100$, take $\varepsilon_0$ small and $n$ sufficiently large: the right side of \eqref{ratio} is at most $1/16$ whenever $k\le V$ and $u\ge n-V-1$. Monotonicity of $C_{k-1}$ gives the same bound without raising the argument when $k\ge2$. For $k=1$ use $C_0(u)=p_*(u)=o(G(u-1))=o(C_1(u))$. In \eqref{wordcap} lose $d$ positions, raising the argument on $I$ of the steps. The ratio to the corresponding main term is at most $16^{-d}$. As $\sum_{I=0}^d p(d-I)\le2^d$, the entire capacity is at most $H/7$. If $V=0$, evaluate $[x^n]P$ directly, including its possible zero values. Otherwise reservation applies, with the main term and capacity explicitly computable.

\paragraph{Precision and completion of the integral theorem.}
Both row-sum regimes now have the geometric tail required by Theorem~\ref{thm:transfer}(2): in the large-defect case it is $F\sum_{s>D'}p(s)e^{-cs/100}$, relative to \eqref{euler}; in the thin case it is $O(8^{-D'})$ relative to the fixed-point main term by \eqref{wordcap}. Their main terms have the same $(nt)^{O(1)}e^{O(\sqrt{D'+1})}$ bit cost. For support use \eqref{diff}; for loss use the signed recurrence \eqref{incidencedp} at each $I,k,(b_j)_{j\ge2}$, retaining $y$-degree at most $I$. Replacing $j\ge2$ by $j-1$ encodes each bounded submultiplicity by a partition of weight at most $D'$. The states and transitions (including strip partitions and $m_{aj},r_j$) therefore number $(nt)^{O(1)}e^{O(\sqrt{D'+1})}$, and the characters have moved support at most $2D'$; use \eqref{diff} again. All bit lengths are polynomial in $nt$. The common geometric-tail cutoff is $D'=\min(n,\lceil C(b+1)\rceil)$; full support or loss is exact. At the finitely many exceptional ranks $n<n_0$, the full sum over the at most $p(n_0)$ types costs polynomial time in $t$. This completes Theorem~\ref{thm:rows} and Theorem~\ref{thm:main}(i), using only the extraction and branching tools of Sections~\ref{sec:integer}--\ref{sec:engine} and Roichman's estimate. The stronger ribbon estimates below concern direct cancellation and rational multiplicities.

\begin{corollary}[Exact evaluation at the thin ends]\label{rowexactend}
For total defect $V=\sum_a(n-L_{\lambda^{(a)}})\le n/100$, the sum $R$ is exactly computable in $(nt)^{O(1)}\exp(O(\sqrt{V+1}))$ bit operations. In particular a single row sum with $n-L_\lambda=O(\log^2(n+2))$ is in FP in unary encoding.
\end{corollary}
\begin{proof}Retain all losses through $V$ in the shared-cycle calculation. Every configuration has loss at most $V$, and the evaluation bound of the preceding paragraph applies.\end{proof}
\subsection{Direct cancellation on ribbon tableaux}
The rule of Sections~\ref{sec:largedefect}--\ref{sec:thin} never touches the ribbon tableaux themselves: it counts the corrections in compressed form. For almost all $\lambda$ the signed ribbon tableaux can instead be cancelled directly, by an explicit sign-reversing involution. This needs an injection of the negative ribbon tableaux, with their signs and an efficient inverse. The same branching estimate will later control large-support characters in Section~5.

The beta-set coordinates used in Section~3 give a direct link between the determinant and these chains. In the Jacobi--Trudi determinant with rows indexed by beads $b_i=\lambda_i+r-i$, the operator $p_j^\perp=j\partial/\partial p_j$ lowers a single row index by $j$, by the derivation rule and $j\partial h_a/\partial p_j=h_{a-j}$. If the destination is occupied, the determinant vanishes by equality of rows; otherwise reordering the rows contributes $(-1)^h$, where $h$ is the number of crossed beads. This is exactly removal of a $j$-ribbon of height $h$. In the infinite shifted beta set the nonnegative beads are the Frobenius arms and the negative holes are $-b-1$ for Frobenius legs $b$. A sequence of these derivative choices records precisely a signed ribbon history. This supplies a local particle--hole interpretation of character extraction and of the chain codes used below.
\begin{lemma}[Ribbon branching and compression]\label{river}\label{ribbonfibre}
For a nonidentity type $\rho$ of support $s$ with $k$ nontrivial cycles of lengths $j_1,\ldots,j_k$, set $q=\fl{(n-s)/2}$, $p=n-s-q$, $L=L_\lambda$, $F=f^\lambda$ and
\[
 \alpha_s^2=L^{2s}\frac{p!q!}{(p+s)!(q+s)!},\qquad
 C=\prod_{i=1}^k(2\lceil\sqrt n\rceil+j_i).
\]
The number of ribbon objects in the order $1^q,j_1,\ldots,j_k,1^p$ is at most $F\alpha_s C$, and in particular
\begin{equation}\label{ribbon}
 |r_\lambda(\rho)|\le (20L/n)^s n^{k/2}.
\end{equation}
If $\alpha_s C\le1$, the objects inject into two intervals of length $\fl{\alpha_s C F}$ with polynomial-time image tests and inverses. Independently they inject into $\calT_\lambda$ by canonical ribbon filling. In particular the interval lengths can be $\fl{t_{s,k}F}$ or $\fl{t_sF}$ whenever the respective bound is at most one, where
\begin{equation}\label{ribbonrefined}
 t_{s,k}=\alpha_s(2\lceil\sqrt n\rceil+s/k)^k\le t_s=\alpha_s(2\lceil\sqrt n\rceil+2)^{s/2}.
\end{equation} 
\end{lemma}
\begin{proof}
Write an object as $(P,W,S)$, with $P\in\calT_\mu$, a ribbon chain $W:\mu\to\xi$ and $S\in\calT_{\lambda/\xi}$, where the endpoint sizes are $q,q+s$. In beta coordinates a diagram has at most $\sqrt n$ beads on the nonnegative side and $\sqrt n$ holes on the negative side. A downward move has at most $2\sqrt n$ choices; an upward move of length $j$ at most $2\sqrt n+j$ (including crossings of the origin). Thus $C$ is a mixed-radix chain bound from either endpoint.

Let $Q=(L^L)$ and $F(D)=f^D/|D|!$. The square-enclosure inequality of Chan--Pak \cite[Corollary~3.3]{CP} gives $F(\lambda/\xi)/F(\lambda/\mu)\le F(Q/\xi)/F(Q/\mu)$. Rotating $Q/\eta$ by a half-turn gives a straight shape, and the hook formula yields $F(Q/\eta)=F(Q)F(\eta)\prod_{(i,j)\in\eta}(L^2-(i-j)^2)$. Hence
\[
 \frac{F(\mu)F(Q/\xi)}{F(\xi)F(Q/\mu)}=\prod_{(i,j)\in\xi/\mu}\bigl(L^2-(i-j)^2\bigr)\le L^{2s},
\]
and writing $f^D=|D|!\,F(D)$ with $|\mu|=q$, $|\xi|=q+s$, $|\lambda/\xi|=p$,
\begin{equation}\label{branchratio}
 \frac{f^\mu f^{\lambda/\xi}}{f^\xi f^{\lambda/\mu}}\le L^{2s}\frac{q!\,p!}{(q+s)!\,(p+s)!}=\alpha_s^2\le(eL/n)^{2s}.
\end{equation}
(This is the branching argument of \cite{T}.)
Since $p+q=n-s$ and $|p-q|\le1$, the product $(p+s)!(q+s)!/(p!q!)=\prod_{i=p+1}^{p+s}i(n+1-i)$ consists of $s$ central terms of the symmetric unimodal sequence $i(n+1-i)$. It is at least $(n!)^{2s/n}\ge(n/e)^{2s}$. For $X=f^\mu f^{\lambda/\xi}$, $Y=f^\xi f^{\lambda/\mu}$, use $X\le\alpha_s\sqrt{XY}$ and Cauchy--Schwarz over chains. By branching, $\sum_W f^\mu f^{\lambda/\mu}$ and $\sum_W f^\xi f^{\lambda/\xi}$ are each at most $CF$, using the two directional chain bounds. Thus the number is at most $\alpha_s CF$. Using the separate directional bounds improves this to $F(eL/n)^s(2\sqrt n)^k e^{s/(4\sqrt n)}$, which gives \eqref{ribbon}.

The same ratio supplies the explicit injection. Test the straight-shape inequality $f^\mu/f^\xi<\alpha_s$ by squaring, with $f^\mu,f^\xi$ from the hook-length formula. If it holds, fix $S$ and order tableaux by removal, with block length $b=f^\xi$; this case, including its block offsets, uses only straight-shape counts \eqref{hookupdate}. Otherwise $f^\mu/f^\xi\ge\alpha_s$, and \eqref{branchratio} forces $f^{\lambda/\xi}/f^{\lambda/\mu}\le\alpha_s$; fix $P$ and order tableaux by addition, with block length $b=f^{\lambda/\mu}$. Only this second case uses skew counts. The chain code and the rank of the remaining tableau are in $[0,C)\times[0,\fl{\alpha_sb})$. Apply Lemma~\ref{compress} with $\vartheta=\alpha_s C$ separately in the two directions. Canonical ribbon filling and recovery of the ribbon boundaries give the unconditional injection. The two coarser bounds follow by AM--GM on $C$ and $2\lceil\sqrt n\rceil+x\le(2\lceil\sqrt n\rceil+2)^{x/2}$ for $x\ge2$; reject unused ranks in the enlarged intervals.
\end{proof}

The product of the compressed tableau intervals gives a single packing criterion; the support-only test is its coarser specialization.

\begin{theorem}[Weighted ribbon packing]\label{ribbonpacking}
Let $t\ge1$ and partitions $\lambda^{(i)}\vdash n$. Write $F_i=f^{\lambda^{(i)}}$, and for the bounds in \eqref{ribbonrefined} put
\[
 B_i(s,k)=\min(F_i,2\lfloor t_{i,s,k}F_i\rfloor),\qquad
 B_i(s)=\min(F_i,2\lfloor t_{i,s}F_i\rfloor).
\]
Let $w_\rho$ be nonnegative integer weights with polynomial-time computable values and prefix sums in each $(s,k)$ group, where $s=n-m_1(\rho)$ and $k=\ell(\rho)-m_1(\rho)$. Put $w_0=w_{1^n}$. If
\begin{equation}\label{weightedpackrefined}
 \sum_{s=2}^n\sum_{k=1}^{\lfloor s/2\rfloor}
 \left(\sum_{\rho:\,s(\rho)=s,\,\ell(\rho)-m_1(\rho)=k}w_\rho\right)
 \prod_i B_i(s,k)\le w_0\prod_i F_i,
\end{equation}
then the weighted signed set of $t$ ribbon tableaux of common type has an explicit sign-reversing involution, with polynomial-time recognizable positive fixed points. Their number is $\sum_\rho w_\rho\prod_i\chi^{\lambda^{(i)}}(\rho)$. The following coarser test suffices with weight prefixes specified only by support:
\begin{equation}\label{weightedpacktest}
 \sum_{s=2}^n\left(\sum_{\rho:\,n-m_1(\rho)=s}w_\rho\right)\prod_i B_i(s)\le w_0\prod_iF_i.
\end{equation}
Both constructions take polynomial bit time in $n$, $t$ and the bit length of the weights.
\end{theorem}
\begin{proof}
By Lemma~\ref{ribbonfibre}, in each layer use the shorter of the canonical tableau interval and the two compressed intervals. If $t_{i,s,k}>1$ the minimum is $F_i$, so only the canonical filling is needed. Adjoin a rank $0\le u<w_\rho$ for the weight. The product of the intervals has length $w_\rho\prod_iB_i(s,k)$. Order these intervals first by $(s,k)$ and then by type. The weight prefix sums locate each interval in polynomial time. Inequality~\eqref{weightedpackrefined} embeds their disjoint union in the identity population $[0,w_0)\times\prod_i\calT_{\lambda^{(i)}}$. The sign-reversing involution of Section~2 pairs every negative object with its reserved identity object. Its inverse tests the compressed ranks and recovers the ribbon chains. For unit weights the group counts and prefixes are partition counts with prescribed size and length (subtract one from each part). Finally $B_i(s,k)\le B_i(s)$; using the coarser intervals and ordering only by support gives the second test by the identical construction.
\end{proof}

\begin{theorem}[Direct ribbon cancellation]\label{directrow}
Set $b_n=\lceil n^{1/4}\rceil$. On a polynomial-time decidable domain containing every partition passing the refined packing test \eqref{weightedpackrefined} with unit weights, in particular those with $n\ge16$ and $15 b_n L_\lambda\le n$, the signed Murnaghan--Nakayama set for $R(\lambda)$ admits an explicit polynomial-time sign-reversing involution whose fixed points are positive ribbon tableaux, with polynomial-time decidable fixed-point membership. The construction uses only ribbon chains, straight and skew tableau ranking, and integer arithmetic; its domain has uniform exceptional probability $\exp(-\Omega(n^{1/4}))$ and Plancherel exceptional probability $\exp(-\Omega(n^{3/4}\log n))$, and works for binary partition lists as well, with the size condition below.
\end{theorem}
\begin{proof}
Remove ribbons in order $1^q,j_1,\ldots,j_k,1^p$ with $p+q=n-s$, $|p-q|\le1$, as in Lemma~\ref{river}. Use \eqref{weightedpackrefined} with $t=1$ and unit weights, so the left side is $\sum_{s,k}p_{\ge2}(s,k)B_1(s,k)$, where $p_{\ge2}(s,k)$ counts partitions of $s$ into $k$ parts at least two. For binary input first require $n\le(1+\ell(\lambda))^4$. Since $t_{s,k}\le t_s$, a simpler sufficient test, with $a_s=\fl{t_sf^\lambda}$, is
\begin{equation}\label{directrowtest}
 t_s\le1,\qquad 2\sum_{s\ge2}p_{\ge2}(s)a_s\le f^\lambda.
\end{equation}
The side condition first becomes nonempty at $n=15^4$ and is empty for $15^4<n<57\,600$. The refined test certifies the square $(27^{27})$, and the coarser test certifies $(40^{40})$: replacing the floors by rational upper bounds for the square roots gives normalized capacities below $0.958$ and $0.996$, respectively. Since $2\lceil\sqrt n\rceil+2\le3\sqrt n$ for $n\ge16$, Lemma~\ref{river} gives $t_s\le(e\sqrt3 b_n L_\lambda/n)^s\le3^{-s}$. Since $\sum_{s\ge2}p_{\ge2}(s)x^s=\prod_{j\ge2}(1-x^j)^{-1}-1$, evaluation at $x=1/3$ gives $2\sum_{s\ge2}p_{\ge2}(s)3^{-s}=0.380\ldots\le 2/5$. Apply Theorem~\ref{ribbonpacking} and the side tails at $h=\Theta(n^{3/4})$ (Lemma~\ref{lem:tails}); $n\le L_\lambda\ell(\lambda)$ and $15b_n L_\lambda\le n$ imply $\ell(\lambda)\ge15b_n$, so the binary condition holds throughout the claimed sufficient window.
\end{proof}

\begin{corollary}[Multi-layer ribbon cancellation]\label{ribbonproduct}
Fix $t\ge 1$. If any single shape $\lambda^{(i)}$ passes the unit-weight refined test of Theorem~\ref{ribbonpacking} (in particular, if it passes \eqref{directrowtest}), then the signed set of $t$-tuples of Murnaghan--Nakayama ribbon tableaux of common cycle type for $R(\boldsymbol{\lambda})$ admits a polynomial-time sign-reversing involution with positive fixed points. In particular, the entire $\lambda$-row of the tensoring matrix of the conjugation representation $\mathbb C[S_n]$ admits one direct tableau involution uniformly over all column shapes $\mu\vdash n$.
\end{corollary}
\begin{proof}
In \eqref{weightedpackrefined} use unit weights, the refined bound for the qualifying layer and $F_l$ for each other layer. After dividing by the product of the other dimensions the test is exactly the one-layer refined test.
\end{proof}

\begin{corollary}[A side threshold for direct cancellation]\label{ribbonthreshold}
For fixed $t\ge1$ put
\[
 a_t=\frac{1}{2\sqrt2}(1+2^t)^{-1/(2t)}.
\]
For every fixed $0<a<a_t$, all sufficiently large ranks admit the direct ribbon rule for $R(\boldsymbol\lambda)$ whenever each $L_{\lambda^{(i)}}\le a n^{3/4}$. The complement of this one-coordinate shape family has uniform probability $\exp(- (\pi a/\sqrt6+o(1))n^{1/4})$ and Plancherel probability at most $\exp(-(a/2+o(1))n^{3/4}\log n)$. Moreover $a_t\to1/4$ as $t\to\infty$.
\end{corollary}
\begin{proof}
For fixed $s,k$ the bound \eqref{ribbonrefined} gives
\[
 t_{i,s,k}\le (2a+o(1))^s 2^k n^{-(s-2k)/4}.
\]
Thus only the type $(2^k)$ with $s=2k$ survives in the upper limit of the normalized capacity sum. Uniformly in $s$, the support-only bound $t_{i,s}\le((e\sqrt2+o(1))a)^s$ supplies summable domination, since $a_t<1/4$ and the number of types is $e^{O(\sqrt s)}$. Hence \eqref{weightedpackrefined}, divided by $\prod_i F_i$, has upper limit at most
\[
 2^t\sum_{k\ge1}(2\sqrt2 a)^{2tk}<1.
\]
Solving the geometric-series inequality gives the stated threshold. It improves the support-only test $2^t(\prod_{j\ge2}(1-(2\sqrt2 a)^{tj})^{-1}-1)<1$ by retaining the number of cycles. The side probabilities follow from Lemma~\ref{lem:tails} (append a long row for the uniform lower bound). The limit of $a_t$ is immediate.
\end{proof}

\section{Kronecker coefficients and plethysm}\label{sec:costs}

In the Kronecker character sum a $j$-cycle contributes a class-size factor of order $n^j$. The product of normalized characters must compensate for this factor. Short cycles may contribute substantially, and their interactions cannot in general be discarded. Lemmas~\ref{lem:orbit} and~\ref{lem:large} bound these interactions at small and large support. The section then takes two routes.
\begin{itemize}
\item \emph{One character at a time} (Section~\ref{sec:tensors}). Under mild content bounds each of three characters pays a third of every class size, H\"older's inequality bounds every term at once, and the three-cycle classes give an explicit positive main term. This proves Theorem~\ref{thm:main}(ii) in a few pages.
\item \emph{Joint estimates} (Sections~\ref{sec:pools}--\ref{sec:halves}). Without content bounds the short cycles must be pooled across the three layers, and Lemma~\ref{lem:pool} separates the pooled sum from the corrections that meet a long cycle. This proves the content-free windows of Theorem~\ref{thm:geometry} and the splitting of tensor squares.
\end{itemize}
Plethysm (Section~\ref{sec:plethysm}) uses the same separation lemma with the cycle types of a wreath product. Throughout, write a type as $1^{n-s}\gamma$, where $\gamma$ has no ones, $s=|\gamma|$ and $k=\ell(\gamma)$, and abbreviate $r_\lambda(1^{n-s}\gamma)$ to $r_\lambda(\gamma)$. Its class size is $(n)_s/z_\gamma$. 

For all later applications a core with $E_l=o(n)$ and $l=O(n^{1/2+\xi})$ supplies $\log f^\lambda\ge(1/2-\xi-o(1))n\log n$: hook lengths in the core are at most $2l$, and its tableaux extend to the full diagram. We use this one dimension bound when checking that the rounding and carry capacities are negligible.

\subsection{Orbit costs and the core of a diagram}
All estimates in this section start from Stanley's formula, which writes a normalized character as a sum over factorizations $\pi=\sigma\tau$ of colorings of the cycles of $\sigma$ and $\tau$. The group generated by $\sigma$ and $\tau$ splits the moved letters into \defn{joint orbits}. An orbit containing $k_o$ cycles of $\pi$ has \defn{deficit} $k_o-1$, and the estimate keeps a factor for each unit of deficit; in the connected-component expansion of Section~\ref{sec:pools} these factors pay for joining cycles. For a permutation $\pi$ of the $s$ moved letters the Stanley--F\'eray formula \cite{StanleyRect,Feray,FS} is
\begin{equation}\label{SF}
 \Sigma_\lambda(\pi)=(n)_s r_\lambda(\pi)=\sum_{\sigma\tau=\pi}\sgn(\sigma)N_\lambda(\sigma,\tau),
\end{equation}
where the cycles of $\sigma$ receive column indices and those of $\tau$ row indices; whenever two cycles intersect, their indices must determine a box of $\lambda$. The colorings factor over the joint orbits of $\sigma,\tau$. For an orbit with $v$ letters and $k_o$ cycles of $\pi$ we write $e_o=k_o-1$ for its deficit.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=4.6mm,y=-4.6mm,font=\small,line width=.4pt]
\foreach \y/\w in {0/9,1/7,2/5,3/4,4/3,5/2,6/1}{
  \pgfmathtruncatemacro{\last}{\w-1}
  \foreach \x in {0,...,\last}{
    \ifnum\x<4\ifnum\y<4\fill[inklight] (\x,\y) rectangle ++(1,1);\fi\fi
    \draw[black!50] (\x,\y) rectangle ++(1,1);
  }
}
\draw[black,line width=.65pt] (0,0)--(9,0)--(9,1)--(7,1)--(7,2)--(5,2)--(5,3)--(4,3)--(4,4)--(3,4)--(3,5)--(2,5)--(2,6)--(1,6)--(1,7)--(0,7)--cycle;
\draw[densely dashed,line width=.6pt] (0,0) rectangle (4,4);
\fill[accent] (5,1) rectangle ++(1,1);\fill[ink] (1,2) rectangle ++(1,1);
\node[anchor=south,font=\footnotesize] at (2,-.2) {$[l]^2$};
\begin{scope}[shift={(14.5,1)}]
\coordinate (c1) at (0,0);\coordinate (c2) at (2.1,0);\coordinate (c3) at (4.2,0);
\coordinate (r1) at (1.05,2.4);\coordinate (r2) at (3.15,2.4);
\draw[line width=1.1pt] (c1)--(r1);\draw[-{Stealth[length=1.4mm]},shorten >=1.0mm] (r1)--(c2);\draw[-{Stealth[length=1.4mm]},shorten >=1.0mm] (c2)--(r2);\draw[-{Stealth[length=1.4mm]},shorten >=1.0mm] (r2)--(c3);
\foreach \p in {c1,c2,c3}{\draw[fill=white] (\p) circle (.14);}
\foreach \p in {r1,r2}{\fill (\p) circle (.14);}

\end{scope}
\end{tikzpicture}
\caption{The core $[l]^2$ (shaded) and an orbit spanning tree, whose open vertices are column cycles and filled vertices row cycles. An edge prescribes a box at the intersection of a row and a column cycle. The bold root edge fixes its two incident vertices; the arrows indicate the order in which the remaining vertices are assigned. When every box lies in the core, the root has at most $n$ choices and subsequent vertices at most $l$ choices each. Otherwise, root at an exterior box (red; an interior box is blue): there are at most $vE_l$ choices of edge and box, and at most $L_\lambda$ choices at each subsequent vertex.}\label{fig:orbit}
\end{figure}

\begin{lemma}[Orbit estimate]\label{lem:orbit}
In the expansion $n^{-s}\Sigma_\lambda(\pi)$, designated single-cycle orbits of length $j$ may be summed with signs at their exact cost $n^{-j}\Sigma_j(\lambda)$. For the remaining orbits, write $L=L_\lambda$, $E=E_l(\lambda)$, and use a factor
\begin{equation}\label{orbitcost}
 \left[\left(\frac{\max(l,s)}{n}\right)^{v-k_o}
 +\frac{vE}{n}\left(\frac{\max(L,s)}{n}\right)^{v-k_o}\right]\left(\frac{s}{n}\right)^{e_o}.
\end{equation}
For an unrestricted side bound, replace the bracket by $(\max(L,s)/n)^{v-k_o}$. The remaining enumeration, including choices of single-cycle orbits and inside or outside roots, costs at most $C^s$ for an absolute constant $C$. More precisely, one may take a maximum of the products of these costs over the admissible orbit sizes and deficits and multiply by $C^s$. Replacing $n^{-s}\Sigma$ by $r$ costs at most $e^s$.
\end{lemma}
\begin{proof}
In the bipartite intersection graph of the cycles of $\sigma,\tau$, an orbit with $V$ vertices has at most $nl^{V-2}+vEL^{V-2}$ colorings, by the spanning-tree argument in Figure~\ref{fig:orbit}. For the unrestricted bound use $nL^{V-2}$ instead. Apply the F\'eray--\'Sniady reduction: if a $\sigma$-cycle meets two $\tau$-cycles, transpose two such letters on the right of $\sigma$ and the left of $\tau$. This increases the number of $\sigma$-cycles and decreases the number of $\tau$-cycles by one, preserving $V$ and the joint orbits. At termination the $\tau'$-cycles are the joint orbits. If $J_o$ is the transposition length of the reduced $\sigma'$ on an orbit, then $V=v-J_o+1$ and $J_o\ge k_o-1$ by the triangle inequality for transposition length. With $M_o\ge s$ the normalized root cost on the orbit is
\[
 (M_o/n)^{v-k_o} n^{-e_o}M_o^{-(J_o-e_o)}
\]
times $1$ or $vE/n$, according to the root chosen. To count preimages of a reduced pair, $\tau$ must be a noncrossing refinement of $\tau'$, because each reduction joins two cycles and is on a geodesic in transposition length. There are at most $4^s$ such refinements. Permutations of length $J$ have generating function $\prod_{i=0}^{s-1}(1+ix)$, so their number is at most $s^{2J}/J!$. With $e=\sum e_o$ the extra factors cost at most $s^{-(J-e)}$ and $\sum_{J\ge e}s^{J}/J!\le e^s$. This proves the stated bound without counting orbit partitions separately. The designated singleton factors are independent and can be summed before taking absolute values. Finally $n^s/(n)_s\le e^s$ by the factorial bound (and is $1+O(s^2/n)$ for $s=o(\sqrt n)$).
\end{proof}

\paragraph{Charging individual cycles.} A useful consequence of (\ref{orbitcost}) is a weighted version of the same estimate. Suppose on support $s$ that $\max(l,s)/n\le C n^{-a}$, $\max(L,s)/n\le C n^{-b}$ and $E/n\le C n^{-b}$. Assign a nonnegative cost $w_j$ to a cycle of length $j$, and sum designated singleton lengths at their signed cost, bounded by $C^j n^{-w_j}$. Put
\[
 d_I=\sup_{j\ge2}(w_j-a(j-1))_+,\qquad d_E=\sup_{j\ge2}(w_j-b(j-1))_+.
\]
Assume $d_E\le b$ and $w_j\le a(j-1)$ for every undesignated singleton length. Then each remaining orbit of $k_o$ cycles, with deficit $e_o=k_o-1$, has cost at most
\begin{equation}\label{weighted-orbit}
 C^v n^{-\sum_{c}w_{|c|}}(s n^{-1+\max(2d_I,d_E)})^{e_o}.
\end{equation}
Indeed, the inside loss against the assigned weights is at most $k_od_I\le2e_od_I$ for $k_o\ge2$ and zero for the undesignated singletons. For an exterior root the factor $n^{-b}$ pays one loss and leaves at most $e_od_E$. The deficit factor of (\ref{orbitcost}) pays these losses. Thus (\ref{weighted-orbit}) preserves a join cost factor instead of discarding it in a bound for an individual character. This formulation will be used with a fraction of the class-size cost in tensor products, and with a block-dependent cost in plethysm.

At large support the effective side in the orbit estimate may be the support itself. We need a complementary bound. Its useful feature is that it can retain the square core after discarding a few long arms.

\begin{lemma}[Large-support estimates]\label{lem:large}
Use the notation of Lemma~\ref{river}, and write $L=L_\lambda$.
If $\gamma$ has $a$ transpositions, $b$ other cycles of total length $w=s-2a$, and $m=n-s>0$ with $sL\le m^{3/2}$, then
\begin{equation}\label{star}
 |r_\lambda(\gamma)|\le20^s(L/m)^{a+w}m^{b/2}.
\end{equation}
If $E_l(\lambda)\le n/8$, then
\begin{equation}\label{excision}
 |r_\lambda(\gamma)|\le n^{12E_l(\lambda)}(80l/n)^s n^{k/2}.
\end{equation}
\end{lemma}
\begin{proof}
\step{Transpositions} Induct on $s$, with (\ref{ribbon}) as the case $a=0$. If $\gamma=(n-1,n)\sigma$, the trace of $J_n\sigma$ and branching give
\[
 (m+1)r_\lambda(\gamma)=\sum_{\eta\nearrow\lambda}\frac{f^\eta}{f^\lambda}c(\lambda/\eta)r_\eta(\sigma)-\sum_{i\in\supp\sigma}r_\lambda((i,n)\sigma).
\]
The first sum after division by $m+1$ costs at most $20^{s-2}(L/m)^{a+w}m^{b/2}$. Inserting $n$ in a long cycle costs the same side product; inserting it in a transposition costs an extra factor $L/\sqrt m$. Thus the second sum costs at most $20^{s-1}(L/m)^{a+w}m^{b/2}sL/m^{3/2}$. Here $L\ge\sqrt m$, and the smaller-rank term has $m+1$ fixed points. The two smaller supports satisfy the induction hypothesis, and their bounds sum to (\ref{star}).

\step{Excision} While $L>2l$ remove a longest row, conjugating if the longest side is a column. If the removed row has length $h$, \eqref{bernsteinshared} deletes it together with a vertical strip of size $i<h$ (the longest side is oriented as a row, so $\ell(\lambda)\le h$); the row has $h-l>h/2$ boxes outside the core. The sum of removed longest sides is at most $2E_l$, the total deleted degree $d$ at most $4E_l$, and there are at most $n^{4E_l}$ leaves (record lengths and vertical strips by at most $4E_l$ indices). Each leaf induces from a diagram of degree $n-d\ge n/2$ and side at most $2l$, together with one-dimensional blocks. Its dimension is at most $n^df^\lambda$ by branching. The induced normalized character averages over invariant assignments of cycles to these blocks; at most $d$ moved letters leave the core. For its support $s'$, use $(80l/n)^{s'}\le n^d(80l/n)^s$, since $s-s'\le d$. Thus (\ref{ribbon}) in the core costs at most $n^d(80l/n)^s n^{k/2}$. Sum the leaves and use $4E_l+2d\le12E_l$.
\end{proof}

We use two elementary bounds on multiplicities throughout the remaining estimates:
\begin{equation}\label{factorialcost}
 \frac{k!}{z_\gamma}\le2^s,\qquad
 \prod_t e_t!\ge v^A e^{-C v}\quad(A=\sum_t e_t,\ v=\sum_t e_t v_t),
\end{equation}
where in the second bound the types have positive sizes $v_t$ with at most a fixed number of types of each size. The first follows by ordering the parts. For the second, $A!/\prod e_t!\le C^v$ by counting ordered colored compositions, and $v^A/A!\le e^v$.

\subsection{A single-character estimate and the almost-all theorem}\label{sec:tensors}
The shortest route to Theorem~\ref{thm:main}(ii) bounds each character separately. We impose content bounds, so that each of $p$ constrained characters supplies about $1/p$ of the class-size decay; H\"older's inequality then bounds every term of the Kronecker sum at once, and no interaction between the layers has to be estimated. For $p=3$, three-cycles can retain a nonvanishing contribution. For $p\ge4$ all nonidentity contributions can be made small. This distinction accounts for the different asymptotics of tensor invariants below.

Fix an integer $p\ge3$ and $0<\xi\le1/100$, and put $l=\lceil n^{1/2+\xi}\rceil$. For $a>0$, impose the conditions
\begin{equation}\label{intro:tame}
 E_l(\lambda)\le a n^{1-1/p},\quad
 |\Sigma_2(\lambda)|\le K_p(a)n^{2-2/p},\quad
 |\Sigma_3(\lambda)|\le C_3 n^2\quad(p=3\text{ only}),
\end{equation}
where $K_3(a)=a^{1/3}$, $K_p(a)=2a^2$ for $p\ge4$, and $C_3$ is a sufficiently large absolute constant. Denote this family by $\calA_{n,p}(a)$; the parameters in the theorems may be taken rational.

\begin{theorem}[Tensor invariants]\label{thm:tensors}
For each fixed $p\ge3$ and fixed $q\ge0$, there is an $a>0$ and a uniform positive counting rule for
\[
 \left[\one:\bigotimes_{i=1}^p S^{\lambda^{(i)}}\otimes\bigotimes_{j=1}^q S^{\alpha^{(j)}}\right]
\]
whenever $\lambda^{(i)}\in\calA_{n,p}(a)$ and the extra labels $\alpha^{(j)}\vdash n$ are arbitrary, for all sufficiently large $n$. All these counts are strictly positive, and
\[
 1-\frac{|\calA_{n,p}(a)|}{p(n)}=\exp\left(-\left(\frac{\pi a}{\sqrt6}+o(1)\right)n^{1/2-1/p}\right).
\]
The rule has deterministic relative error $2^{-b}$ evaluation in $n^{O(1)}\exp(O(\sqrt{b+1}))$ bit time. On slightly smaller, still density-one Cartesian domains, polynomial-time evaluation gives relative error $\exp(-\Omega((\log n)^3))$.
\end{theorem}

Allow the parameter $a=\tau^{12}$ in \eqref{intro:tame} to shrink polynomially with $n$. This will give the stronger precision bound without a second character estimate.

\begin{lemma}[Single-character bound]\label{lem:budget}
There are constants $\tau_0,\delta_0>0$, $C,C_*>0$ (depending on $p,\xi,C_3$) such that if $n^{-\delta_0}\le\tau\le\tau_0$ and $n$ is sufficiently large, the following holds on $\calA_{n,p}(\tau^{12})$:
\begin{equation}\label{budget}
 n^s|r_\lambda(\gamma)|^p\le
 \begin{cases}
 (C\tau^p)^s,&s\le l,\ p\ge4,\\
 (C\tau^p)^{s-3m_3}C_*^{m_3},&s\le l,\ p=3,\\
 (C\tau^p)^s k!,&s>l.
 \end{cases}
\end{equation}
Here $m_3=m_3(\gamma)$ and $C_*$ is independent of $\tau$. On fixed $p$ and fixed $a\le\tau_0^{12}$, for $s\le c\log n/\log\log n$ there is also the estimate
\begin{equation}\label{facterror}
 r_\lambda(\gamma)=\prod_j r_\lambda(j)^{m_j}+O(n^{-s/p-\kappa}C_1^s)
\end{equation}
for some $\kappa>0,C_1>0$. For this last estimate it suffices that $E_l=O(n^{1-1/p})$ and $|\Sigma_2|=O(n^{2-2/p})$, and $|\Sigma_3|=O(n^2)$ when $p=3$.
\end{lemma}
\begin{proof}
Choose $\delta_0$ sufficiently small in terms of $\xi,p$; in particular $l=o(\tau^{12}n^{1-1/p})$. Hence $L\le l+E_l\le2\tau^{12} n^{1-1/p}$.

\step{Small support, $s\le l$} Set $\theta=-\log\tau/\log n\in[0,\delta_0]$. In (\ref{weighted-orbit}) take $a=1/2-\xi$, $b=1/p+12\theta$ and $w_j=j(1/p+\theta)$, except $w_3=1$ if $p=3$. Designate transpositions and, when $p=3$, three-cycles. The content conditions pay their costs. The remaining singleton inequalities hold for sufficiently small $\delta_0$, since $a(j-1)>j/p$ for $j\ge3$ if $p\ge4$ and $j\ge4$ otherwise. We have $d_E\le b$ and $\max(2d_I,d_E)\le1/3+2\xi+4\delta_0<1/2-\xi$. Hence the join cost factor is a negative power of $n$ throughout this range. Multiplying the costs gives the first two lines of (\ref{budget}). At logarithmic support the sum of configurations with a joined orbit is $O(n^{-s/p-\kappa}C_1^s)$, while the singleton product has the same falling-factorial conversion error. The argument at $\theta=0$ allows fixed constants in the side and content conditions and proves (\ref{facterror}).

\step{Intermediate support, $l<s\le\tau n^{1-1/p}$} Designate single-cycle orbits of length at most $l$ in Lemma~\ref{lem:orbit}: their signed sums retain the small-support bounds using their own support. In all other orbits the effective sides are at most $2\tau n^{1-1/p}$. Discarding the exterior charge, (\ref{orbitcost}) gives cost at most $(C\tau)^v n^{-v/p}(n^{1/p}/\tau)$. There are at most $k/2$ nonsingleton orbits, and at most $s/l$ isolated cycles longer than $l$. Allowing a loss $\tau^{-3}$ for each critical singleton of size three when $p=3$, we obtain, after taking the $p$th power,
\[
 n^s |r_\lambda|^p\le (C\tau^p)^s e^{O(s\log n/l)}(C\sqrt n\,\tau^{-7p/2})^k.
\]
The constants are independent of $\tau$. For $x=C\sqrt n\,\tau^{-7p/2}$, $x^k\le k!e^x$ and $x=o(l)$ by decreasing $\delta_0$. Both exponential factors are absorbed in $C^s$.

\step{Large support, $s>\tau n^{1-1/p}$} Now $E_l\le\tau^{11}s$. By (\ref{excision}) and $k!\ge(k/e)^k$,
\[
 \frac{n^s|r_\lambda|^p}{k!}\le C^s n^{(1-p/2+p\xi+12p\tau^{11})s}\frac{n^{pk/2}}{k^k}.
\]
The final ratio increases for $k\le s/2$. Inserting $k=s/2$ and the lower bound on $s$ makes the exponent of $n$ per letter at most
$1/2-p/4+1/(2p)+p\xi+12p\tau^{11}+\delta_0/2$.
At $p=3$ the first three terms equal $-1/12$, and the expression decreases for larger $p$. Choose $\tau_0,\delta_0$ so that the exponent is at most $-p\delta_0$. This gives the final bound of (\ref{budget}).
\end{proof}

\paragraph{Spectral budgets.} We will also use \eqref{budget} for products of two constrained characters in the orthogonal basis of Section~6. With
\[
 b_\gamma=\sqrt{(n)_s/z_\gamma}\,r_\lambda(\gamma)r_\mu(\gamma),
\]
H\"older's inequality applied to \eqref{budget} gives, for $p=3$, $|b_\gamma|\le C^s n^{-s/6}(k!)^{2/3}/\sqrt{z_\gamma}$ (omit the factorial if $s\le l$). By \eqref{factorialcost}, $(k!)^{2/3}/\sqrt{z_\gamma}\le 2^{s/2}(k!)^{1/6}\le2^{s/2}n^{s/12}$. Thus $|b_\gamma|\le(Cn^{-1/12})^s$. For $p=4$ the same argument gives $|b_\gamma|\le(C\tau^2)^s$ using $\sqrt{k!/z_\gamma}\le2^{s/2}$. Both bounds hold for the mixed character types of identical support and length, and the $p=4$ base can be made arbitrarily small. These are the same character estimates as for counting, with the square root of the class size instead of the class size.

\paragraph{Summation over critical cycles.} Suppose the normalized summands for a fixed set of critical types satisfy $A_{\mathbf e}=\prod_i a_i^{e_i}/e_i!+o(1)$ for each fixed $\mathbf e$, uniformly for bounded $a_i$. If their absolute values are bounded by $C^{|\mathbf e|}/\prod_i e_i!$ plus a remainder of total mass $o(1)$, dominated convergence gives $\sum_{\mathbf e}A_{\mathbf e}=\exp(\sum_i a_i)+o(1)$. We use this observation for both tensors and block products; the $a_i$ may have either sign.

\paragraph{Counting and the contribution of three-cycles.}
Let $D=\prod f^{\lambda^{(i)}}\prod f^{\alpha^{(j)}}/n!$ be the identity term in Theorem~\ref{thm:tensors}. Taking the geometric mean of (\ref{budget}) over the $p$ constrained layers and using $|r|\le1$ in all others bounds the normalized summand at $s\le l$ by $(C\tau^p)^{s-3m_3}C_*^{m_3}/z_\gamma$ for $p=3$, and by $(C\tau^p)^s/z_\gamma$ otherwise. At $s>l$ the bound is $(C\tau^p)^s k!/z_\gamma$. 

Pool all three-cycles when $p=3$, use no pool when $p\ge4$, and polarize above $J=3$. For a polarized label of unpooled support $u$, every mixed term has the same $m_3,s,k$. By (\ref{polarmass}) its scalar cost is at most $4^{(p+q)u/4}$. Summing over the pooled count $m_3=b$ in the small range uses $\sum_b C_*^b/(3^b b!)<\infty$. In the large range use (\ref{factorialcost}); summing over $b$ preserves geometric decay in $u$. Consequently computable envelopes for Proposition~\ref{prop:compiler} can be taken as
\begin{equation}\label{tensorenvelope}
 W_u=C_2 D(C_2\tau^p)^u\qquad (u>0).
\end{equation}
Enlarge the envelope constants to rational ones. When $p\ge4$ the zero-weight main term is $D$. When $p=3$, (\ref{facterror}) and Lemma~\ref{lem:indep} show, for each fixed $b$, that $n^b r_\lambda(3^b)=y_\lambda^b+o(1)$, where $y_\lambda=\Sigma_3(\lambda)/n^2$. The errors are uniform; Lemma~\ref{lem:indep} gives the corresponding factorization for unrestricted endpoint characters. The critical-multiplicity argument, with bound $C_*^b/(3^b b!)$ and the negligible large-support tail, gives
\begin{equation}\label{triplehead}
 H_0/D=\exp\left(\frac{y_{\lambda^{(1)}}y_{\lambda^{(2)}}y_{\lambda^{(3)}}\prod_j r_{\alpha^{(j)}}(3)}{3}\right)+o(1).
\end{equation}
For the staircase $(m,m-1,\ldots,1)$ and the square $(m^m)$ the sum of squared contents is $m(m-1)(m+1)(m+2)/12$ and $m^2(m^2-1)/6$, respectively. Thus \eqref{contents} gives $\Sigma_2=0$ and $y_\lambda\to-1/2$ and $-1$ on the two sequences. Taking $a\downarrow0$ in \eqref{tensorenvelope} and using \eqref{triplehead} recovers Slonim's limiting factors $e^{-1/24}$ and $e^{-1/3}$ \cite{Slonim} for $n!g(\lambda,\lambda,\lambda)/(f^\lambda)^3$.

For small $\tau_0$, \eqref{tensorenvelope} bounds the nonzero-weight sum by half the positive zero-weight main term. Thus $H_{d_*}\asymp D$ and the core bound gives $\log D\ge(p/2-p\xi-1-o(1))n\log n$. Theorem~\ref{thm:transfer} with Proposition~\ref{prop:compiler} gives the rule and precision; take $\tau\asymp n^{-\delta}$, $0<\delta<\delta_0$, for cubic-logarithmic precision. Rational bounds on the roots suffice. It remains to check the measures of the domains.

\paragraph{Coverage and the uniform-partition limit.}\label{sec:measure}
The exterior-area condition costs much less than a restriction on the Durfee size or on the maximum side. We record both measures, since dimension-weighted sampling will use the second.

\begin{lemma}[Diagram tails]\label{lem:tails}
Let $c_{\mathrm{HR}}=\pi/\sqrt6$, $l=\lceil n^{1/2+\xi}\rceil$, and $l=o(u)$, $u=o(n)$. Then
\begin{equation}\label{tailrates}
 \log\Prob_{\rm unif}(E_l>u)=-(c_{\mathrm{HR}}+o(1))u/\sqrt n,\qquad
 \Prob_{\rm Pl}(E_l>u)\le \exp(-\Omega_\xi(u\log n)).
\end{equation}
Also $\Prob_{\rm unif}(L\ge h)\le n^{O(1)}e^{-c_{\mathrm{HR}} h/\sqrt n}$ and $\Prob_{\rm Pl}(L\ge h)\le2(e^2n/h^2)^h$.
\end{lemma}
\begin{proof}
Deletion of a part and conjugation bound the uniform side tail by $2np(n-h)/p(n)$; Hardy--Ramanujan gives $p(n-d)/p(n)\le n^{O(1)}e^{-c_{\mathrm{HR}} d/\sqrt n}$. For the exterior tail delete rows longer than $l$, then the surviving portions of columns originally longer than $l$. Both lists have parts at least $l-n/l\ge l/2$ and total area $d\ge E_l$. Their generating function at $x=e^{-\delta/\sqrt n}$, $0<\delta<c_{\mathrm{HR}}$, is $\prod_{j\ge l/2}(1-x^j)^{-2}=1+o(1)$. The deletion therefore bounds the tail by $n^{O(1)}e^{-(c_{\mathrm{HR}}-\delta)u/\sqrt n}$. Appending a row of length $l+\lfloor u\rfloor+1$ gives the reverse rate by Hardy--Ramanujan and the side bound; let $\delta\downarrow0$. The Plancherel side bound is the RSK subsequence union bound $2\binom nh/h!$. For the exterior bound either long rows or long columns contain $h>u/2$ boxes. With at most $k\le h/l$ such rows, recording their entries and row indices gives $f^\lambda\le\binom nh k^h\sqrt{(n-h)!}$, hence $\pi_n(\lambda)\le(e^2n/l^2)^h$. Sum over the $p(n)$ diagrams and conjugate for columns.
\end{proof}

The content conditions do not change the leading uniform exceptional rate. We give the probability calculation explicitly, as it also evaluates the typical constant (\ref{intro:constant}) and the conditions for block products. Independent Frobenius-arm indicators $A_j,B_j$ have means $(1+e^{c_{\mathrm{HR}}(j+1/2)/\sqrt n})^{-1}$. Conditional on
\[
 \sum_j(A_j-B_j)=0,\qquad \sum_j(j+1/2)(A_j+B_j)=n,
\]
the occupied indices are the Frobenius coordinates of a uniform partition. The conditioning cost is polynomial, since its probability is $p(n)e^{-c_{\mathrm{HR}}\sqrt n}\prod_j(1+e^{-c_{\mathrm{HR}}(j+1/2)/\sqrt n})^{-2}=n^{-O(1)}$ by Hardy--Ramanujan and a Riemann sum. The two content moments are
\begin{equation}\label{armmoments}
 X=\sum_j\frac{j(j+1)}2(A_j-B_j),\quad
 Y=\sum_j\frac{j(j+1)(2j+1)}6(A_j+B_j).
\end{equation}
For either signed moment of order $r=2,3$, truncate at $J$ and take $|t|J^{r-1}\le c/\sqrt n$ with $c$ sufficiently small. Independence and $|e^z-1-z|\le z^2e^{|z|}$ give the common centered bound
\begin{equation}\label{armmgf}
 \log\E e^{t(Z-\E Z)}\le C t^2\sum_{j\ge0}j^{2r}e^{-c_{\mathrm{HR}}(j+1/2)/(2\sqrt n)}=O(t^2n^{r+1/2}),
\end{equation}
where $Z=X$ or $Y$ truncated at $J$, respectively. In particular $X$ is centered. The conditioning cost only multiplies the resulting tail probabilities by a polynomial.

For $p=3$ the exterior-area condition implies $J=2a n^{2/3}$ suffices. Take $t=c n^{-7/6}$ for $X$ with $c$ a small multiple of $a^{1/3}$; (\ref{armmgf}) gives exception $\exp(-\Omega(a^{2/3}n^{1/6}))$ at $|2X|>a^{1/3}n^{4/3}$. For $Y$ take $t=c'n^{-11/6}$; its mean is $O(n^2)$ and the centered bound gives exception $\exp(-\Omega(n^{1/6}))$ at a sufficiently large multiple of $n^2$. Both constants exceed $c_{\mathrm{HR}} a$ for small $a$. For $p\ge4$ choose $\xi<\kappa<1/2-1/p$ and $J=\lceil n^{1/2+\kappa}\rceil$. Long arms, and separately long legs, have sum at most $E_l(1+O(l/J))$ (each corresponding row or column has at least $j-l$ boxes outside the core). Thus the difference of their two quadratic contributions to $2X$ has absolute value at most $(a+o(a))^2n^{2-2/p}$. For the remaining arms take $t=c n^{-1-\kappa}$ in (\ref{armmgf}). The centered quadratic moment exceeds a fixed small fraction of $a^2n^{2-2/p}$ with probability $\exp(-\Omega(a^2n^{1-2/p-\kappa}))$. This is negligible relative to (\ref{tailrates}), and proves the threshold $2a^2n^{2-2/p}$. These balances persist for $a\asymp n^{-12\delta}$ by decreasing $\delta$: for $p=3$ the exterior and transposition exponents are $n^{1/6-12\delta}$ and $n^{1/6-8\delta}$, and for $p\ge4$ the strict gap from the choice of $\kappa$ absorbs the shrinking factors. This proves the measure statement of Theorem~\ref{thm:tensors}, including the smaller precision domains.

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(ii)}]
Take $p=3$ and $q=0$ in Theorem~\ref{thm:tensors}, and let $\mathcal A_n=\calA_{n,3}(a)$. Its three conditions are checked in polynomial time, its complement has uniform measure $\exp(-(\pi a/\sqrt6+o(1))n^{1/6})$, and the theorem gives one positive counting rule on $\mathcal A_n^3$.
\end{proof}

Why does the identity term underestimate the typical Kronecker coefficient? The limiting transposition activity vanishes under the shrinking condition, but three-cycles survive. To evaluate their contribution, the expectation of the independent $Y$ satisfies
\[
 \frac{\E Y}{n^2}\longrightarrow\frac23\int_0^\infty\frac{x^3}{1+e^{c_{\mathrm{HR}} x}}\,dx=\frac75.
\]
Equation~\eqref{armmgf} with $J=n^{2/3}$ and $t=\pm c n^{-11/6}$ gives the centered concentration bound. Deviations of any fixed positive multiple of $n^2$ cost $\exp(-\Omega(n^{1/6}))$, and truncation fails with exponentially small probability even after conditioning. Thus $Y/n^2\to7/5$ in probability, so $y_\lambda\to27/10$ by (\ref{contents}). Use (\ref{triplehead}) and let $a\downarrow0$ in (\ref{tensorenvelope}) on events with probability tending to one. This proves
\begin{equation}\label{intro:constant}
 \frac{n!g(\lambda,\mu,\nu)}{f^\lambda f^\mu f^\nu}\xrightarrow{\Prob}\exp(6561/1000)
\end{equation}
for independent uniform labels. The exponent $6561/1000=(27/10)^3/3$ is the limiting three-cycle contribution; its exponential sums all multiplicities of these cycles. For $p\ge4$ the corresponding limit of the normalized tensor invariant of $p$ independent uniform diagrams is $1$.

\paragraph{Plancherel content conditions.}
In Plancherel growth, if $C_i$ is the content of the box added after size $i$, then $\E(C_i\mid\lambda^{(i)})=0$ and $\E(C_i^2\mid\lambda^{(i)})=i$ by the branching/Jucys--Murphy transition identities \cite{IO}. Stop at $L>R=\lceil u\rceil$, where $u=n^{2/3-\eps}$ and $0<\eps<1/100$. By Lemma~\ref{lem:tails} the stop costs $\exp(-\Omega(u\log n))$. For $C_i$ and $C_i^2-i$, the absolute increment bounds and total conditional variances are respectively $(R+1,n^2)$ and $((R+1)^2+n,(R+1)^2n^2)$; use $C_i^4\le(R+1)^2C_i^2$ before stopping. Freedman's inequality \cite{Freedman}, in the form $2\exp(-c\min(t^2/V,t/B))$, yields the following useful common target family:
\begin{equation}\label{U}
 \calU_n=\{E_l\le n^{2/3-\eps},\ |\Sigma_2|\le n^{4/3-\eta},\ |\Sigma_3|\le C_3 n^2\},\quad \eta=\eps/4,\quad \xi=\eta/32.
\end{equation}
Its Plancherel complement costs $\exp(-\Omega(n^{2/3-\eps}\log n))$: the two deviations have exponents at least $n^{2/3-2\eta}$ and $n^{2/3+2\eps}$. Under uniform measure, the preceding arm calculation at $t=c n^{-7/6-\eta}$ and truncation $n^{2/3}$ bounds the transposition exception by $\exp(-\Omega(n^{1/6-2\eta}))$; the three-cycle exception costs $\exp(-\Omega(n^{1/6}))$. Both are negligible relative to the exterior event. Thus its uniform complement has logarithm $-(c_{\mathrm{HR}}+o(1))n^{1/6-\eps}$. We will use $\calU_n$ for plethysm and for the exceptional outputs in our decomposition algorithm.

\subsection{Separation of connected short-cycle contributions}\label{sec:pools}

The sum over short cycles can be exponentially smaller or larger than the identity term. We therefore bound the long-cycle corrections relative to that whole sum. The connected-component expansion makes this possible: components disjoint from the long cycles give the pure short-cycle series, while components meeting a long cycle form the relative correction. We use this separation again for plethysm.

\paragraph{The component factorization.}
For $0<\theta\le1$ use the expansion
\[
 (n)_s^{-\theta}=n^{-\theta s}\prod_{i=1}^s\sum_{j\ge0}\frac{\theta^{\overline j}}{j!}\left(\frac{i-1}{n}\right)^j,
 \qquad \theta^{\overline j}=\theta(\theta+1)\cdots(\theta+j-1).
\]
A term at letter $i$ is an ordered list of $j$ earlier letters, repetitions allowed, of weight $n^{-\theta-j}\theta^{\overline j}/j!$. The rising-factorial quotient is at most one, so the integer-power list bounds also apply to fractional powers. The fractional normalization is used only to estimate the rational expansion; the verifier uses its original integral-grid refinement.

For a finite set of cycle vertices $S$, join vertices in the same joint orbit, linked by a list entry, or in a cycle of a numerator permutation. Restriction to the components of the resulting partition preserves all weights: each list inherits the relative order of its letters, each character coloring and each numerator cycle stays inside its own component. Conversely independent configurations on the components assemble uniquely. If $M(S)$ is the total weight and $K(S)$ the connected weight, then $M(S)=\sum_{\pi\in\Pi(S)}\prod_{B\in\pi}K(B)$, where $\Pi(S)$ denotes the set partitions of $S$. The total $M(S)$ depends only on the vertex types (by the character formula and the factorial identities). Induction, subtracting the terms with at least two blocks, proves the same for $K(S)$. More generally, for a product of moment functions, the connected weight is the sum of products of their connected weights over tuples of set partitions with join $1_S$: group the tuple by its join in the preceding formula. This proves the common connected-component expansion, also with separate support variables.

\begin{lemma}[Separation of a pool]\label{lem:pool}
Let $F$ be a generating series for a fixed list of marked vertices and arbitrary unmarked vertices, with a factorial denominator for each group of unmarked vertices of the same type. Let $R$ be its pure-unmarked version, $C_T$ the connected unmarked series through support $T$, and $Q$ the series of configurations every component of which meets a marked vertex, truncated through $T$. If the weights factor as above, then through degree $T$,
\[
 R\equiv\exp C_T,\qquad F\equiv RQ.
\]
These identities hold on the equal-support diagonal when several alphabets have the same support and pure-unmarked components already lie on the diagonal. For $W>1$ put $\norm{G}_W=\sum_sW^s|[z^s]G|$. Then
\begin{equation}\label{pooltail}
 |F(1)-R(1)Q(1)|\le \operatorname{tail}_T(F)+W^{-T}\norm R_W\norm Q_W,
\end{equation}
where $\operatorname{tail}_T(F)=\sum_{s>T}|[z^s]F|$. The analogous estimate holds for $R-\exp C_T$.
\end{lemma}
\begin{proof}
First separate components meeting a marked vertex; the remaining labelled unmarked components form an arbitrary set, giving the exponential and product identities. In a multigrading, the pure-unmarked factors are diagonal, so taking the diagonal commutes with multiplication by them. The inequality follows by taking absolute values of the two tails and using submultiplicativity of the weighted norm.
\end{proof}

For both applications we use the following quantitative form. Put $B=\norm{C_T}_{2W}$ and $\epsilon=\sum_{s>T}W^s|[z^s]R|$. The coefficient agreement through $T$ and $\norm{\exp C_T}_{2W}\le e^B$ imply
\begin{equation}\label{sharedpure}
 |R(1)-e^{C_T(1)}|\le\epsilon+(2W)^{-T}e^B,
 \qquad \norm R_W\le e^B+\epsilon.
\end{equation}
If the error is at most $e^{-B}/2$, then $R(1)\ge e^{-B}/2$. In particular $B\le T/16$ and $\epsilon\le 2^{-T}$ suffice for large $T$, and then $R(1)\ge 2^{-T}$, $\norm R_W/R(1)\le 2^T$. If $Q$ starts at degree $u$ and $\norm Q_W\le M$, \eqref{pooltail} gives
\begin{equation}\label{sharedmarked}
 \frac{|F(1)|}{R(1)}\le MW^{-u}+W^{-T}M\frac{\norm R_W}{R(1)}+\frac{\operatorname{tail}_T(F)}{R(1)}.
\end{equation}
The connected pure series, the marked series and the raw tail are therefore the only three estimates needed; the same comparison holds with separate support variables by the diagonal assertion of the lemma.

For the estimates below we also need a bound on the number of ways of connecting a component. Suppose a component contains $k$ vertices and its largest support in any alphabet is $m\le n/4$. In each of the connection partitions choose a spanning forest. The union of the forests is connected, so the sum of the orbit deficits, numerator-permutation lengths and pointer counts is at least $k-1$. At fixed orbit deficit $r$, the reduction in Lemma~\ref{lem:orbit} costs at most $4^m n^{-r}\sum_{J\ge r}m^{2J}m^{-(J-r)}/J!\le(4e)^m(m/n)^r$. Beyond their leading weights, for $w$ lists, the weight of lists with at least $b$ pointers is at most
\begin{equation}\label{pointer}
 \sum_{j\ge b}\binom{w+j-1}j(m/n)^j\le(4/3)^w(4m/n)^b.
\end{equation}
The inequality follows by summing the generating series at $1/4$. The insertion bound in the proof of Lemma~\ref{lem:orbit} likewise bounds auxiliary permutations of length $d$, weighted by block counts at most $n$, by $n^a e^a(m/n)^d$ on $a\le m$ vertices. These two estimates and the orbit cost (\ref{orbitcost}) are all the connection estimates used below. The specific remaining calculation is the cost of the vertices themselves.

\subsection{Geometric windows and their precision}
\begin{theorem}[Precision on the geometric windows]\label{thm:geometricproof}
Theorem~\ref{thm:geometry} applies to the invariant multiplicity of three constrained layers together with $q=0$ or $2$ arbitrary further layers; the case $q=2$ gives the entries of $\mathsf N_\lambda\mathsf N_\mu\mathsf N_\nu$, whose row and column indices are the two further labels. For relative error $2^{-b}$ on the product window put $t=L_1L_2L_3/n^{5/3}$. Evaluation takes $n^{O(1)}\exp(O(\sqrt{1+b/(1+\log(1/t))}))$ bit time; on the exterior window the same bound holds with denominator $1$. For some fixed $\delta>0$, the smaller exterior family $E_l\le n^{2/3-\delta}$ admits relative error $\exp(-\Omega((\log n)^3))$ in polynomial time without a content condition. The evaluation bounds also hold for multiplicities in tensor products with an input-dependent number $r\ge3$ of factors, provided three of them satisfy the respective window, with $n^{O(1)}$ replaced by $(nr)^{O(1)}$.\label{geomwindows}
\end{theorem}

For example, if $L_\lambda=O(\sqrt n)$, the second window with three copies of $\lambda$ and arbitrary endpoints gives every constituent of the tensor cube with positive multiplicity, for all sufficiently large $n$. The corresponding multiplicities admit the same counting rule. For a self-conjugate $\lambda$ with $L_\lambda\le c_0^{1/3}n^{5/9}$ this also gives the diagonal coefficient $g(\lambda,\lambda,\lambda)$ in $\sharpP$ for large $n$, including staircases and squares, the examples discussed after Pak's Conjecture~9.2, which concerns all self-conjugate partitions \cite{Pak}.

Figure~\ref{fig:window} illustrates the dominance of the unpolarized short-cycle sum at finite rank. This empirical dominance condition is weaker than the full counting certificate.

\begin{figure}[tbp]\centering
\begin{tikzpicture}[font=\footnotesize]
\draw[line width=.45pt] (0,0) rectangle (5.35,5.35);
\draw (0.5350,0)--++(0,-.075) node[below=1pt] {$1$};
\draw (1.6050,0)--++(0,-.075) node[below=1pt] {$2$};
\draw (2.6750,0)--++(0,-.075) node[below=1pt] {$4$};
\draw (3.7450,0)--++(0,-.075) node[below=1pt] {$8$};
\draw (4.8150,0)--++(0,-.075) node[below=1pt] {$16$};
\draw (0,0.0000)--++(-.075,0) node[left=1pt] {$0$};
\draw (0,2.6750)--++(-.075,0) node[left=1pt] {$\tfrac12$};
\draw (0,5.3500)--++(-.075,0) node[left=1pt] {$1$};
\node[below=16pt] at (2.675,0) {$L_\lambda L_\mu L_\nu/n^{5/3}$};
\node[rotate=90] at (-.84,2.675) {$\text{fraction with }H>\sum|V_\rho|$};
\draw[black!20,line width=.3pt] (0,2.675)--(5.35,2.675);
\draw[accent,line width=.65pt,dashed] plot coordinates {(0.6687,5.3324) (0.9362,5.3351) (1.2037,5.3195) (1.4712,5.3216) (1.7388,5.3118) (2.0063,5.2809) (2.2737,5.1717) (2.5412,4.7070) (2.8087,3.9667) (3.0762,3.2654) (3.3438,2.2390) (3.6112,1.7446) (3.8787,0.7781) (4.1463,0.4864) (4.4137,0.1392) (4.6813,0.0060) (4.9487,0.0000) (5.2162,0.0000)};
\draw[fill=white,line width=.4pt] (0.6687,5.3324) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (0.9362,5.3351) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (1.2037,5.3195) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (1.4712,5.3216) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (1.7388,5.3118) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (2.0063,5.2809) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (2.2737,5.1717) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (2.5412,4.7070) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (2.8087,3.9667) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (3.0762,3.2654) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (3.3438,2.2390) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (3.6112,1.7446) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (3.8787,0.7781) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (4.1463,0.4864) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (4.4137,0.1392) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (4.6813,0.0060) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (4.9487,0.0000) circle[radius=.85pt];
\draw[fill=white,line width=.4pt] (5.2162,0.0000) circle[radius=.85pt];
\draw[ink,line width=.65pt,solid] plot coordinates {(0.6687,5.3406) (0.9362,5.3460) (1.2037,5.3487) (1.4712,5.3479) (1.7388,5.3401) (2.0063,5.3305) (2.2737,5.2570) (2.5412,5.0621) (2.8087,4.4524) (3.0762,3.6740) (3.3438,2.8125) (3.6112,1.8028) (3.8787,1.2047) (4.1463,0.5534) (4.4137,0.2014) (4.6813,0.0290) (4.9487,0.0000) (5.2162,0.0000)};
\fill[ink] (0.6687,5.3406) circle[radius=.85pt];
\fill[ink] (0.9362,5.3460) circle[radius=.85pt];
\fill[ink] (1.2037,5.3487) circle[radius=.85pt];
\fill[ink] (1.4712,5.3479) circle[radius=.85pt];
\fill[ink] (1.7388,5.3401) circle[radius=.85pt];
\fill[ink] (2.0063,5.3305) circle[radius=.85pt];
\fill[ink] (2.2737,5.2570) circle[radius=.85pt];
\fill[ink] (2.5412,5.0621) circle[radius=.85pt];
\fill[ink] (2.8087,4.4524) circle[radius=.85pt];
\fill[ink] (3.0762,3.6740) circle[radius=.85pt];
\fill[ink] (3.3438,2.8125) circle[radius=.85pt];
\fill[ink] (3.6112,1.8028) circle[radius=.85pt];
\fill[ink] (3.8787,1.2047) circle[radius=.85pt];
\fill[ink] (4.1463,0.5534) circle[radius=.85pt];
\fill[ink] (4.4137,0.2014) circle[radius=.85pt];
\fill[ink] (4.6813,0.0290) circle[radius=.85pt];
\fill[ink] (4.9487,0.0000) circle[radius=.85pt];
\fill[ink] (5.2162,0.0000) circle[radius=.85pt];
\end{tikzpicture}
\caption{Short-cycle dominance decreases rapidly as $L_\lambda L_\mu L_\nu/n^{5/3}$ grows. Each marker gives, at $n=16$ (open, dashed) and $n=20$ (filled, solid), the fraction of triples for which $H>\sum_\rho|V_\rho|$, where $H$ pools cycles of lengths two and three and $V_\rho=\chi^\lambda(\rho)\chi^\mu(\rho)\chi^\nu(\rho)/z_\rho$ for classes with a cycle of length at least four. All $p(n)^3$ ordered triples at $n=16,20$ are classified in bins of width $1/4$ on the base-two logarithmic scale; bins centred in $[2^{-1/2},2^{9/2}]$ with at least $1000$ triples are shown. Exact counting also requires bounds on polarized corrections and carries.}\label{fig:window}
\end{figure}

\paragraph{Outline of the proof.} Counting follows from the transfer theorem once the corrections are bounded by a fixed fraction of the main term, and the main term is computable. The proof therefore has three steps. Lemma~\ref{lem:component} bounds the weight of one connected component of the cycle-incidence expansion. Lemma~\ref{lem:positivepool} shows that three numerical inequalities on these weights make the pooled main term positive and bound every correction relative to it. The rest of the proof checks the three inequalities on each window, with the parameters of Table~\ref{tab:windowparams}.

\paragraph{Set-up.} It is convenient to use five layers, with trivial characters in the last two layers for $q=0$. Let $D=\prod_{i=1}^5 f^{\lambda_i}/n!$, $\Pi=\prod_{i=1}^3 L_{\lambda_i}$, and pool lengths $2,3$. For each of the five layers fix an ordered list $\mathbf j_i$ of $h$ lengths at least $4$, all lists having total length $u$. With $s=2a+3b+u$ define
\begin{equation}\label{Fgeo}
 F_{\mathbf j}(z)=\sum_{s\le n}\frac{\prod_i\Sigma_{\lambda_i}(2^a3^b\mathbf j_i)}{(n)_s^4\,2^a a!3^b b!}z^s,
 \qquad R(z)=F_{\varnothing}(z).
\end{equation}
The main term is $H_0=D R(1)$. Polarization of a long partition of support $u$ and length $h$ gives mixed lists of this kind. The sum of its digit multipliers is bounded in (\ref{polarmass}); with $h!/z_\gamma\le2^u$, a single pooled correction has magnitude at most $D\,4^{5h}2^u\max|F_{\mathbf j}(1)|/h!$.

\begin{lemma}[Cost of a connected component]\label{lem:component}
A connected component with $k$ vertices and supports $\mathbf s=(s_1,\ldots,s_5)$ has normalized weight at most
\begin{equation}\label{Bgeo}
 B(k,\mathbf s)=C^{s_1+s_2+s_3}n\prod_{i=1}^3(\max(L_i,s_i)/n^{2/3})^{s_i-k}.
\end{equation}
On the exterior window each factor may be replaced by
\begin{equation}\label{Bext}
 (\max(l,s_i)/n^{2/3})^{s_i-k}+\frac{s_iE_i}{n}(\max(L_i,s_i)/n^{2/3})^{s_i-k}.
\end{equation}
\end{lemma}
\begin{proof}
Use one vertex per common cycle, carrying its length in each alphabet. For the three constrained alphabets use denominator $(n)_{s_i}^{2/3}$ and for each unrestricted endpoint use $(n)_{s_i}$. On the equal-support diagonal their product is exactly $(n)_s^4$. Off the diagonal the fractional list expansion just proved gives the same connectivity cost factor. For a component with $k$ vertices let $s_i$ be its five supports, $v=s_1+s_2+s_3$, $e=s_4+s_5$, $m=\max_i s_i$, and $M_i=\max(L_i,s_i)$. The normalized character leading bounds are
\[
 \prod_{i\le3}\frac{n^kM_i^{s_i-k}}{n^{2s_i/3}}=n^k\prod_{i\le3}(M_i/n^{2/3})^{s_i-k};
\]
the unrestricted endpoint leading bounds cost at most $C^e$. Insert the tilt $\exp(A(2v/3-e))$, whose product on the diagonal is one. The order-sensitive lists, orbits and their connections cost at most $C^{v+e}(m/n)^{k-1}$ by \eqref{pointer} and the fixed-deficit bound. If $k=a+b+h$ (transpositions, three-cycles, marked vertices), $k!/(a!b!h!)\le3^k$; the factors $h!$ are restored when a fixed marked list is considered. The normalized connected sum thus has factor $n^k(m/n)^{k-1}/k!\le ne^m$. The ordered length compositions and deficit counts cost at most $C^{v+e}$. Choose $A$ larger than the combined exponential constant to sum over endpoint supports. Absorbing the remaining constants gives $B(k,\mathbf s)$ as in \eqref{Bgeo}.
For the exterior estimate the factor becomes \eqref{Bext}.
Indeed, expand the root choices in (\ref{orbitcost}); if any orbit in layer $i$ has an exterior root, retain one factor $s_i E_i/n$ and bound the other root multiplicities by $2^{O(s_i)}$ (using $E_i/n\le1$). This proves (\ref{Bext}) by the same enumeration, retaining the same deficit cost factor.
\end{proof}

\begin{lemma}[A positive pool]\label{lem:positivepool}
Let $W\ge2$, $W_0=W^{1/3}$ and $T\le n/4$, and suppose
\begin{equation}\label{pooltests}
 \begin{split}
 \sum_{k\ge1,\ 2k+2\le s_1,s_2,s_3\le T}W_0^{v} B(k,\mathbf s)&\le1/2,\\
 \sum_{s\le T,\ k\le s/2}(2W)^s B(k,(s,s,s))&\le T/16,\\
 |[z^s]F_{\mathbf j}|/h!&\le(2W)^{-s}\quad (s>T).
 \end{split}
\end{equation}
Then $R(1)\ge2^{-T}$, and for every marked list $\mathbf j$ of total length $u$,
\begin{equation}\label{georel}
 |F_{\mathbf j}(1)|/(h!R(1))\le4(2/W)^u.
\end{equation}
\end{lemma}
\begin{proof}
Use the same bounds with (\ref{Bext}) on the exterior window. A component meeting a marked vertex has $s_i\ge2k+2$ in every constrained layer. Summing over its marked and unmarked types and then over sets of components, the first inequality and Lemma~\ref{lem:pool} give $\norm Q_W/h!\le e^{1/2}-1<1$. Here the sum over all ordered marked lists divided by $h!$ bounds each one of them, and dropping the equal-support requirement only increases the absolute bound. The other tests give $B\le T/16$ and $\epsilon\le2^{-T}$ in \eqref{sharedpure}. Apply \eqref{sharedmarked} with $M=h!$ to obtain \eqref{georel} for $u\le T$. For $u>T$ it follows directly from the last inequality of \eqref{pooltests}. Finally \eqref{sharedpure} with $B\le T/16$ gives $R(1)\ge\tfrac12e^{-T/16}\ge2^{-T}$.
\end{proof}
Thus after polarization we may use the rational capacities $W_u=4H_0(C_4/W)^u$, with an absolute $C_4$, and a sufficiently large fixed $W$ makes the sum of the nonzero-weight capacities less than $H_0/2$.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lccc@{}}\toprule
Window & Scale parameter & Cutoff $T$ & Weight $W$\\\midrule
Product, $L_1L_2L_3\le c_0n^{5/3}$ & $t=\Pi/n^{5/3}$ & $\lfloor\sqrt t\,n^{2/3}\rfloor$ & $\lfloor t^{-1/24}\rfloor^3$\\
Exterior, $E_i\le cn^{2/3}$ & $t_E=\max(n^{-\delta},\max_iE_i/n^{2/3})$ & $\lfloor\sqrt{t_E}\,n^{2/3}\rfloor$ & $\lfloor t_E^{-1/32}\rfloor^3$\\\bottomrule
\end{tabular}
\caption{Parameters in the proof of Theorem~\ref{thm:geometricproof}. Smaller scale parameters give larger $W$ and hence higher precision.}\label{tab:windowparams}
\end{table}

\step{The two small-support tests on the product window} The first two inequalities of \eqref{pooltests} are small-support estimates, supplied by Lemmas~\ref{lem:orbit} and~\ref{lem:component}. The parameters do not depend on the endpoints. Here $t=\Pi/n^{5/3}\ge n^{-1/6}$ and $L_i\le t n^{2/3}$. When every $s_i\le\sqrt n$, $M_i=L_i$ and in a marked component $s_i-k\ge3$. Pulling three powers per layer gives $n(\Pi/n^2)^3=t^3$, and the residual product costs at most $t^{v-3k-9}$. Since $v\ge6k+6$ and $v\ge12$, the net power is at least $v/4$. Thus $W_0^vB$ is summable with total tending to zero as the upper bound on $t$ decreases. When any $s_i>\sqrt n$, all bases are at most $2\sqrt t$ and $v-3k\ge v/2$; the resulting geometric sum is exponentially small in $\sqrt n$. For the pure sum with $s\le\sqrt n$, put $d=s-k\ge1$, $s\le2d$: its bound is $n\sum_{d\ge1}(C'W^2\Pi/n^2)^d=O(W^2t n^{2/3})$, less than $T/16$ for small enough $t$. The larger $s$ range is again negligible.

\step{The large-support test} For the last condition write $k=a+b+h$, $s=2a+3b+u$. By (\ref{factorialcost}) and Lemma~\ref{lem:large}, its left side is at most $C^s$ times the minimum of the applicable bounds
\begin{equation}\label{geotail}
 \begin{array}{ll}
 (\Pi/n^2)^s(n^{3/2}/s)^k,&\text{always},\\
 (\Pi/(ns))^a(\Pi/n^2)^{s-2a}(n^{3/2}/s)^{b+h},&s\le n/2,\ s\max L_i\le(n-s)^{3/2},\\
 n^{12\sum E_i}(l^3/n^2)^s(n^{3/2}/s)^k,&\max E_i\le n/8.
 \end{array}
\end{equation}
Indeed $(n)_s\le n^s$, $s^k/(a!b!h!)\le e^{3s}$, the endpoints have normalized characters at most one, and summing feasible $a,b$ only costs $C^s$. For $T<s\le n^{5/6}$ the middle bound applies, with cost $O(\sqrt t)$ per transposition and $O(t^{j/2})$ per length $j\ge3$. For $s>n^{5/6}$ the first bound is at most $(C t)^s$. These meet the last test since $W=O(t^{-1/8})$.

\step{The exterior windows} Take the parameters of Table~\ref{tab:windowparams} with $\delta>0$ fixed sufficiently small; we require $t_E$ smaller than a fixed constant. For $s_i\le\sqrt n$, (\ref{Bext}) is at most $(2n^{-\zeta})^{s_i-k}+t_E s_i n^{-1/3}(2t_E)^{s_i-k}$, where $\zeta=2/3-51/100$. Pull three powers from each layer in a marked component. With $j$ exterior choices the pulled product, including $n$, costs at most $C^v t_E^{4j}n^{-(3-j)(3\zeta-1/3)}\le C^v t_E^{12}$ for small enough $\delta$. The remaining bases cost at most $C^v t_E^{v-3k-9}$, so the weighted marked sum tends to zero with $t_E$ (use $v\ge6k+6$). For the pure sum pull one power per layer, costing at most $C^s n^{53/100}$, and sum the residual bases using $s\le2(s-k)$. This gives $O(W^2n^{53/100})=o(T)$ uniformly in $t_E\ge n^{-\delta}$. Above $\sqrt n$ all bases are $O(\sqrt{t_E})$; both sums have exponentially small tails. Finally the third bound in (\ref{geotail}) for $s>T$ is at most $(C t_E^{-1/4} n^{36t_E n^{2/3}/T-4/75})^s$. Since $t_E^{-1/4}\le n^{\delta/4}$ and $W=O(n^{3\delta/32})$, this verifies the last test for small enough $t_E,\delta$. A fixed exterior-area condition therefore gives a fixed decay margin, and $E_i\le n^{2/3-\delta}$ gives the polynomially growing $W$ required for cubic-logarithmic precision, by the same proof.

\step{Conclusion} Apply Theorem~\ref{thm:transfer} with Proposition~\ref{prop:compiler} with $A=H_0\ge2^{-T}D$, $H_{d_*}\ge A/2$ and \eqref{georel}. The hook bound gives $\log D\ge(1/3-o(1))n\log n$ on the product window, and the core bound is stronger on the exterior window. Integer roots and conservative rational inequalities suffice in \eqref{pooltests}--\eqref{geotail}. This proves the tensoring assertion of Theorem~\ref{thm:geometry}. Since $\calA_{n,3}(a)$ lies in the exterior window for $a\le c$ and $\xi=1/100$, it also gives a second proof of Theorem~\ref{thm:main}(ii), without content conditions. For $r$ factors decompose the other $r-3$ as $\bigoplus_\alpha m_\alpha S^\alpha$. Nonnegativity of $m_\alpha$ transfers the common relative main term error to $\sum_\alpha m_\alpha(\mathsf N_{\lambda_1}\mathsf N_{\lambda_2}\mathsf N_{\lambda_3})_{\alpha,\nu}$. Evaluate that main term directly by multiplying the $r+1$ characters for each unpolarized type, using \eqref{diff} separately in each layer. This costs only an additional polynomial in $nr$, without computing the $m_\alpha$. Integral refinement still requires a fixed number of alphabets.

\begin{corollary}[Tableau witnesses and extremal coverage]\label{tableaulabels}
On either geometric window, one standard tableau of the least-dimensional input shape suffices as the ambient set of the witnesses, for sufficiently large $n$. Every maximizing Kronecker triple eventually lies in the exterior-area window.
\end{corollary}
\begin{proof}
Each side in either window is $O(n^{2/3})$. F\'eray--\'Sniady's bound for transposition length at most $L_\kappa$ and Roichman's bound for the rest give $\max_{\rho\ne1^n}|r_\kappa(\rho)|=O(L_\kappa/n)$ for the least-dimensional label $\kappa$. By orthogonality and Cauchy--Schwarz, for the other labels $\xi,\zeta$,
\[
 g/f^\kappa\le f^\xi f^\zeta/n!+\max_{\rho\ne1^n}|r_\kappa(\rho)|=o(1),
\]
using the maximal-dimension bound of Vershik and Kerov \cite{VK}. The ambient interval has length at most $3g$; apply Lemma~\ref{host}. For maximizing triples, $\sum_{\lambda,\mu,\nu}g^2=\sum_\rho z_\rho\ge n!$ by column orthogonality, so $\max g\ge\sqrt{n!}p(n)^{-3/2}$. Since $g\le\min(f^\lambda,f^\mu,f^\nu)$, the side tail in Lemma~\ref{lem:tails} at $D\sqrt n$ with sufficiently large fixed $D$ forces every maximizing label to have side $O(\sqrt n)$.
\end{proof}

\paragraph{Certified evaluation and finite-rank tests.}
Given a truncated sum $H$, intersect the residual-energy enclosure \eqref{adaptive} with the geometric enclosure \eqref{enclose} whenever the latter is available. A positive lower endpoint proves positivity; an interval containing a unique integer determines the exact multiplicity. If the intersection has positive lower endpoint $a$ and length at most $2^{1-b}a$, its midpoint has relative error at most $2^{-b}$. Increase the cutoff until the requested condition holds, or evaluate the full sum. The energy enclosure does not require a geometric hypothesis. Theorem~\ref{thm:geometricproof} also gives an always-correct deterministic approximation algorithm with polynomial mean time for three independent Plancherel inputs. Use the product window on $L_i\le\lceil n^{51/100}\rceil$ for all three labels, and request relative error $\exp(-c(\log n)^3)$ for any fixed $c>0$; the ratio $L_1L_2L_3/n^{5/3}$ is polynomially small. On the complement evaluate exactly by Proposition~\ref{prop:compiler}. Lemma~\ref{lem:tails} bounds its probability by $\exp(-\Omega(n^{51/100}\log n))$, which pays for the $n^{O(1)}\exp(O(\sqrt n))$ exact evaluation. Thus the guarantee concerns approximation on every input, with mean time polynomial in $n$ under Plancherel measure.

To certify witnesses rather than the value of the sum, we must reserve space for individual signed corrections. Use the rational bounds $w_\eta$ of Section~3.3 in the order of Lemma~\ref{lem:prefixcap}. Write $C_-$ for the lower carry capacity, including the main-term merge, and $K_{>d}$ for the number of actual remaining polarized labels. The finite-size test is
\begin{equation}\label{finitecount}
 \lfloor H_d\rfloor\ge C_-+K_{>d}+\left\lfloor\sum_{u>d}w_\eta\right\rfloor.
\end{equation}
For a cutoff $d$ of logarithmic-squared size, both the main term and these capacities are accessible in polynomial bit time by Section~3. The carry capacity must be calculated for the actual refinement used; an estimate for the unpolarized character tail alone is insufficient. By Theorem~\ref{thm:transfer}, \eqref{finitecount} certifies an exact counting rule independently of the shape estimates.

For a pool of two- and three-cycles a useful enumeration parameter is $e(\gamma)=\sum_{j\ge4}(j-3)m_j(\gamma)$ for the remaining long type. The substitution $j\mapsto j-3$ gives exactly $p(e)$ types at excess $e$, while $e\le |\gamma|\le4e$. Thus the excess main term has the same $n^{O(1)}\exp(O(\sqrt{d+1}))$ evaluation cost through excess $d$ as the support main term through support $d$. It contains the latter and may include substantially more terms, especially four-cycles. The proven support envelope still bounds its omitted absolute mass, since an omitted type has support greater than $d$; the residual energies give the more precise certificate for the new main term. A stronger uniform constant in the precision bound would require a separate excess-weighted connected estimate.

\subsection{Splitting the tensor square}\label{sec:halves}

Let $\mathcal A$ denote the exterior-area family in Theorem~\ref{thm:geometry}. Let $g^+(\lambda,\nu)=[S^\nu:\operatorname{Sym}^2 S^\lambda]$ and $g^-(\lambda,\nu)=[S^\nu:\bigwedge^2 S^\lambda]$, so $g^++g^-=g(\lambda,\lambda,\nu)$.

\begin{theorem}[Splitting the tensor square]\label{splittheorem}
For all sufficiently large $n$ and all $\lambda,\nu\in\mathcal A$, both $g^+(\lambda,\nu)$ and $g^-(\lambda,\nu)$ are strictly positive and counted by a single polynomial-time predicate with a sign parameter. Uniformly on $\mathcal A^2$,
\[
 g^\pm(\lambda,\nu)=\tfrac{1}{2}\,g(\lambda,\lambda,\nu)\bigl(1+O(n^{-n/6})\bigr).
\]
Moreover, Theorem~\ref{thm:decode} holds for the symmetric and exterior squares under its input hypotheses using unordered pairs of tableaux with and without repetition, respectively, in place of $\calT_\lambda\times\calT_\mu$.
\end{theorem}

For the ordinary Saxl problem see also \cite{SlonimSaxl}. Bessenrodt and Bowman \cite{BB} formulate the refined Saxl conjecture for staircase squares; Theorem~\ref{splittheorem} proves both occurrence statements on $\mathcal A$ at large ranks, together with a counting rule and a quantitative splitting estimate.

We now prove Theorem~\ref{splittheorem}. Since $\operatorname{Tr}((A\otimes A)\,\mathrm{flip})=\operatorname{Tr}(A^2)$, the trace of the tensor-swap involution on the $\nu$-multiplicity space of $S^\lambda\otimes S^\lambda$ is
\[
 \Delta=\sum_{\rho\vdash n}\frac{\chi^\lambda(\rho^{[2]})\chi^\nu(\rho)}{z_\rho},
 \qquad 2g^\pm(\lambda,\nu)=g(\lambda,\lambda,\nu)\pm\Delta,
\]
where $\rho^{[2]}$ is the cycle type of the square of a permutation of type $\rho$.

For the ordinary sum $g(\lambda,\lambda,\nu)$ we work with three alphabets $(\lambda,\lambda,\nu)$ (the three-layer specialization of Theorem~\ref{thm:geometricproof}). For $\Delta$, polarize \emph{all} cycle lengths of $\rho$ and $\rho^{[2]}$ separately (starting at length~$1$, with $u=n$ and part counts $k=\ell(\rho)$, $k'=\ell(\rho^{[2]})$), writing $\Delta=\sum_\xi T_\xi$ over labels $\xi$ consisting of $\rho$ and two polarization vectors, padded sparsely to $K$ slots as in Proposition~\ref{prop:compiler}. By column orthogonality, $|\chi^\delta(\sigma)|\le\sqrt{z_\sigma}\le n^{\ell(\sigma)/2}$; also $z_\rho\ge k!/2^n$, $n^k/k!\le e^n$, and $k'-k$ equals the number of even parts of $\rho$ (at most $n/2$). Including polarization scalars $6^{k+k'}$ yields
\[
 |T_\xi|\le 6^{k+k'}2^n e^n n^{(k'-k)/2}\le 256^n n^{\lceil n/4\rceil}=:B_\Delta,
 \qquad |\Delta|\le K B_\Delta.
\]

To perform exact division by $2$ locally, write $F(X,X',Y)$ for the three-alphabet integral Laurent polynomial of $g(\lambda,\lambda,\nu)$ (using identical variable orderings in $X,X'$ for the two copies of $\lambda$) and define the trace Laurent polynomial
\[
 T(X,Y)=P_\lambda(X)P_\nu(Y)[w^n]\exp\biggl(\sum_{j=1}^n\frac{w^j}{j}q_j(Y)
 \begin{cases}q_j(X),&j\text{ odd},\\ q_{j/2}(X)^2,&j\text{ even},\end{cases}\biggr),
\]
so $\CT T(X,Y)=\Delta$. Writing $X^2$ for coordinatewise squaring, we obtain the fundamental parity congruence
\begin{equation}\label{parity}
 F(X,X,Y)\equiv T(X^2,Y)\pmod 2.
\end{equation}
To see both integrality and the congruence, write $q_j(X)=\sum_i\epsilon_i z_i^j$. The ordinary exponential, specialized to $X'=X$, and the trace exponential have, for each signed letter $(v,\delta)$ of $Y$, respective factors
\[
 \prod_i(1-wv z_i^2)^{-\delta}\prod_{i<l}(1-wv z_i z_l)^{-2\delta\epsilon_i\epsilon_l},\quad
 \prod_i(1-wv\epsilon_i z_i)^{-\delta}\prod_{i<l}(1-w^2v^2z_i z_l)^{-\delta\epsilon_i\epsilon_l}.
\]
Taking logarithms proves these identities, including the even-cycle trace terms. The second is integral; after $z_i\mapsto z_i^2$ the products agree modulo two, as do $P_\lambda(X)^2$ and $P_\lambda(X^2)$. This proves \eqref{parity}.

Use the grids of Section~2.3 with coordinate bound $2n$. On the initial triadic grid, pair off-diagonal entries $(X,X',Y)$ and $(X',X,Y)$, and pair diagonal entries $(X,X,Y)$ with the trace entries at $(X^2,Y)$. The map $X\mapsto X^2$ permutes the odd grid. The two denominators in a diagonal pair differ by a power of $M_3$, which is odd. The congruence \eqref{parity} remains valid under the residue evaluation and its integer filter, so every pair sum, after division by two, has odd denominator. Pair indices and their inverses are obtained by lexicographic comparison and multiplication by $2^{-1}$ modulo $M_3$. Start with these pairs and use the local-halving construction of Section~2.3, then apply the refinements of Proposition~\ref{prop:compiler} separately to the ordinary and trace expressions. The trace has the same bounded-type multiplicity and digit encodings (squaring sends an even part $j$ to two parts $j/2$ and fixes odd parts). The number of carry slots remains $\exp(O(\sqrt n\log n))$ with polynomial capacities.

With main term $\lfloor H_{d_*}/2\rfloor$, use half the ordinary tail capacities and add the trace and carry capacities to the test of Theorem~\ref{thm:transfer}. The core bound $\log H_{d_*}\ge(47/100-o(1))n\log n$ gives $KB_\Delta\le H_{d_*}n^{-n/6}$, since $KB_\Delta=n^{(1/4+o(1))n}$. This proves both counting and equipartition. For Section~\ref{sec:decode}, use half the ordinary truncated main term, add $KB_\Delta$ to the error radius (relative error $<2^{-n}$), and enumerate the trace at full support. Aggregate trace evaluation uses the same target Schur determinant. Each half's exceptional mass is at most $2f^\lambda/(f^\lambda-1)$ times that of the full tensor square; hence the same allocation and time bounds apply to its unordered tableau pairs.

\paragraph{A possible route beyond the density-one family.}
Let $\rho_m=(m,m-1,\ldots,1)$, $N=|\rho_m|$ and let $\tau$ exchange tensor factors. Here is a sufficient condition for both signs which can also be tested outside the range of Theorem~\ref{splittheorem}. Use the embedding of the sign twist of the permutation module on ordered blocks of sizes $\rho_m$ from \cite[\S5]{SlonimSaxl}. For a staircase tableau $p$ and its row reversal $q$, the image of the column division of $p$ is
$e_p\otimes\sum_{h\in C_p}he_q$, with $C_p$ the column stabilizer. Write $I(X)$ for the image of a division $X$.

If $\langle I(X),\tau I(Y)\rangle\ne0$ then $|X_j\cap Y_k|\le1$. Indeed a transposition in a larger intersection acts with opposite signs on the two first factors. The margins force $|X_j\cap Y_k|=\one_{j+k\le m+1}$ by successively deleting a full row and the exhausted column. Hence the last $i$ blocks of $X$ lie in the first $i$ of $Y$.

For $2\le i\le\lfloor m/2\rfloor$, fix the unions of the first and last $i$ blocks and the individual middle blocks. Before twisting, keep types of at most $i-1$ rows on the first union and exactly $i$ rows on the last. Sum over all such divisions to obtain a submodule $U_i$. Its twisted image is orthogonal to its exchange. Indeed in a potentially nonzero pairing restrict to the symmetric group on the last union on the left. Branching on the right permits at most $i-1$ rows, and the common twists cancel. Thus both $1+\tau$ and $1-\tau$ are injective on the image, giving
\begin{equation}\label{saxltableaux}
 \min\{g^+(\rho_m,\nu),g^-(\rho_m,\nu)\}\ge [S^{\nu'}:U_i]=K_i(\nu),
\end{equation}
where $K_i(\nu)$ is the number of semistandard tableaux $T$ of shape $\nu'$ and content $(m,m-1,\ldots,1)$ such that
\begin{enumerate}[label=(\alph*)]
\item row $i$ of $T$ contains no entry at most $i$, and
\item the row reading word (rows from bottom to top, each from left to right) of the entries larger than $m-i$ contains $m,m-1,\ldots,m-i+1$ as a subsequence.
\end{enumerate}
Indeed $U_i$ is induced from the components with at most $i-1$ rows of the permutation module of the first $i$ blocks, the trivial module of the middle blocks, and the components with exactly $i$ rows of the permutation module of the last $i$ blocks. Its multiplicity of $S^{\nu'}$ is therefore $\sum K_{\kappa\alpha}K_{\theta\beta}\langle s_{\nu'},s_\kappa h_{m-i}\cdots h_{i+1}s_\theta\rangle$ over $\ell(\kappa)\le i-1$ and $\ell(\theta)=i$, where $\alpha=(m,\ldots,m-i+1)$ and $\beta=(i,\ldots,1)$. In $T$ the entries at most $i$ form a tableau of shape $\kappa$, with at most $i-1$ rows exactly when (a) holds. The entries larger than $m-i$ form a skew tableau whose rectification has shape $\theta$; by Schensted's theorem \cite{Schensted} $\ell(\theta)$ is the length of the longest strictly decreasing subsequence of its reading word, which equals $i$ exactly when (b) holds. For $m\le6$ and all $\nu\vdash\binom{m+1}2$, an exact computation confirms $[S^{\nu'}:U_i]=K_i(\nu)$ and \eqref{saxltableaux}.
Which targets can be reached from these Littlewood--Richardson lower bounds by propagating both signs through the one- and two-row cuts of \cite[\S6]{SlonimSaxl}? The equal-set condition defining the cuts commutes with exchange. For residual hooks one can instead compare the flip trace with the fixed-point moments in \eqref{energymoment}. We leave the coverage of the conjectured targets open.

\subsection{Block cycles and plethysm}\label{sec:plethysm}
\begin{theorem}[Simultaneous plethysm]\label{thm:pleth}
Fix nonzero homogeneous integral Schur-positive functions $B_i$ of degrees $d_i\ge3$, finitely many, and a sufficiently small $\eps>0$. For outer labels $\alpha_i\vdash m_i$ put $N=\sum_i d_im_i$ and $a(\boldsymbol\alpha;\nu)=[s_\nu]\prod_i s_{\alpha_i}[B_i]$. A single polynomial-time positive counting rule for $a(\boldsymbol\alpha;\nu)$ works simultaneously for all outer labels and all sufficiently large target diagrams in a decidable family $\calU_N$ with uniform exceptional fraction $\exp(-\Omega(N^{1/6-\eps}))$. Every count is strictly positive. Polynomial-time deterministic relative approximation has error $\exp(-\Omega((\log N)^3))$ on this family. For a fixed permutation group $H\le S_d$, $d\ge3$, the theorem gives simultaneous positive counts for all irreducible constituents in the restriction to $H\wr S_m$ of a target in $\calU_{dm}$.
\end{theorem}
Figure~\ref{fig:plethcoverage} shows the exact coverage at ranks where it can still be computed.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\footnotesize]
\draw[line width=.45pt] (0,0) rectangle (8.0,4.2);
\draw (1.600,0)--++(0,-.075) node[below=1pt] {$6$};
\draw (3.200,0)--++(0,-.075) node[below=1pt] {$12$};
\draw (4.800,0)--++(0,-.075) node[below=1pt] {$18$};
\draw (6.400,0)--++(0,-.075) node[below=1pt] {$24$};
\draw (8.000,0)--++(0,-.075) node[below=1pt] {$30$};
\draw (0,0.000)--++(-.075,0) node[left=1pt] {$0$};
\draw (0,0.933)--++(-.075,0) node[left=1pt] {$0.1$};
\draw (0,1.867)--++(-.075,0) node[left=1pt] {$0.2$};
\draw (0,2.800)--++(-.075,0) node[left=1pt] {$0.3$};
\draw (0,3.733)--++(-.075,0) node[left=1pt] {$0.4$};
\node[below=15pt] at (4.0,0) {$N=dm$};
\node[rotate=90] at (-.95,2.1) {fraction of $\nu\vdash N$};
\draw[black!55,line width=.7pt] plot coordinates {(1.067,3.733) (1.600,2.546) (2.133,2.121) (2.667,1.556) (3.200,1.333) (3.733,1.037) (4.267,0.889) (4.800,0.727) (5.333,0.625) (5.867,0.522)};
\fill[black!55] (1.067,3.733) circle[radius=1.1pt];
\fill[black!55] (1.600,2.546) circle[radius=1.1pt];
\fill[black!55] (2.133,2.121) circle[radius=1.1pt];
\fill[black!55] (2.667,1.556) circle[radius=1.1pt];
\fill[black!55] (3.200,1.333) circle[radius=1.1pt];
\fill[black!55] (3.733,1.037) circle[radius=1.1pt];
\fill[black!55] (4.267,0.889) circle[radius=1.1pt];
\fill[black!55] (4.800,0.727) circle[radius=1.1pt];
\fill[black!55] (5.333,0.625) circle[radius=1.1pt];
\fill[black!55] (5.867,0.522) circle[radius=1.1pt];
\node[anchor=west,text=black!55] at (5.947,0.522) {$d=2$};
\draw[ink,line width=.7pt] plot coordinates {(1.600,1.697) (2.400,1.556) (3.200,1.454) (4.000,1.485) (4.800,1.624) (5.600,1.897) (6.400,2.199) (7.200,2.471)};
\fill[ink] (1.600,1.697) circle[radius=1.1pt];
\fill[ink] (2.400,1.556) circle[radius=1.1pt];
\fill[ink] (3.200,1.454) circle[radius=1.1pt];
\fill[ink] (4.000,1.485) circle[radius=1.1pt];
\fill[ink] (4.800,1.624) circle[radius=1.1pt];
\fill[ink] (5.600,1.897) circle[radius=1.1pt];
\fill[ink] (6.400,2.199) circle[radius=1.1pt];
\fill[ink] (7.200,2.471) circle[radius=1.1pt];
\draw[ink,line width=.6pt,densely dashed] plot coordinates {(2.400,0.311) (3.200,0.243) (4.000,0.478) (4.800,0.630) (5.600,0.825) (6.400,1.161) (7.200,1.498)};
\draw[ink,fill=white,line width=.5pt] (2.400,0.311) circle[radius=1.1pt];
\draw[ink,fill=white,line width=.5pt] (3.200,0.243) circle[radius=1.1pt];
\draw[ink,fill=white,line width=.5pt] (4.000,0.478) circle[radius=1.1pt];
\draw[ink,fill=white,line width=.5pt] (4.800,0.630) circle[radius=1.1pt];
\draw[ink,fill=white,line width=.5pt] (5.600,0.825) circle[radius=1.1pt];
\draw[ink,fill=white,line width=.5pt] (6.400,1.161) circle[radius=1.1pt];
\draw[ink,fill=white,line width=.5pt] (7.200,1.498) circle[radius=1.1pt];
\node[anchor=south east,text=ink] at (7.20,2.50) {$d=3$};
\draw[accent,line width=.7pt] plot coordinates {(2.133,1.272) (3.200,1.091) (4.267,1.132) (5.333,1.414) (6.400,1.772)};
\fill[accent] (2.133,1.272) circle[radius=1.1pt];
\fill[accent] (3.200,1.091) circle[radius=1.1pt];
\fill[accent] (4.267,1.132) circle[radius=1.1pt];
\fill[accent] (5.333,1.414) circle[radius=1.1pt];
\fill[accent] (6.400,1.772) circle[radius=1.1pt];
\draw[accent,line width=.6pt,densely dashed] plot coordinates {(3.200,0.243) (4.267,0.444) (5.333,0.849) (6.400,1.244)};
\draw[accent,fill=white,line width=.5pt] (3.200,0.243) circle[radius=1.1pt];
\draw[accent,fill=white,line width=.5pt] (4.267,0.444) circle[radius=1.1pt];
\draw[accent,fill=white,line width=.5pt] (5.333,0.849) circle[radius=1.1pt];
\draw[accent,fill=white,line width=.5pt] (6.400,1.244) circle[radius=1.1pt];
\node[anchor=west,text=accent] at (6.480,1.772) {$d=4$};
\end{tikzpicture}
\caption{Exact plethysm coverage at small rank. Filled markers: the fraction of $\nu\vdash dm$ with $[s_\nu]h_m[h_d]>0$, for inner degrees $d=2$ (grey), $3$ (blue) and $4$ (red). Open markers, dashed: the fraction of $\nu$ with $[s_\nu]s_\alpha[h_d]>0$ for every $\alpha\vdash m$. For $d=2$ the first fraction is $p(m)/p(2m)\to0$, since $h_m[h_2]=\sum_{\gamma\vdash m}s_{2\gamma}$. For $d\ge3$ Theorem~\ref{thm:main}(iii) shows that both fractions tend to one; at these ranks they are still below $0.3$.}\label{fig:plethcoverage}
\end{figure}

\paragraph{Outline of the proof.} In the tensor calculation a component is a cycle on letters, with a character contribution from each layer. For plethysm a component is a cycle on blocks, carrying an internal permutation that determines its letter cycles. The component counts change, but orbit costs and the separation lemma apply in the same way, and the outer labels remain unrestricted. The proof has five steps: write the cycle index relative to a normalization $M_0$ \eqref{plethterm}; assign each letter cycle a cost and identify the two \emph{critical} components that pay no excess (Lemma~\ref{lem:critical}); bound characters and block choices (Lemma~\ref{lem:blocksize}); remove the pool of internal transpositions; and pool the critical types to obtain an explicit positive main term \eqref{plethhead}.

\paragraph{Set-up.} Put $B_i=\sum_{\tau\vdash d_i}b_{i\tau}p_\tau$, $c_i=b_{i,1^{d_i}}>0$ and $q_i=b_{i,(2,1^{d_i-2})}/c_i$. Normalize by
\[
 M_0=f^\nu\prod_i\frac{f^{\alpha_i} c_i^{m_i}}{m_i!}.
\]
In the cycle index (\ref{CTpleth}) a component of type $(i,j,\tau)$ occupies $j$ outer blocks and induces letter cycles $j\tau_1,j\tau_2,\ldots$; its multiplicity $e_t$ carries the coefficient $(b_{i\tau}/j)^{e_t}/e_t!$. Extract the identity blocks and pool internal transpositions, namely $j=1,\tau=(2,1^{d_i-2})$. For every remaining pattern write $b_i'$ for the number of its occupied blocks of color $i$, $\pi$ for its nonidentity letter cycles of total support $s$, and $\sigma_i$ for its outer type (with fixed points filled to $m_i$). Set $\kappa_t=b_{i\tau}/(j c_i^j)$ and $M_i=m_i-b_i'$. The contribution divided by $M_0$ is
\begin{equation}\label{plethterm}
 \prod_i (m_i)_{b_i'} r_{\alpha_i}(\sigma_i)\prod_t\frac{\kappa_t^{e_t}}{e_t!}\,F_{\pi,\mathbf M}(1),
\end{equation}
where, with $a=\sum_i a_i$,
\begin{equation}\label{Fblock}
 F_{\pi,\mathbf M}(z)=\sum_{\mathbf a\ge0}r_\nu(\pi\,2^a)z^{s+2a}\prod_i\frac{(M_i)_{a_i}q_i^{a_i}}{a_i!},\quad R_{\mathbf M}=F_{\varnothing,\mathbf M}.
\end{equation}
Only feasible supports are included; all fixed weights and polarization multipliers cost at most $C^{s+2a}$. This formula separates the pool without affecting the outer character, since an internal transposition uses an outer fixed point. We will pool two more types after analyzing their cost.

Assume $\nu\in\calU_N$ as in (\ref{U}). Let $\eta=\eps/4$, $\xi=\eta/32$, and choose $0<\delta\le\eta/16$ small. For letter cycles use weights
\begin{equation}\label{letterweights}
 w(2)=2/3+\delta,\qquad w(3)=1,\qquad w(j)=(1/3+\delta)j\ (j\ge4),
\end{equation}
and $w_*$ with $\eta$ in place of $\delta$ at $2$. \begin{lemma}[Critical components]\label{lem:critical}
Give a pattern the cost $w(\pi)=\sum_jm_j(\pi)w(j)$. Then the only components with $w$ equal to their number of blocks are an internal three-cycle, and a three-cycle of cubic blocks with trivial monodromy. Call $w$ minus the number of occupied blocks the \defn{excess} of a component. All remaining marked components have excess at least $c_5$ times their letter support, for a fixed $c_5>0$.  We call these two types \defn{critical}; their supports are $3$ and $9$.
\end{lemma}
\begin{proof}
An internal component of support $u\ge4$ costs at least $u/3\ge1+u/12$; an external $j$-cycle has $u=jd_i$. If $j\ne3$ every induced cycle costs per letter at least $1/3+\delta/2$; if $j=3$ a nontrivial monodromy places at least six letters in longer cycles and gives positive excess, whereas trivial monodromy costs $d_i$. The degrees are fixed, so the claimed uniform margin follows.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=7.2mm,y=7.2mm,font=\small,line width=.45pt,>=Stealth]
\begin{scope}
\draw (0,0) rectangle (1.2,2.8);
\foreach \y/\a in {.45/1,1.4/2,2.35/3}{\draw[fill=white] (.6,\y) circle (.22);\node at (.6,\y) {\footnotesize $\a$};}
\draw[->] (.85,.45) to[out=0,in=0,looseness=1.6] (.85,1.4);
\draw[->] (.85,1.4) to[out=0,in=0,looseness=1.6] (.85,2.35);
\draw[->] (.35,2.35) to[out=180,in=180,looseness=1.3] (.35,.45);
\node at (.6,3.35) {$\text{(a)}$};
\node[align=center] at (.6,-.7) {$(1\,2\,3)$\\$u=3,\ b=w=1$};
\end{scope}
\begin{scope}[shift={(4,0)}]
\foreach \x/\a/\b/\c in {0/1/2/3,2.45/4/5/6,4.9/7/8/9}{
 \draw (\x,0) rectangle ++(1.2,2.8);
 \foreach \y/\v in {.45/\a,1.4/\b,2.35/\c}{\draw[fill=white] (\x+.6,\y) circle (.22);\node at (\x+.6,\y) {\footnotesize $\v$};}
}
\foreach \y in {.45,1.4,2.35}{\draw[->] (.86,\y)--(2.78,\y);\draw[->] (3.31,\y)--(5.23,\y);}
\draw[->,densely dashed] (5.5,2.8) to[out=95,in=85,looseness=.55] (.6,2.8);

\node at (3.05,4.25) {$\text{(b)}$};
\node[align=center] at (3.05,-.7) {$(1\,4\,7)(2\,5\,8)(3\,6\,9)$\\$u=9,\ b=w=3$};
\end{scope}
\end{tikzpicture}
\caption{The two critical configurations in the block calculation (apart from the already pooled internal transpositions). Here $u$ is moved-letter support, $b$ is the number of blocks occupied and $w$ is the character cost. In (b), the return to the first block preserves each of its three positions.}\label{fig:critical}
\end{figure}

Figure~\ref{fig:critical} depicts the two additional critical types.

\begin{lemma}[Block sizes and factorials]\label{lem:blocksize}
In a block pattern of support $v$, let $B,A,k$ be the numbers of occupied blocks, components and letter cycles, and for $\theta=1/3$ or $1/2$ put
\begin{equation}\label{block-size-cost}
 D_\theta=N^{B-\theta v}v^{\theta k-A}.
\end{equation}
If $v\ge\sqrt N$ then $D_{1/3}\le1$, and for every $v\le N$, $D_{1/2}\le v^{-v/12}$.
\end{lemma}
\begin{proof}
Multiply over components of size $u$ occupying $b$ blocks with $k_o$ cycles. For an internal component $b=1,k_o\le u/2$; for an external one $u=jd$, $b=j$, $k_o\le d$, $j\ge2,d\ge3$. At $\theta=1/3$ the internal transposition costs $N^{1/3}v^{-2/3}\le1$; all other components have $b-u/3\le0$ and $b-u/3+k_o/3-1\le0$, so the factor is at most one. At $\theta=1/2$ always $b-u/2\le0$; replacing $N$ by $v$ gives the exponent $b-u/2+k_o/2-1$, at most $-u/4$ internally and $-(j-1)(d-2)/2\le-u/12$ externally. This proves both inequalities.
\end{proof}
The normalization $D_{1/3}$ controls a pointwise character, and $D_{1/2}$ the spectral coefficients of a whole decomposition law (Section~\ref{sec:decode}).

\step{Character and block-size bounds} Apply (\ref{weighted-orbit}) with $a=1/2-\xi$, $b=1/3+\eps$, and the weights $w_*$ of (\ref{letterweights}), designating lengths $2,3$ by the content conditions. The singleton inequalities hold and $d_I\le1/6+\eta+\xi$, $d_E\le1/3$; hence the cost factor is at most one on $v\le l$, giving $C^vN^{-w_*(\pi)}$. Using $w$ instead leaves the stronger join cost factor $(v N^{-\gamma})^{e_o}$ with $\gamma=2/3-2\delta-2\xi$, which will pay for connected components of the pool.

For $v=s+2a\le l$, the absolute raw term divided by $M_0$ is consequently at most
\begin{equation}\label{blocksmall}
 C^v\frac{N^{-c_5 s_{\rm nc}}}{\prod_t e_t!}\frac{N^{(1/3-\eta)a}}{\prod_i a_i!},
\end{equation}
where $s_{\rm nc}$ is the support in noncritical marked components. This bound holds also for the mixed types of polarization above length $3$, since $w$ preserves support and counts of $2,3$ and longer cycles. At $v>l$ use Lemma~\ref{lem:budget} with $p=3$ and $\tau=N^{-\delta'}$ for sufficiently small $\delta'>0$: (\ref{U}) implies its conditions. It gives $|r_\nu|\le(CN^{-\delta'})^v N^{-v/3}(k!)^{1/3}$. The block choices and (\ref{factorialcost}) give $(CN^{-\delta'})^vD_{1/3}$, hence $(CN^{-\delta'})^v$ by (\ref{block-size-cost}). This includes all fixed scalar costs and mixed types. The same block-size calculation will be used for exact sampling in Section~7.

\step{Removing the internal-transposition pool} Take $T=\lfloor N^{1/3-\eta/2}\rfloor$. In (\ref{Fblock}) use the permutation expansion
\[
 (M_i)_{a_i}=\sum_{\sigma\in S_{a_i}}\sgn(\sigma)M_i^{|\cyc(\sigma)|}.
\] The cycle vertices of $\pi$ are marked, internal transpositions are colored unmarked vertices. Apply Lemma~\ref{lem:pool} with one alphabet and join the extra permutations as described there. For a component with $r$ marked vertices and $a$ transpositions, $v\le T$, $k=r+a$, the weighted absolute cost before the short factorials (including a marker $2^v$) is at most
\begin{equation}\label{blockconn}
 C^v N^{-w(\pi_{\rm comp})}N^{(1-w(2))a}(v N^{-\gamma})^{k-1}.
\end{equation}
Indeed the retained deficit from the small-support estimate is $(vN^{-\gamma})^e$ for orbit joins. The numerator permutation and the lists have the same or smaller cost per join by (\ref{pointer}); at least $k-1$ joins are needed. The numerator contributes at most $N^a$ before those cost factors. This is exactly the common connectivity calculation, with the vertex weights (\ref{letterweights}) in place of the geometric side ratios.

Since $vN^{-\gamma}\le N^{-\gamma'}$ for $\gamma'=1/3+5\eta/16$, each marked component pays $N^{-\gamma'}$ per additional marked vertex and at least $N^{-\eta/4}$ per attached short vertex. For a fixed list of marked cycles of support $s\le T$, partitioning them into components with $e$ nonminimal vertices costs at most $\binom{s}{e}s^e$, and summing short attachments with their factorials costs at most $\exp(CN^{-\eta/4})$ per component. Summation of (\ref{blockconn}) yields $\norm Q_2\le C_6^s N^{-w(\pi)}$, because $sN^{-\gamma'}=o(1)$. For a pure component the first term is $S_{\mathbf M}r_\nu(2)$ where $S_{\mathbf M}=\sum_i M_iq_i$; its size is $O(N^{1/3-\eta})$. For $a\ge2$ the bound (\ref{blockconn}) divided by the factorials and using $(2a)^{a-1}/a!\le(2e)^a$ is
\[
 C'^aN^{\gamma-a(1/3-\delta-2\xi)}.
\]
At $a=2$ this is $O(N^{2\xi})$, and at $a\ge3$ the total, even weighted by $a$, is $o(1)$. The raw bounds give a weighted pure tail at $2$ of $\exp(-\Omega(T\log N))$ (short factorials for $v\le l$, powers of $N$ thereafter). The connected norm is $O(N^{1/3-\eta})=o(T)$, also at weight $4$ by changing $C$. Applying \eqref{sharedpure} yields
\begin{equation}\label{pureblock}
 R_{\mathbf M}(1)>0,\qquad R_{\mathbf M}(1)^{\pm1},\ \norm{R_{\mathbf M}}_2\le \exp(O(N^{1/3-\eta})),\qquad
 R_{\mathbf m-\mathbf b'}(1)/R_{\mathbf m}(1)=1+o(1)
\end{equation}
uniformly for $\sum b'_i\le T$, with the ratio justified as follows. The monomials in the connected series have degree at most $a$ in the $M_i$. Changing them by total $b'$ costs at most $ab'/N$ times the absolute majorant with block counts $N$, by telescoping powers. Thus the change in the exponent is $O(b'(N^{-2/3-\eta}+N^{-1+2\xi}))=o(1)$. This also covers colors with very small actual block counts.

\step{A tail with a polynomial margin} Set $A=M_0R_{\mathbf m}(1)>0$. When $s\le T/2$, (\ref{pooltail}) and (\ref{pureblock}) bound the connected contribution of (\ref{plethterm}) relative to $A$ by
\begin{equation}\label{relativeblock}
 C^s\frac{N^{-c_5s_{\rm nc}}}{\prod e_t!}+e^{-c l\log N}.
\end{equation}
Indeed \eqref{sharedmarked} with $W=2$, $M=C_6^s N^{-w(\pi)}$ preserves the marked factor in both its first and second terms. The prefactor in \eqref{plethterm} then gives the noncritical power and factorials. In the raw range $s+2a>T$, \eqref{blocksmall} gives the same bound times $\exp(-\Omega(T\log N))$ from $a>T/4$; the large-range raw bound gives the second term of \eqref{relativeblock} after division by the pure pool. All estimates also hold for the mixed types of polarization.

When $s>T/2$, the first term in (\ref{blocksmall}) has factorial suppression from the bounded-size critical components and a negative power from the noncritical ones. More explicitly (\ref{factorialcost}) for the critical components gives $s_c^{-\Omega(s_c)}$, with $s_c=s-s_{\rm nc}$; either $s_c\ge s/2$ or $s_{\rm nc}\ge s/2$. Summing short multiplicities costs at most $\exp(O(N^{1/3-\eta}))$. As $s\ge T/2$, this is absorbed into the bound $\exp(-\Omega(s\log N))$. The large-support bound gives the same decay. Thus for $s>T/2$ the relative error per marked label is at most $(CN^{-c})^s$ for a fixed $c>0$.

We now pool the two critical types as well. They induce only cycles of length $3$, including in the outer alphabets, so this is a fixed-size pool covered by Proposition~\ref{prop:compiler}. Write $u=s_{\rm nc}$. Summing (\ref{relativeblock}) over critical counts uses $\sum_{e\ge0}C^{9e}/e!<\infty$ for each fixed type. The second term sums to $e^{-\Omega(l\log N)}$, and the part with $s>T/2$ to $e^{-\Omega(\max(u,T)\log N)}$ (there are polynomially many critical counts). Hence for every nonzero unpooled weight $u$ the new polarized correction satisfies
\begin{equation}\label{blockprecision}
 |V_i|\le A C_7(C_7N^{-c_7})^u
\end{equation}
for fixed constants $C_7,c_7>0$. Pooling all critical types at polynomial cost gives the stronger precision.

\step{Positivity and the two content moments}
It remains to bound the fully pooled sum from below. For a fixed critical pattern with $r$ letter three-cycles, (\ref{blockconn}) implies that the components in $Q$ other than isolated marked vertices have total cost $o(N^{-r})$: at least one extra mark or one attached short vertex must be paid for. The singleton product is exactly $r_\nu(3)^r$. The tail estimate used in (\ref{relativeblock}) is $o(N^{-r})$, and (\ref{pureblock}) gives the ratio of the two pure pools. Thus $F_{3^r,\mathbf M}(1)/R_{\mathbf m}(1)=N^{-r}(x^r+o(1))$ for $x=\Sigma_3(\nu)/N^2$. The outer-character comparison in Lemma~\ref{lem:indep} gives $r_{\alpha_i}(3^b)=r_{\alpha_i}(3)^b+O_b(m_i^{-1})$, uniformly after multiplication by $(m_i/N)^{3b}$. The error remains small for bounded $m_i$ because that multiplier tends to zero. The same critical-multiplicity argument uses the factorial domination in (\ref{relativeblock}) and gives the fully pooled main term
\begin{equation}\label{plethhead}
 H_0/A=\exp\left(x\sum_i\frac{m_i b_{i,(3,1^{d_i-3})}}{Nc_i}
 +x^3\sum_{i:d_i=3}\frac{(m_i/N)^3}{3c_i^2}r_{\alpha_i}(3)\right)+o(1),
\end{equation}
with $r_{\alpha_i}(3)=0$ if $m_i<3$. The exponent is uniformly bounded. Together with (\ref{blockprecision}) this gives positivity and $H_{d_*}\asymp A$. Since $\sum m_i\le N/3$, the core and \eqref{pureblock} give $\log A\ge(1/6-\xi-o(1))N\log N$. The transfer principle with \eqref{blockprecision} proves Theorem~\ref{thm:pleth} and Theorem~\ref{thm:main}(iii), with density from \eqref{U}. For a fixed $H\le S_d$ choose the $B_i$ as the characteristics of the irreducible characters of $H$ induced to $S_d$, and use induction in stages and Frobenius reciprocity for the wreath product. Degree $2$ cannot be included: $h_m[h_2]=\sum_{\lambda\vdash m}s_{2\lambda}$ vanishes on almost all uniform targets of size $2m$.

The short-cycle sum also gives the asymptotic size of the coefficient. Let $S=\sum m_iq_i$, $U_2=\sum m_iq_i^2$. By (\ref{blockconn}), only the first two terms of the pure connected series have nonvanishing size. They give
\[
 \log R_{\mathbf m}(1)=S r_\nu(2)+\tfrac12S^2(r_\nu(2^2)-r_\nu(2)^2)-\tfrac12U_2r_\nu(2^2)+o(1).
\]
Counting pairs of transpositions in the class algebra gives
$(N)_2^2r_\nu(2)^2=2(N)_2+4(N)_3r_\nu(3)+(N)_4r_\nu(2^2)$.
Substitute the content conditions and (\ref{plethhead}) to obtain the following formula, with no additional estimates:
\begin{equation}\label{two-moments}
 \begin{split}
 \log\frac{a(\boldsymbol\alpha;\nu)}{M_0}={}&Sr_\nu(2)-(1+2x)(S/N)^2\\
 &+x\sum_i\frac{m_i b_{i,(3,1^{d_i-3})}}{Nc_i}
 +x^3\sum_{i:d_i=3}\frac{(m_i/N)^3 r_{\alpha_i}(3)}{3c_i^2}+o(1).
 \end{split}
\end{equation}
For instance, $B=h_3$ and outer $h_m$, $N=3m$, give $c=1/6,q=3$ and
\[
 [s_\nu]h_m[h_3]=\frac{f^\nu}{6^m m!}\exp\left(Nr_\nu(2)-1-\tfrac43x+\tfrac49x^3\right)(1+o(1)).
\]
The formula is uniform in the outer labels. The first line of \eqref{two-moments} comes from the transposition pool, including its connected-pair correction. The last two terms come from the two critical three-cycle patterns. Table~\ref{tab:cubic} makes the distinction explicit for the three cubic inner functions. At $N=24$, exact cycle-index evaluation of $h_8[h_3]$ gives zero coefficients at $323$ of the $495$ shapes with $L_\nu\le9$ and $\ell(\nu)\le8$; the eventual positivity assertion is asymptotic.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lccc@{}}\toprule
$\beta$ & $c_\beta$ & $q_\beta$ & $a/M_0$ (up to $1+o(1)$)\\\midrule
$(3)$ & $1/6$ & $3$ & $\exp(Nr_\nu(2)-1-4x/3+4x^3 y/9)$\\
$(2,1)$ & $1/3$ & $0$ & $\exp(-x/3+x^3 y/9)$\\
$(1,1,1)$ & $1/6$ & $-3$ & $\exp(-Nr_\nu(2)-1-4x/3+4x^3 y/9)$\\\bottomrule
\end{tabular}
\caption{The three cubic plethysms $s_\alpha[s_\beta]$, with $N=3m$, $x=\Sigma_3(\nu)/N^2$ and $y=r_\alpha(3)$.}\label{tab:cubic}
\end{table}

\begin{corollary}[Total-variation convergence of wreath-product restrictions]\label{pl:wreathTV}
For $K=H\wr S_m$ as in Theorem~\ref{thm:pleth}, let $P_\nu(\xi)=\dim(\xi)[S^\nu\downarrow_K:\xi]/f^\nu$ for $\xi\in\mathrm{Irr}(K)$. Then $\|P_\nu-\mathrm{Pl}_K\|_{\mathrm{TV}}\to 0$ uniformly over $\nu\in\calU_N$.
\end{corollary}
\begin{proof}
Under $\mathrm{Pl}_K$, the color counts $(m_i)$ are multinomial with weights $\dim(\psi_i)^2/|H|$, and conditional on $(m_i)$ each $\alpha_i$ is Plancherel-distributed on $\calP_{m_i}$. Because the regular representation of $H$ has vanishing nonidentity power-sum coefficients, the color averages of $q_i$ and $b_{i,(3,1^{d-3})}/c_i$ vanish; hence $S=O_{\Prob}(\sqrt m)$ and the first three terms of \eqref{two-moments} tend to $0$ in probability. Column orthogonality gives $\E_{\mathrm{Pl}}[r_{\alpha_i}(3)^2]=3/(m_i)_3$ for $m_i\ge 3$, so the fourth term also tends to $0$ in probability. Since $P_\nu(\xi)/\mathrm{Pl}_K(\xi)=a(\boldsymbol{\alpha};\nu)/M_0\to 1$ in probability and both distributions are nonnegative with mean~$1$, Scheff\'e's lemma yields $\|P_\nu-\mathrm{Pl}_K\|_{\mathrm{TV}}=\E[(1-P_\nu/\mathrm{Pl}_K)_+]\to 0$ uniformly on $\calU_N$.
\end{proof}

\begin{corollary}[Refined row sums]\label{cor:refinedrowsums}
Fix a finite set $J\subseteq\{3,4,\ldots\}$, and let $Z_\rho$ be the centralizer of a permutation of type $\rho=\prod_{j\in J}j^{m_j}\vdash n$. For every sufficiently large $n$ and every $\lambda\in\calU_n$ of Theorem~\ref{thm:pleth}, the refined row sums $a_{\lambda\rho}=\dim(S^\lambda)^{Z_\rho}$ are strictly positive and admit a single polynomial-time witness rule, simultaneously over all such $\rho$. They can also be approximated in polynomial time with relative error $\exp(-\Omega((\log n)^3))$. The exceptional fraction of target partitions is $\exp(-\Omega(n^{1/6-\eps}))$ for fixed sufficiently small $\eps>0$.
\end{corollary}
\begin{proof}
The centralizer is $Z_\rho\cong\prod_{j\in J}(C_j\wr S_{m_j})$, with $C_j$ the cyclic subgroup generated by a $j$-cycle. Put $B_j=\ch\Ind_{C_j}^{S_j}\one$. These are fixed nonzero integral Schur-positive functions of degree $j$. Induction in stages, the wreath-product cycle index and Frobenius reciprocity give
\[
 a_{\lambda\rho}=[s_\lambda]\prod_{j\in J}h_{m_j}[B_j].
\]
Apply Theorem~\ref{thm:pleth} with outer labels $(m_j)$ (and $h_0=1$). This gives a restricted almost-all counting result for the multiplicities in Pak's Conjecture~8.5 \cite{Pak}.
\end{proof}

For arbitrary $\rho$, \eqref{bernsteinshared} also gives exact refined row sums at defect $k=n-L_\lambda$. The centralizer factorial moments are computed from
\[
 Z_{j,m}(\mathbf y)=[u^m]\exp\left(\sum_{h=1}^m\frac{u^h}{jh}\sum_{d\mid j}\varphi(d)y_{hd}^{j/d}\right).
\]
An outer $h$-cycle with rotation product of order $d$ induces $j/d$ cycles of length $hd$. In $\prod_j Z_{j,m_j}$ substitute $y_b=1+x_b$ for $b\le k$ and $y_b=1$ for $b>k$ (for a column, multiply every $y_b$, $b\ge1$, by $(-1)^{b-1}$). Extract $B_\gamma$ by $[x^{\mathbf m(\gamma)}]$. The exponential recurrence on the weighted-degree-$k$ truncation has $\sum_{v\le k}p(v)$ monomials and polynomial-bit denominators (dividing the centralizer order). The common Bernstein moment transform gives $n^{O(1)}e^{O(\sqrt{k+1})}$ bit time, hence FP and $\sharpP$ for $k=O(\log^2 n)$.

\section{Gaussian laws and larger counting domains}\label{sec:spectral}

This section answers the first question of Section~\ref{sec:further}: what happens when some labels are Plancherel-typical rather than uniform? Plancherel orthogonality provides bounds on the character of a typical diagram that can replace one or two of the geometric hypotheses in Section~\ref{sec:costs}. The Hermite expansion supplies the positive leading term required for counting. We first quantify the Gaussian approximation, then use it to prove the larger counting domains and to identify the limits of the dimension-weighted constituent laws.
\uses{Sections~\ref{sec:integer}--\ref{sec:engine}, Lemma~\ref{lem:budget}, and the orbit estimates of Section~\ref{sec:costs}. The results here are applications; the main line of the paper ends with Section~\ref{sec:costs}.}

For $\gamma$ with no ones and $s=|\gamma|\le n$, put
\[
 X_{\gamma,n}(\lambda)=\sqrt{(n)_s/z_\gamma}\,r_\lambda(\gamma1^{n-s}),\quad X_{j,n}=X_{(j),n},\quad X_{\varnothing,n}=1.
\]
Set these modes to zero above support $n$. The modes of support at most $n$ form an orthonormal basis by column orthogonality: $\E_{\pi_n}X_{\gamma,n}X_{\delta,n}=\one_{\gamma=\delta}$ for $|\gamma|,|\delta|\le n$. In particular, if $A_\lambda(s)=\sum_{|\gamma|=s}X_{\gamma,n}(\lambda)^2$, then $\E_{\pi_n}A_\lambda(s)=p_{\ge2}(s)$ for $s\le n$, and is zero otherwise.

The same orthogonality explains the difference between uniform and Plancherel labels in the typical Kronecker asymptotics of Section~5. For independent $\lambda,\mu,\nu\sim\pi_n$, put $R_n=n!g(\lambda,\mu,\nu)/(f^\lambda f^\mu f^\nu)$. The character formula gives
\[
 R_n-1=\sum_{\gamma\ne\varnothing}\sqrt{\frac{z_\gamma}{(n)_{|\gamma|}}}\,X_{\gamma,n}(\lambda)X_{\gamma,n}(\mu)X_{\gamma,n}(\nu).
\]
The squared $L^2$ norm after omitting the transposition term is $\sum_{s\ge3}\sum_{|\gamma|=s}z_\gamma/(n)_s=O(n^{-3})$: for $3\le s\le5$ this follows termwise, and for $s\ge6$ use $z_\gamma\le s^{s/2}$, $(n)_s\ge(n/e)^s$ and $p(s)\le2^s$. Hence the transposition term alone contributes to the limit at scale $n$. Kerov's theorem and independence yield
\[
 n(R_n-1)\ \Rightarrow\ \sqrt2\,G_1G_2G_3,
\]
where the $G_i$ are independent standard normal variables. The surviving three-cycles for uniform labels and the leading transposition fluctuation for Plancherel labels thus reflect different character scales.

\subsection{A quantitative Hermite comparison}
Let $\He_m$ be the probabilists' Hermite polynomials and write $Y_\gamma(x)=\prod_{j\ge2}\He_{m_j(\gamma)}(x_j)/\allowbreak\sqrt{m_j(\gamma)!}$. Kerov's central limit theorem \cite{IO} (see also \cite{Sniady}) identifies these as the limiting composite-cycle modes. For uniform positivity over a family of other labels we need a growing-support statement.

\begin{lemma}[Paired cycles]\label{lem:wick}
A monomial in the $X_{j,n}$ of weighted degree at most $D$ (weight $j$ for $X_{j,n}$) has Plancherel expectation differing from its expectation in independent standard normals by at most $n^{-1/2}\exp(CD\log(D+2))$, provided $4D^2\le n$. The same bound holds with one factor $X_{\gamma,n}$ counted at weight $|\gamma|$ and replaced by $Y_\gamma$ in the Gaussian expectation. For monomials of even total weight the error bound improves to $n^{-1}\exp(CD\log(D+2))$. Consequently
\begin{equation}\label{wickerror}
 \E_{\pi_n}|X_{\gamma,n}-Y_\gamma((X_{j,n})_j)|^2\le n^{-1}\exp(Cs\log(s+2)),\quad16s^2\le n.
\end{equation}
\end{lemma}
\begin{proof}
The mode is the eigenvalue of the class sum divided by the square root of its class size. The regular representation trace shows that the Plancherel expectation of a product is the identity coefficient of the product of these normalized class sums. Expand each class as an ordered list of its disjoint cycles, dividing by the multiplicity factorials. In a list of total weight $D'\le D$ with product the identity, every letter must occur at least twice. When there are exactly $D'/2$ letters, consider a connected component of $h$ cycles on $v$ letters. Their transposition words have total length $2v-h$. Returning to the identity in a connected transposition word requires at least $v-1$ joins and $v-1$ splits, so $h\le2$. A single nontrivial cycle cannot have identity product; hence the cycles occur in inverse pairs on disjoint supports. Counting each pairing contributes $(n)_{D'/2}/\prod_{\rm pairs}j$ before normalization. The $j$-factors cancel, and the falling factorial ratio is $1+O(D^2/n)$. The pairings are precisely Wick pairings; if $X_\gamma$ is present, its internal cycles are disjoint and cannot pair with one another, leaving the Hermite polynomial divided by the square root of its factorials. For each admissible equality pattern of the $D'$ cycle positions, its $v$ blocks receive $(n)_v$ distinct labellings. There are at most $(D')^{D'}$ patterns. Apart from the inverse-pair configurations, $v\le\lfloor(D'-1)/2\rfloor$, and if $D'$ is even, $v\le D'/2-1$. The normalization costs $n^{-D'/2}\exp(O(D\log(D+2)))$. Together with the $O(D^2/n)$ falling-factorial error this proves both moment bounds. Every monomial of $Y_\gamma$ has weighted degree congruent to $s$ modulo two, because a Hermite contraction removes two factors of the same weight. Thus every moment in the expansion of the squared difference has even total weight at most $2s$. In the Gaussian model this square is zero. Summing the even-weight errors with the Hermite coefficient bound $\exp(O(s\log(s+2)))$ gives \eqref{wickerror}. The equality-pattern count also gives exact moments by direct enumeration in polynomial time for $D=O(\log n/\log\log n)$.
\end{proof}

Fix $0<r_0<r<q<1$ and $d=\lfloor c_*\log n/\log\log n\rfloor$ with $c_*$ sufficiently small. Put $x_j=X_{j,n}(\mu)$. Require $\pi_n(\mu)\ge e^{-n^{2/3}}$ and
\begin{align}
 U(x)=\sum_j q^jx_j^2&\le\kappa d,\qquad \sum_s q^s A_\mu(s)\le e^d,\notag\\
 \sum_{|\gamma|>d}r^{|\gamma|}X_{\gamma,n}^2&\le e^{-c_0d},\notag\\
 \sum_{|\gamma|\le d}r^{|\gamma|}|X_{\gamma,n}-Y_\gamma(x)|^2&\le n^{-1/8}.\label{Bgood}
\end{align}
These conditions define the common family $\calB_n$.
Here $\kappa>0$ may be arbitrarily small. Its Plancherel complement has mass $e^{-\Omega(d)}$. We may take $r_0,r,q$ rational. The squared-energy conditions are rational computations by Section~3, and the finite Hermite comparison can use rational interval arithmetic for square roots, with a stricter acceptance threshold and error at most $n^{-1/8}/10$. The number of terms through $d$ and their bit lengths are polynomially bounded. Fixed-factor slack in the thresholds leaves all of the estimates below unchanged, so the common sufficient family can also be taken polynomial-time decidable. Indeed the energy tail and total energy bounds follow from the expectations of the energies and Markov's inequality; the Hermite comparison follows from the even-weight bound in Lemma~\ref{lem:wick}, and the dimension condition loses at most $p(n)e^{-n^{2/3}}$. For $U(x)$, require $x_j^2\le Bq^{-j/2}$ where $B=\kappa d/\sum_{j\ge2}q^{j/2}$. For $j\le\alpha d$ use the $2k$th moment with $k=\lfloor\alpha d/j\rfloor$; it is at most $(3k)^k$ by Lemma~\ref{lem:wick}. Take $\alpha$ small so $3k\le B$, giving exception at most $q^{jk/2}\le q^{\alpha d/4}$. For larger $j$ use the unit second moment and sum the geometric bounds.

\begin{lemma}[Positive Hermite main terms and transfer]\label{lem:hermitetransfer}
Suppose a fixed-layer tensor character sum, normalized by its identity term $D$, has expansion $\sum_\gamma b_\gamma\prod_{i=1}^j X_{\gamma,n}(\mu_i)$ for $j=1$ or $2$. Assume $|b_\gamma|,|a_\gamma|\le C r_0^{|\gamma|}$ and $|b_\gamma-a_\gamma|\le n^{-c}C_1^d$ through support $d$. Then on a common family (\ref{Bgood}), for every cutoff $k\ge d$ the normalized sum through $k$ equals
\begin{equation}\label{hermitehead}
 \sum_\gamma a_\gamma\prod_iY_\gamma(x_i)+O(e^{-c_1d}).
\end{equation}
If the Hermite main term on the right is at least $e^{-c_1d/2}$, if $\log D=\Omega(n)$, and if individual polarized terms of total support $s$ have envelopes $C D R^s(1+\sum_i A_{\mu_i}(s))$ with fixed $R<q<1$, then the positive counting test succeeds, with a rejected fraction $e^{-\Omega(\log^2 n)}$ and deterministic precision cost $n^{O(1)}\exp(O(\sqrt{b+d+1}))$ for $b$ relative bits.
\end{lemma}
\begin{proof}
Diagonal Mehler (or the Hermite generating series) gives
\[
 \sum_\gamma q^{|\gamma|}Y_\gamma(x)^2=\prod_{j\ge2}\frac{\exp(q^jx_j^2/(1+q^j))}{\sqrt{1-q^{2j}}}\le C_q e^{U(x)}.
\]
For either number of coordinates, regard the one-coordinate case as a product with a dummy factor $1$ (whose weighted squared sum $\sum_s p_{\ge2}(s)q^s$ is finite). Cauchy--Schwarz with weight $r^s$ bounds the actual tail by $Ce^{-c_0d/2}$, since at least one factor has the small tail in (\ref{Bgood}) and the other has bounded tail. With weight $q^s$ the Hermite tail is $C(r_0/q)^d e^{\kappa d}$. On the finite main term, replacing the factors costs at most $n^{-1/16}e^{O(d)}$ by the finite Hermite comparison in \eqref{Bgood} and the weighted norms; replacing the coefficients costs $n^{-c}e^{O(d)}$. Small $\kappa,c_*$ give (\ref{hermitehead}). The envelopes divided by $D$ are at most $C'e^d(R/q)^s$. Use the short cutoff $J$ for polarization, keeping those multiplicities explicitly in the label, rather than merging them into the main term at weight zero. The weight in the transfer theorem is now the total moved support. If short counts are instead pooled, sum the same envelope over their at most $(s+1)^J$ possible values at each total support $s$ and use $s\ge u$, where $u$ is the unpooled weight. In either convention a slightly larger geometric base absorbs the polynomial factor. Thus the absolute tail beyond cutoff $k$ is $D e^{O(d)-\Omega(k)}$. The lower bound and weighted norm give $H_{d_*}/D=e^{O(d)}$ and $H_{d_*}/D\ge e^{-O(d)}$. Since $d=o(d_*)$, Theorem~\ref{thm:transfer} with Proposition~\ref{prop:compiler} applies with $A=D$ (absorb $e^{O(d)}$ into a slightly larger geometric base for $s>d_*$). The relative tail beyond $k$ is $e^{O(d)-\Omega(k)}$. The verifier uses rational energies and the explicit capacity test, without deciding all analytic conditions of (\ref{Bgood}).
\end{proof}

The required polarized energy envelopes can be obtained uniformly from the following simple observation. If two long types agree in support $u$ and length $h>0$, with all parts greater than $J\ge2$, then
\begin{equation}\label{zcompare}
 \frac{z_{\gamma'}}{z_\gamma}\le\left(\frac{e(u/h)^2}{J+1}\right)^h\le e^{\eta_J u},\qquad \eta_J=\frac{1+\log(J+1)}{J+1}.
\end{equation}
For $h=0$ both types are empty and the ratio is one. For $h>0$ the numerator is at most $(u/h)^h h!$, the denominator at least $(J+1)^h\prod m_j!$, and $h!/\prod m_j!\le(eu/h)^h$ by the composition bound. Increasing $J$ makes both the ratio cost per letter and the polarization cost $4^{ht}$ arbitrarily small. Thus the same choice of short cutoff absorbs these costs into any strictly geometric bound with base less than one. A distinguished mode is bounded by $\sqrt{A_\mu(s)}$; products of two such factors are bounded by their mean energy.

\subsection{Mehler and exponential main terms on Plancherel slices}
For two distinguished coordinates $\mu,\nu$, write $b_\gamma=\prod_i r_{\lambda_i}(\gamma)$ for the remaining fixed layers. When one has $L_{\lambda_i}\le(1-\eps)n$, Roichman's bound gives $|b_\gamma|\le r_0^s$. Lemma~\ref{lem:indep} compares these coefficients, uniformly in the other shapes, to $a_\gamma=\prod_j a_j^{m_j}$ with $a_j=b_{(j)}$, at error $O(s^2/n)$ for a fixed number of layers. The Hermite series in (\ref{hermitehead}) is the product of Mehler kernels
\begin{equation}\label{mehlerhead}
 \prod_{j\ge2}\frac{1}{\sqrt{1-a_j^2}}
 \exp\left(\frac{2a_jx_j y_j-a_j^2(x_j^2+y_j^2)}{2(1-a_j^2)}\right),
\end{equation}
with $a_j=0$ for $j>n$. Its logarithm is bounded below by $-C(U(x)+U(y))$ because $|a_j|\le r_0^j$; choosing $\kappa$ small makes it at least $-c_1d/2$. In (\ref{zcompare}) take $J$ large enough that the factors for two energy modes and all polarizations preserve an exponential base $R<1$. This gives the envelope required by Lemma~\ref{lem:hermitetransfer}. Finally $f^\lambda\ge e^{c_\eps n}$ for a diagram at the linear side margin: if $L\le n/4$ use the hook bound $n!/L^n$; otherwise orient a longest row and put $b=\lfloor L/2\rfloor$. If the second row has length at least $b$, the diagram contains $(b,b)$ and hence exponentially many tableaux. Otherwise fill the first $b$ boxes and interleave the remaining row with a fixed tableau below it; the two collections are incomparable and give $\binom{n-b}{L-b}\ge e^{c_\eps n}$. With the Plancherel dimension conditions this proves $\log D=\Omega(n)$. Lemma~\ref{lem:hermitetransfer} applies. Deleting a first row or column longer than $(1-\eps)n$ bounds the omitted uniform fraction by $2n p(\lceil\eps n\rceil)/p(n)$, giving the claimed exponent by Hardy--Ramanujan. For an ordinary tensor product the multiplicity satisfies $g(\lambda,\mu,\nu)\le f^\lambda$ by character orthogonality and $|r_\lambda|\le1$. On the two dimension conditions, the mass of the omitted labels is at most $e^{n^{2/3}}\pi_n(L>(1-\eps)n)$. The side tail of Lemma~\ref{lem:tails} proves the dimension-weighted assertion. A diagonal choice $\eps\downarrow0$ sufficiently slowly gives families of Plancherel mass $1-o(1)$ on which for every distinct pair all zeros lie outside the corresponding side window, and their number in $\calP_n$ is $\exp(o(\sqrt n))$; the trivial constituent is absent, so this number is at least one. Thus the zero fraction has logarithmic rate $-(\pi\sqrt{2/3}+o(1))\sqrt n$.

For a single remaining factor $\lambda$, denote the product in \eqref{mehlerhead}, evaluated at the character coordinates of $\mu,\nu$, by $\mathcal G_{\lambda,n}(\mu,\nu)$. Figure~\ref{fig:mehler} compares this expression with exact coefficients.

\begin{figure}[tbp]\centering

\caption{Exact normalized Kronecker coefficients and the Mehler product \eqref{mehlerhead} on identical logarithmic axes, at $n=24$. In the $3000$ reproducible independent draws (Python \texttt{random.Random(20261214)}, descending lexicographic partition order; \texttt{choice} for $\lambda$, \texttt{choices} with dimension-squared weights for $\mu,\nu$), $\mu,\nu$ have Plancherel law and $\lambda$ is uniform among shapes with $L_\lambda\le18$. Dots: $L_\lambda\le12$, median relative difference $0.39\%$; circles: $L_\lambda>12$, median $3.85\%$. Differences are divided by the exact normalized coefficient. All sampled coefficients are positive and all points are displayed.}\label{fig:mehler}
\end{figure}

For one distinguished coordinate the expansion of a triple is instead
\begin{equation}\label{onebasis}
 \frac{g(\lambda,\mu,\nu)}{D}=\sum_\gamma b_\gamma X_{\gamma,n}(\mu),\qquad
 b_\gamma=\sqrt{(n)_s/z_\gamma}\,r_\lambda(\gamma)r_\nu(\gamma).
\end{equation}
It is the density of the dimension-weighted tensor-product law $P_{\lambda,\nu}(\mu)=f^\mu g(\lambda,\mu,\nu)/(f^\lambda f^\nu)$ relative to $\pi_n$. The spectral budget following Lemma~\ref{lem:budget} gives $|b_\gamma|\le\omega^s$ on $\calA_{n,4}(a)^2$, for arbitrarily small fixed $\omega$ by decreasing $a$, including mixed types of identical support and length. With $\theta_j=b_{(j)}$, (\ref{facterror}) gives
\begin{equation}\label{hermitecoeff}
 b_\gamma=\prod_j\frac{\theta_j^{m_j(\gamma)}}{\sqrt{m_j(\gamma)!}}+O(n^{-c}C^s)
\end{equation}
for logarithmic support. This follows by multiplying the two character estimates and using $\prod_j(n)_j^{m_j}/(n)_s=1+O(s^2/n)$. The same comparison remains valid for fixed-amplitude exterior and transposition conditions by the last part of Lemma~\ref{lem:budget}. The Hermite main term is now
\begin{equation}\label{exphead}
 \exp\left(\sum_{j\ge2}\theta_jx_j-\tfrac12\sum_{j\ge2}\theta_j^2\right),
\end{equation}
whose logarithm is bounded below by $-O(\sqrt d)$ by Cauchy--Schwarz in $U(x)$, since $\sum \theta_j^2q^{-j}=O(1)$. The mixed bound and (\ref{zcompare}) supply the one-coordinate energy envelope, and the core dimension bound gives $\log D=\Omega(n\log n)$. All hypotheses of Lemma~\ref{lem:hermitetransfer} are again met. This proves Theorem~\ref{thm:slices}. By orthogonality $\norm{P_{\lambda,\nu}/\pi_n}_{L^2(\pi_n)}^2=\sum_\gamma b_\gamma^2=O(1)$, so the common family also contains $1-o(1)$ of the tensor-product dimension, uniformly in these pairs. The transition from uniform to Plancherel hypotheses has changed the analytic cost of a cycle, while the exact arithmetic and the precision test have stayed the same.

The macroscopic rule also has a single-tableau realization. The Hermite norm estimates give $g/D\le e^{O(d)}$ on the common family, where $D=f^\xi f^\eta f^\tau/n!$. For any ordering $(\xi,\eta,\tau)$ of a Kronecker triple, $g/f^\xi=(g/D)\sqrt{\pi_n(\eta)\pi_n(\tau)}$. The maximal-dimension estimate \cite{VK} and $d=O(\log n/\log\log n)$ show that the ambient interval, of length at most $3g$, fits inside the least-dimensional tableau set for large $n$. The actual ambient-interval size condition is decidable; on the union with the geometric domain choose the first successful certificate in a fixed order.

\subsection{Gaussian laws of representation decompositions}
\begin{lemma}[Spectral limits and change of measure]\label{lem:spectral-limit}
Let $D_n$ be a probability density against one or two independent Plancherel measures, expanded in the orthonormal modes $X_{\gamma,n}$ (or their paired products). Suppose the coefficients converge at each fixed type and the squared coefficient tails are bounded by a summable sequence of support levels independent of $n$. Then $D_n$ converges jointly with every finite set of single-cycle modes to the corresponding Hermite series, with convergence of second moments. If the limit is a density of mean one, this also gives convergence of expectations of bounded continuous functions of the modes under the changed law, and of $\tfrac12\E|D_n-1|$. For the change-of-measure conclusions alone, joint convergence to a mean-one density suffices. Even without a summable tail, convergence of each fixed coefficient to the coefficients of a finite-mode Gaussian shift implies convergence of all fixed-mode polynomial moments under the changed law.
\end{lemma}
\begin{proof}
Truncate at fixed support and use Lemma~\ref{lem:wick}. Orthogonality controls the squared tails uniformly, so letting the cutoff grow proves the first assertion and second-moment convergence. For the remaining assertions, nonnegative mean-one densities converging to a mean-one density are uniformly integrable, by applying convergence to $\min(D_n,A)$ and then letting $A\to\infty$. Truncating the density in the change-of-measure identity and in the total-variation formula proves the claims. For the last assertion, class-sum multiplication expands each polynomial of finitely many single-cycle modes in the basis through its weighted degree. Lemma~\ref{lem:wick} gives the limiting Hermite coefficients, and expectation under $D_n$ replaces each basis mode by its density coefficient. This proves convergence of polynomial moments to the Gaussian shift; its law is moment-determinate.
\end{proof}
For the two-coordinate setting, suppose $a_j\to a_j^\infty$ for each fixed $j\ge2$. The tail bound $\sum_{s>k}p(s)r_0^{2s}$ permits Lemma~\ref{lem:spectral-limit}; the limit is the product of Mehler factors in \eqref{mehlerhead}, independent with mean one and second moments $(1-(a_j^\infty)^2)^{-1}$. In the ordinary tensor-product setting this is the density of the stationary joint law. The limiting transition is therefore the independent Gaussian autoregression
\[
 W_j=a_j^\infty Z_j+\sqrt{1-(a_j^\infty)^2}\,\xi_j,
\]
where the initial coordinates $Z_j$ and innovations $\xi_j$ are independent standard normals. In particular, the limiting correlations in the stationary tensoring chain \cite{Fulman} are the single-cycle normalized characters $a_j^\infty$.

\paragraph{The plethystic shift.}\label{sec:plethtilt}

The plethysm main term is the one-variable counterpart of the Hermite main term of Lemma~\ref{lem:hermitetransfer}. Under Plancherel measure, character orthogonality gives
\[x=\Sigma_3(\nu)/N^2=O_{\Prob}(N^{-1/2}),\qquad N r_\nu(2)=\sqrt{2N/(N-1)}\,X_{2,N}(\nu).\]
 Equation~\eqref{two-moments} therefore collapses uniformly in all outer labels on a set of Plancherel probability $1-o(1)$ to
\begin{equation}\label{plethtilt}
 \log\frac{a(\boldsymbol{\alpha};\nu)}{M_0}
 =\sqrt{2}\,\frac{S}{N}\,X_{2,N}(\nu)-\biggl(\frac{S}{N}\biggr)^2+o_{\Prob}(1).
\end{equation}
When $S/N\to b$, the limit is the mean-one Hermite exponential $\exp(\sqrt{2}\,bZ-b^2)$. The density $a/M_0$ has mean one by taking dimensions of the induced wreath-product representation. Equation~\eqref{plethtilt} and Lemma~\ref{lem:spectral-limit} therefore give the shifted Gaussian $\mathcal N(\sqrt{2}\,b,1)$ for the transposition mode, with all higher modes independent standard Gaussians.

\subsection{The critical long-row transition}
The Mehler law suggests a boundary at amplitude one. We now locate it in a long-row model, where the row contribution to the character is of the same order as the geometric cycle cost. Let $\lambda=(h,\alpha)$ and $\nu=(k,\beta)$ have $h/n^{3/4}\to a>0$, $k/n^{3/4}\to b>0$, with both residual diagrams of side $O(\sqrt n)$. Assume the cores are self-conjugate to identify the limiting law.

\begin{lemma}[Long-row estimate]\label{lem:longrow}
For each fixed $\delta>0$ and all sufficiently large $n$, uniformly for positive compact amplitude intervals and residual diagrams of side $O(\sqrt n)$ as above,
\[
 |r_\lambda(\gamma)|\le n^{-s/4}(a+\delta)^s C^{m_2(\gamma)}.
\]
Here for an amplitude interval $a$ may be replaced by its upper endpoint. If the core is self-conjugate, then for every fixed $j\ge2$, $n^{j/4}r_\lambda(j)\to a^j$.
\end{lemma}
\begin{proof}
Let $m=\lceil C_0\sqrt n\rceil$ enclose the core and $x=m/h$. In (\ref{SF}), select those cycles of $\tau$ colored in the core rows. If they contain $u$ letters, at least $u-|\sigma|$ column cycles meet the core, where $|\sigma|$ is transposition length. Dividing the coloring count by $h^s$ and summing choices bounds it by $m^{-|\sigma|}\prod_{c\in\cyc(\tau)}w_{|c|}$, with $w_j=1+mx^j$. For $s\le n^{1/3}$, let the positive operator $T$ on functions of permutations be $Tf(\tau)=m^{-1}\sum_e f(e\tau)$, the sum over transpositions. A permutation of transposition length $r$ has at least $r!$ shortest words, by choosing a transposition decreasing its length at each step. Therefore the absolute coloring sum is at most $h^s(e^TW_0)(\gamma)$, where $W_z(\tau)=\prod_c w_{|c|}(z)$ and only $w_2(z)=w_2+zw_1^2/m$ depends on $z$. Splitting a two-cycle contributes exactly $\partial_z W_z$. All joins and splits into two lengths at least two have bounded weight ratio, since $mx^2$ and $w_1^2/m$ are bounded. Splits producing one singleton have ratio $O(w_1)$ and there are at most $s$ of them. Thus $TW_z\le\partial_zW_z+C(s^2/m+sw_1/m)W_z$. Positivity of the operator exponential, by differentiation of $e^{(1-z)T}e^{C(s^2/m+sw_1/m)z}W_z$, gives $e^TW_0\le e^{o(s)}W_1$. On $\gamma$ there are no singleton cycles; $w_j=1+O(n^{-1/4})$ for $j\ge3$ and $w_2(1)=O(1)$. Since $n^s/(n)_s=e^{o(s)}$ on this range, the desired bound follows.

For larger support expand the long row by Bernstein's identity as in Lemma~\ref{lem:large}. The sum of the absolute inducing dimensions divided by $f^\lambda$ is $e^{O(n^{1/4})}$. Indeed \eqref{rowhookshared} bounds the first-row ratio by $\exp((n-h)/(h-m+1))$. For a vertical $i$-strip of the core, branching onto the sign representation gives
\[
 \sum_{\alpha/\zeta\text{ vertical }i\text{-strip}}f^\zeta/f^\alpha
 =\frac1{i!}\sum_{\sigma\in S_i}\sgn(\sigma)r_\alpha(\sigma)\le C_1^i/i!.
\]
Here $i\le m$, and the orbit estimate at core rank $n-h$ gives $|r_\alpha(\sigma)|\le(C/\sqrt n)^{|\sigma|}$ (sum deficits and use $s\le2|\sigma|$); the insertion product $\prod_{j<i}(1+jC/\sqrt n)$ bounds the sum. Multiplying by $\binom n{h+i}/\binom nh\le(n/h)^i$ proves the dimension assertion. In the induced character, assigning a chosen collection of letter cycles of total length $u$ to the trivial block has probability at most $((h+i)/n)^u$. The ribbon estimate (\ref{ribbon}) in the residual core then bounds the normalized average by the product, over cycles of length $j$, of $((h+i)/n)^j+C^j n^{-(j-1)/2}$. For $j\ge3$ the second term gains at least $n^{-j/12}$ over $n^{-j/4}$, so for large $n$ the sum is at most $n^{-j/4}(a+\delta/2)^j$. At $j=2$ allow a constant factor. Since $s>n^{1/3}$, the prefactor $e^{O(n^{1/4})}$ is absorbed by the remaining amplitude margin.

For the fixed-cycle limit, interior colorings in (\ref{SF}) are $O(n^{(j+1)/2})$. A coloring rooted in the exterior of the long row with $R$ row cycles and $C'$ column cycles costs at most $O(h^{C'}m^{R-1})$. Since $R+C'\le j+1$, only $R=1,C'=j$ can contribute at order $n^{3j/4}$; its signed count is $\sum_i\lambda_i^j\sim h^j$. This proves the limit for $j\ge3$. For $j=2$, (\ref{contents}) and self-conjugacy give $(n)_2r_\lambda(2)=h(h-1)-2(n-h)$.
\end{proof}

\begin{theorem}[Transition at product amplitude one]\label{thm:transition}
Let $t=ab$ under the hypotheses preceding Lemma~\ref{lem:longrow}, including self-conjugacy of the cores. For $0<t<1$ define $v(t)=-\log(1-t^2)-t^2$. Under Plancherel the density $P_{\lambda,\nu}/\pi_n$ converges in distribution and second moment to $\exp(\sqrt{v(t)}Z-v(t)/2)$, where $Z$ is standard normal. In particular
\[
 \lim_{n\to\infty}\norm{P_{\lambda,\nu}-\pi_n}_{\rm TV}=
 \begin{cases}2\Phi(\sqrt{v(t)}/2)-1,&t<1,\\1,&t\ge1.\end{cases}
\]
On compact amplitude intervals with product of the upper endpoints less than one, the same exact counting rule as in the one-Plancherel regime works with a common Plancherel family (without requiring self-conjugate cores).
\end{theorem}
\begin{proof}
For the long-row inputs, $E_l=O(n^{3/4})$ and $|\Sigma_2|=O(n^{3/2})$ by the side bound on the residual cores and the first-row lengths. For subcritical amplitudes use Lemma~\ref{lem:longrow} in (\ref{onebasis}) and choose $\omega=(a+\delta)(b+\delta)<1$. The factor $C^{m_2}$ is absorbed by $\sqrt{2^{m_2}m_2!}$ in the centralizer; hence the mixed bound is $C'\omega^s$ for types agreeing also in transposition count. Formula (\ref{hermitecoeff}) holds by the fixed-amplitude part of Lemma~\ref{lem:budget}. The Hermite coefficients satisfy the bound of Lemma~\ref{lem:hermitetransfer} with a slightly larger base (absorb the fixed excess constants at small lengths by their factorials). All conditions of the one-coordinate proof follow, including (\ref{zcompare}) with $J\ge3$. For the limiting law, $\theta_j\to t^j/\sqrt j$ and the squared coefficient tail is at most $C\sum_{s>D}p(s)\omega^{2s}$. Lemma~\ref{lem:spectral-limit} identifies the limit \eqref{exphead} with independent Gaussian coordinates, of variance parameter $v(t)=\sum_{j\ge2}t^{2j}/j$. Its second moment is $e^{v(t)}$; the same lemma gives convergence of total variation to one half the mean absolute difference of the lognormal density from one, which by Gaussian integration equals the claimed formula.

For $t\ge1$, the finite-mode assertion of Lemma~\ref{lem:spectral-limit} gives independent normals of means $t^j/\sqrt j$ under the constituent law, and mean-zero normals under Plancherel. For $v_J=\sum_{j=2}^Jt^{2j}/j$, the test $\sum_{j=2}^J(t^j/\sqrt j)X_{j,n}>v_J/2$ has limiting probability difference $2\Phi(\sqrt{v_J}/2)-1$. Let $J\to\infty$: $v_J\to\infty$, proving singularity.
\end{proof}

The transition shows why paying half the cycle cost with one Plancherel coordinate leads to the $3/4$ side scale for the others: the limiting spectral energy ceases to be summable exactly when the product of the long-row amplitudes reaches one. The parameter $hk/n^{3/2}$ is therefore an actual boundary of the tensor-product law, not merely a threshold in a character inequality.

\begin{corollary}[The edge of the tensor-product diagram]\label{cor:edge}
Fix $r\ge2$. Let $\lambda^{(i)}=(h_i,\alpha^{(i)})\vdash n$, where $h_i/n^{1-1/(2r)}\to a_i>0$ and all $L_{\alpha^{(i)}}=O(\sqrt n)$. Put $t=\prod_i a_i$ and let $\mu$ have the dimension-weighted constituent law of $\bigotimes_i S^{\lambda^{(i)}}$. Then
\[
 \frac{\mu_1}{\sqrt n}\longrightarrow \varphi(t):=
 \begin{cases}2,&t\le1,\\t+t^{-1},&t>1,\end{cases}
 \qquad \frac{\mu'_1}{\sqrt n}\longrightarrow2
\]
in probability, with exceptional probabilities $\exp(-\Omega(\sqrt n))$ for every fixed positive tolerance. In particular this gives the two-factor edge at $t=ab$, without requiring self-conjugacy of the cores.
\end{corollary}
\begin{proof}
\emph{Induction from a common intersection.} By Pieri, $S^{\lambda^{(i)}}$ occurs in the module $M_i$ induced from $\one\boxtimes S^{\alpha^{(i)}}$ on $S_{h_i}\times S_{n-h_i}$. Equation~\eqref{rowhookshared} bounds $\dim M_i/f^{\lambda^{(i)}}$ by $\exp((n-h_i)/(h_i-L_{\alpha^{(i)}}+1))$. The dimension-weighted law of the original tensor product assigns to any event at most $\prod_i(\dim M_i/f^{\lambda^{(i)}})$ times its probability under the larger module. This factor is $\exp(O(n^{1/(2r)}))$.

The tensor product of the induced modules is a sum over orbits of tuples of subsets $H_i$ of size $h_i$. The orbit is specified by the sizes of the blocks $B_A=\{x:\{i:x\in H_i\}=A\}$, $A\subseteq[r]$. On each orbit the stabilizer is the product of the symmetric groups on the blocks, and the tensor product of the core representations restricts to it. The block $B_{[r]}$ carries the trivial representation. In the dimension-weighted law the orbit has the probability of its block sizes for independent uniform $H_i$. Successive hypergeometric intersections give $j=|B_{[r]}|=(t+o_{\Prob}(1))\sqrt n$. More precisely, for any fixed tolerance in $j/\sqrt n$, and a sufficiently large constant $C$, all $|B_A|\le Cn^{1-|A|/(2r)}$ and $j$ lies within that tolerance of $t\sqrt n$ except with probability $e^{-\Omega(\sqrt n)}$: condition on each preceding intersection and apply the hypergeometric Chernoff bound, since every expected intersection size is at least of order $\sqrt n$.

\emph{Character bound on the complement.} By induction in stages the orbit module is $\Ind_{S_j\times S_{n-j}}^{S_n}(\one\boxtimes U)$ for the induced module $U$ of the other blocks. Its normalized character $r_U=\chi_U/\dim U$ is an average over allocations of the cycles of a permutation to those blocks. For a specified allocation of $s$ moved letters the probability is $\prod_{A\ne[r]}(|B_A|)_{s_A}/(n-j)_s$, where $s_A$ letters go to block $A$. Since $(n-j)_s\ge((n-j)/e)^s$, the probability is bounded by the product of $C^d n^{-d|A|/(2r)}$ for each cycle of length $d$ assigned to $A$. Such a cycle enters $r-|A|$ cores; by \eqref{ribbon} their combined normalized character costs at most $C^d n^{-(r-|A|)(d-1)/2}$, with constants depending on $r$. The exponent is minimized at $|A|=r-1$, for $d\ge2$. Summing the at most $(2^r)^k$ allocations of $k$ cycles yields
\[
 |r_U(\gamma)|\le C^s n^{-(1-1/(2r))s+k/2},\qquad
 \norm{P_U/\pi_{n-j}}_2^2\le
 \exp\left(\sum_{d\ge2}\frac{C^{2d}}d n^{1-(1-1/r)d}\right).
\]
The second bound is orthogonality followed by summation of the cycle-index series. It is $O(1)$ for $r=2$ and $1+O(n^{-1+2/r})$ for $r\ge3$, uniformly on the above block sizes.

\emph{The Pieri transition.} Inducing with the trivial $j$-block sends a constituent $\tau$ to $\mu$ with probability $f^\mu/(\binom nj f^\tau)$ when $\mu/\tau$ is a horizontal $j$-strip. Write $Q_j$ for the law obtained by applying this Markov kernel to $\pi_{n-j}$. By Cauchy--Schwarz any event of $Q_j$-probability $\epsilon$ has probability $O(\sqrt\epsilon)$ under the orbit module. The law $Q_j$ is the RSK shape of a uniformly ordered word with $j$ equal smallest letters and $n-j$ distinct others, by Pieri. Realize the word by $j$ independent uniform points on the bottom edge of the unit square and $n-j$ independent uniform interior points, read in increasing horizontal coordinate. A longest weakly increasing subsequence collects edge points up to some $u$, then an increasing subsequence in the rectangle to their right. The ordinary longest-increasing-subsequence law \cite{BDJ}, the law of large numbers on the edge and monotonicity on a finite grid of $u$'s give the limit $\max_{0\le u\le1}(tu+2\sqrt{1-u})=\varphi(t)$. A strictly decreasing subsequence uses at most one edge point and has limit $2$ after division by $\sqrt n$. Both lengths are one-Lipschitz in the independent points, and a length of at least $b$ is certified by $b$ points. Talagrand's inequality \cite{Tal} gives $e^{-\Omega(\sqrt n)}$ tails for fixed deviations on this scale, uniformly for $j/\sqrt n$ sufficiently close to $t$: changing the number of edge points by $i$ changes either length by at most $|i|$ under a coupling. Combining the intersection, character and hook-ratio estimates proves the corollary.
\end{proof}
The critical scale $n^{1-1/(2r)}$ is thus determined by the expected common intersection $\prod_i h_i/n^{r-1}$. For two factors the limiting edge and the spectral transition of Theorem~\ref{thm:transition} agree at $t=1$. The curve is also the outlier location of a rank-one deformation of a Wigner matrix with spectral edge $2$ \cite{FP}; the comparison concerns edge locations, not fluctuation laws. Figure~\ref{fig:edge} shows the two-factor case.

\begin{proposition}[The transition for conjugacy classes]\label{prop:classtransition}
For an arbitrary cycle type $\rho$, use $a_{\lambda\rho}=\dim(S^\lambda)^{Z_\rho}$ as in Corollary~\ref{cor:refinedrowsums}, so the row sum is $\sum_\rho a_{\lambda\rho}$. The constituent law of the class representation is $P_\rho(\lambda)=a_{\lambda\rho}f^\lambda z_\rho/n!$. Suppose $m=m_1(\rho)$ satisfies $m/\sqrt n\to c\ge0$ and $jm_j(\rho)\le\sqrt n(\log n)^2$ for $j\ge2$. Then the edge limits of Corollary~\ref{cor:edge} and the total-variation limit of Theorem~\ref{thm:transition} hold with $t=c$. Under Plancherel measure, $a_{\lambda\rho}z_\rho/f^\lambda$ converges in distribution to the same lognormal density for $c<1$, and to zero in probability for $c\ge1$. In particular the refined row sum is positive with Plancherel probability $1-o(1)$ for $c<1$. For uniform $\rho$, the fractions of subcritical ($c<1$) and supercritical types tend to $1-e^{-\pi/\sqrt6}$ and $e^{-\pi/\sqrt6}$ (about $72.3\%$ and $27.7\%$).
\end{proposition}

\begin{proof}
Remove the $m$ fixed points, leaving $\rho'\vdash N=n-m$. The centralizer is $S_m\times Z_{\rho'}$, so $P_\rho=P_U\kappa_m$, where $U=\Ind_{Z_{\rho'}}^{S_N}\one$ and $\kappa_m$ is the preceding Pieri kernel. Put $\Lambda=\sqrt n(\log n)^2$. The support of a commuting permutation is a union of cycles of $\rho'$, so the number with support $s$ is at most
\[
 \sum_{\sum jq_j=s}\prod_{j\ge2}\binom{m_j(\rho')}{q_j}j^{q_j}q_j!\le p(s)\Lambda^{s/2}.
\]
Orthogonality gives $\norm{P_U/\pi_N-1}_2^2=\sum_{C\ne\{1\}}|Z_{\rho'}\cap C|^2/|C|$, with $C$ ranging over conjugacy classes. As $|C|\ge(N/e)^s s^{-s/2}$, the support-$s$ contribution is at most $p(s)^2(e\Lambda\sqrt s/N)^s$. The sum for $2\le s\le n/(\log n)^5$ is $o(1)$, using $p(s)\le2^s$ and the bound $O((\log n)^{-1/2})$ on the base. For larger supports, $|Z_{\rho'}|\le\Lambda^{\sum_j m_j(\rho')}=\exp(O(\sqrt n(\log n)^4))$, while $\log|C|\ge\Omega(n/(\log n)^4)$. Bounding the sum of squared intersections by $|Z_{\rho'}|^2$ proves $\norm{P_U/\pi_N-1}_2=o(1)$.

Let $Q_m=\pi_N\kappa_m$. Conditional expectation under the common Pieri kernel contracts the $L^2$ norm, so $\|dP_\rho/dQ_m-1\|_2=o(1)$. Consequently $P_\rho(A)\le(1+o(1))Q_m(A)^{1/2}$ for every event $A$. This transfers the exponential edge concentration as well as total variation $o(1)$ from the repeated-letter model. For $Q_m$, the coefficient of $X_{\gamma,n}$ is $(m)_s/\sqrt{z_\gamma(n)_s}$, $s=|\gamma|$: all moved letters must lie in the trivial block. The fixed-type limits are products of $c^j/\sqrt j$, with the multiplicity factorials as in \eqref{hermitecoeff}; for $c<1$ the squared tail is at most $\sum_{s>d}(m^2/n)^s$, since $\sum_{|\gamma|=s}1/z_\gamma\le1$. The proof of Theorem~\ref{thm:transition} now applies, with its finite-mode moment test for $c\ge1$. The normalized refined row sum is the density $P_\rho/\pi_n$, differing from $Q_m/\pi_n$ by $o(1)$ in $L^1$. In the singular regime the expectation of its minimum with one equals $1-\norm{P_\rho-\pi_n}_{\rm TV}\to0$.

For uniform $\rho$, $\Prob(m_j\ge r)=p(n-jr)/p(n)$ by deletion. Hardy--Ramanujan gives the nontrivial-cycle bounds with probability $1-o(1)$ and an exponential limit of rate $\pi/\sqrt6$ for $m_1/\sqrt n$. This gives the two fractions. The corresponding conditional positivity and outlier assertions follow by applying the limits along convergent subsequences of amplitudes on compact intervals away from one, then letting the excluded probability tend to zero.
\end{proof}

\begin{figure}[!htbp]\centering
\begin{minipage}[t]{.48\linewidth}\centering
\small (a) Spectral transition\par\smallskip
\begin{tikzpicture}[font=\footnotesize,scale=.91]
\draw[line width=.45pt] (0,0) rectangle (5.6,5.6);
\draw (0.0000,0)--++(0,-.075) node[below=1pt] {$0$};
\draw (1.1200,0)--++(0,-.075) node[below=1pt] {$0.5$};
\draw (2.2400,0)--++(0,-.075) node[below=1pt] {$1$};
\draw (3.3600,0)--++(0,-.075) node[below=1pt] {$1.5$};
\draw (4.4800,0)--++(0,-.075) node[below=1pt] {$2$};
\draw (5.6000,0)--++(0,-.075) node[below=1pt] {$2.5$};
\draw (0,0.0000)--++(-.075,0) node[left=1pt] {$0$};
\draw (0,2.8000)--++(-.075,0) node[left=1pt] {$\tfrac12$};
\draw (0,5.6000)--++(-.075,0) node[left=1pt] {$1$};
\node[below=16pt] at (2.8,0) {$t=h^2/n^{3/2}$};
\node[rotate=90] at (-.84,2.8) {$\|P_{\lambda,\lambda}-\pi_n\|_{\rm TV}$};
\draw[black!35,densely dashed,line width=.35pt] (2.2399999999999998,0)--(2.2399999999999998,5.6);
\draw[line width=.8pt] plot coordinates {(0.000000,0.000000) (0.022400,0.000158) (0.044800,0.000632) (0.067200,0.001422) (0.089600,0.002529) (0.112000,0.003953) (0.134400,0.005694) (0.156800,0.007753) (0.179200,0.010132) (0.201600,0.012831) (0.224000,0.015850) (0.246400,0.019192) (0.268800,0.022858) (0.291200,0.026849) (0.313600,0.031167) (0.336000,0.035814) (0.358400,0.040791) (0.380800,0.046101) (0.403200,0.051746) (0.425600,0.057728) (0.448000,0.064050) (0.470400,0.070714) (0.492800,0.077725) (0.515200,0.085083) (0.537600,0.092794) (0.560000,0.100860) (0.582400,0.109285) (0.604800,0.118072) (0.627200,0.127227) (0.649600,0.136753) (0.672000,0.146654) (0.694400,0.156935) (0.716800,0.167602) (0.739200,0.178659) (0.761600,0.190113) (0.784000,0.201968) (0.806400,0.214231) (0.828800,0.226908) (0.851200,0.240007) (0.873600,0.253533) (0.896000,0.267495) (0.918400,0.281900) (0.940800,0.296757) (0.963200,0.312073) (0.985600,0.327859) (1.008000,0.344123) (1.030400,0.360876) (1.052800,0.378129) (1.075200,0.395892) (1.097600,0.414177) (1.120000,0.432996) (1.142400,0.452363) (1.164800,0.472292) (1.187200,0.492798) (1.209600,0.513895) (1.232000,0.535600) (1.254400,0.557931) (1.276800,0.580906) (1.299200,0.604545) (1.321600,0.628869) (1.344000,0.653901) (1.366400,0.679664) (1.388800,0.706183) (1.411200,0.733487) (1.433600,0.761604) (1.456000,0.790567) (1.478400,0.820408) (1.500800,0.851166) (1.523200,0.882879) (1.545600,0.915590) (1.568000,0.949346) (1.590400,0.984198) (1.612800,1.020202) (1.635200,1.057418) (1.657600,1.095913) (1.680000,1.135762) (1.702400,1.177046) (1.724800,1.219857) (1.747200,1.264295) (1.769600,1.310477) (1.792000,1.358529) (1.814400,1.408600) (1.836800,1.460857) (1.859200,1.515494) (1.881600,1.572733) (1.904000,1.632839) (1.926400,1.696122) (1.948800,1.762954) (1.971200,1.833789) (1.993600,1.909182) (2.016000,1.989833) (2.038400,2.076638) (2.060800,2.170777) (2.083200,2.273852) (2.105600,2.388127) (2.128000,2.516976) (2.150400,2.665799) (2.172800,2.844175) (2.195200,3.072154) (2.217600,3.407520) (2.224907,3.572754) (2.230846,3.759636) (2.234448,3.925113) (2.236632,4.072364) (2.237957,4.203981) (2.238761,4.322092) (2.239249,4.428455) (2.239544,4.524534) (2.239724,4.611560) (2.239832,4.690575) (2.239898,4.762469) (2.239938,4.828007) (2.239963,4.887852) (2.239977,4.942581) (2.239986,4.992700) (2.239992,5.038654) (2.239995,5.080836) (2.239997,5.119595) (2.239998,5.155243) (2.239999,5.188058) (2.239999,5.218287) (2.240000,5.246157) (2.240000,5.271868) (2.240000,5.295603) (2.240000,5.317526) (2.240000,5.337787) (2.240000,5.356522) (2.240000,5.373854) (2.240000,5.389896) (2.240000,5.404749) (2.240000,5.418508) (2.240000,5.431258) (2.240000,5.443077) (2.240000,5.454037) (2.240000,5.464204) (2.240000,5.473638) (2.240000,5.482395) (2.240000,5.490525) (2.240000,5.498075) (2.240000,5.505089) (2.240000,5.511606) (2.240000,5.517663) (2.240000,5.523294) (2.240000,5.528529) (2.240000,5.533398) (2.240000,5.537927) (2.240000,5.542140) (2.240000,5.546061) (2.240000,5.549710) (2.240000,5.553104) (2.240000,5.556267) (2.240000,5.600000) (5.600000,5.600000)};
\draw[accent,fill=white,line width=.5pt] (0.56000,0.18170) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (0.87500,0.13176) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (1.26000,0.05241) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (1.71500,0.23661) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (2.24000,0.68575) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (2.83500,1.50714) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (3.50000,2.70977) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (4.23500,4.09961) circle[radius=1.25pt];
\draw[accent,fill=white,line width=.5pt] (5.04000,5.45407) circle[radius=1.25pt];
\fill[ink] (0.47629,0.15762) circle[radius=1.25pt];
\fill[ink] (0.68586,0.03539) circle[radius=1.25pt];
\fill[ink] (0.93353,0.02038) circle[radius=1.25pt];
\fill[ink] (1.21930,0.06922) circle[radius=1.25pt];
\fill[ink] (1.54318,0.21224) circle[radius=1.25pt];
\fill[ink] (1.90516,0.46740) circle[radius=1.25pt];
\fill[ink] (2.30524,0.87521) circle[radius=1.25pt];
\fill[ink] (2.74343,1.48958) circle[radius=1.25pt];
\fill[ink] (3.21972,2.25697) circle[radius=1.25pt];
\fill[ink] (3.73411,3.25286) circle[radius=1.25pt];
\fill[ink] (4.28661,4.34555) circle[radius=1.25pt];
\fill[ink] (4.87721,5.02231) circle[radius=1.25pt];
\fill[ink] (5.50591,5.47647) circle[radius=1.25pt];
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}\centering
\small (b) Diagram edge\par\smallskip
\begin{tikzpicture}[font=\footnotesize,scale=.91]
\draw[line width=.45pt] (0,0) rectangle (5.6,5.6);
\foreach \t/\x in {0/0,0.5/1.12,1/2.24,1.5/3.36,2/4.48,2.5/5.6}{\draw (\x,0)--++(0,-.075) node[below=1pt] {$\t$};}
\foreach \y/\v in {0/1,1.866667/2,3.733333/3,5.6/4}{\draw (0,\y)--++(-.075,0) node[left=1pt] {$\v$};}
\node[below=16pt] at (2.8,0) {$t=hk/n^{3/2}$};
\node[rotate=90] at (-.84,2.8) {$\mu_1/\sqrt n$};
\draw[black!35,densely dashed,line width=.35pt] (2.24,0)--(2.24,5.6);
\draw[line width=.8pt] (0,1.866667)--(2.24,1.866667);
\draw[line width=.8pt,domain=1:2.5,samples=180] plot ({2.24*\x},{1.8666667*(\x+1/\x-1)});
\draw[black!55,dash pattern=on 2pt off 2pt,line width=.6pt] (2.24,1.866667)--(5.6,1.866667);
\node[anchor=south west] at (.15,1.92) {$2$};
\node[anchor=south west] at (3.6,2.9) {$t+t^{-1}$};
\node[anchor=north west,text=black!70] at (2.38,1.81) {$2$};
\end{tikzpicture}
\end{minipage}
\caption{The two-factor case: two transitions at the critical product $t=1$. (a) The solid curve is the total-variation limit of Theorem~\ref{thm:transition}. Open and filled circles are exact values at $n=16$ and $24$, respectively, for $\lambda=\nu=(h,\alpha)$ with a self-conjugate core of maximal dimension and side at most $h$ (lexicographic tie-break). The small-rank data remain far from the limiting curve. (b) The deterministic first-row limit in Corollary~\ref{cor:edge}, with the constant first-column limit shown dashed beyond the threshold. The second panel contains no simulated observations.}\label{fig:edge}
\end{figure}

\FloatBarrier
\section{Exact sampling and tableau correspondences}\label{sec:decode}

This section answers the last question of Section~\ref{sec:further}: can the witnesses for all outputs be assembled into one correspondence of tableaux? For a fixed output shape the witnesses index its multiplicity; a correspondence must also locate the output shape among all possible constituents. We use the determinants of Section~3 to compute truncated sums over families of shapes. The error bounds first give an exact sampler, and then an ordered matching of input tableaux with output tableaux carrying witnesses. Applying the same matching to neighboring shapes gives the branching-compatible correspondence.
\uses{Theorem~\ref{thm:transfer}, the aggregate sums of Section~\ref{sec:energies}, and the domains of Sections~\ref{sec:costs}--\ref{sec:spectral}.}

\paragraph{Summing main terms over output populations.}
For a cylinder $\mathcal C$ of required and forbidden beta-set sites and a target condition $G$, write
\begin{equation}\label{eventhead}
 F_{\mathcal C,G}(X)=\sum_{\nu\in\mathcal C\cap G}f^\nu s_\nu(X).
\end{equation}
Theorem~\ref{thm:aggregate} and Corollary~\ref{cor:aggregatehead} evaluate the truncated dimension-weighted sums over these cylinders in $n^{O(1)}\exp(O(\sqrt{k+1}))$ bit time at cutoff $k$. Use the exterior-area condition for ordinary tensor products and the exterior and two content conditions of \eqref{U} for block products, taking $N$ in place of $n$. We can therefore query the weight of an entire interval in the output order by successive occupancy-prefix queries, without listing its members. This is the computational operation needed for reversible allocation.

\paragraph{A common refinement bound.} The sampling and matching algorithms below have a sequence of stages $d$ with cost at most $n^{O(1)}e^{O(\sqrt{d+1}\log(d+2))}$, reached with probability $O(\omega^d)$, $\omega<1$. Their mean cost is polynomial, since the product of these two bounds is summable. If the stages stop at $n$, an additional exceptional fraction $\delta_n$ can be treated by exact enumeration at cost $e^{O(\sqrt n\log(n+2))}$ whenever $\delta_n$ times this cost is polynomially bounded. We use this argument for both probability comparisons and ordered exposure of witnesses.

\subsection{A spectral envelope for all outputs}\label{sec:sampling}
For two tensor factors in $\calA_{n,3}(a)$, the bound on spectral coefficients stated after Lemma~\ref{lem:budget} bounds $|b_\gamma|$ by $(Cn^{-1/12})^s$, and by $(Cn^{-1/6})^s$ for $s\le l$. Thus orthogonality gives
\[
 \norm{P_{\lambda,\mu}/\pi_n-1}_2^2=\sum_{\gamma\ne\varnothing}b_\gamma^2=O(n^{-2/3}).
\]
Indeed the first nonzero support is $s=2$, and the tail $s>l$ is exponentially smaller. In particular $\norm{P_{\lambda,\mu}-\pi_n}_{\rm TV}=O(n^{-1/3})$ and the squared density norm is bounded. By Lemma~\ref{lem:tails} and Cauchy--Schwarz, the complement of the content-free exterior-area condition has output mass $\exp(-\Omega(n^{2/3}\log n))$.

For block products use the expansion (\ref{plethterm}) without pooling and replace $r_\nu(\gamma)$ by $X_{\gamma,n}(\nu)\allowbreak\sqrt{z_\gamma/(n)_s}$. With $z_\gamma\le s^k$, (\ref{factorialcost}) and (\ref{block-size-cost}) at $\theta=1/2$, the absolute spectral coefficient contributed by a pattern is bounded by $C^sD_{1/2}\le C^ss^{-s/12}$. Summing the $\exp(O(\sqrt s))$ patterns gives $|b_\gamma|\le C'^ss^{-s/12}$ and hence bounded squared density norm, uniformly in all outer labels. The dimension is $n!\prod_i f^{\alpha_i}c_i^{m_i}/m_i!$. Cauchy--Schwarz and the Plancherel estimate for (\ref{U}) give exceptional output mass $\exp(-\Omega(n^{2/3-\eps}\log n))$. These exceptional masses pay for exact enumeration outside the respective counting domains: for fixed admissible inputs, polynomial-time approximation at the certified precision on the domain and exact evaluation outside it give polynomial expected approximation time under the output law (also under target Plancherel measure).
\label{blockenergy}

\begin{theorem}[Exact sampling from character energies]\label{thm:spectral-sampler}
Let $V$ have known dimension and spectral coefficients $b_V(\gamma)$ in the basis of Section~6. Suppose rational numbers $M_s\ge0$ bound $|b_V(\gamma)|$ on support $s$, are computable in polynomial bit time, and satisfy $M_s\le C\omega^s$ for some $\omega<1$. Suppose the unpooled main term through support $d$ can be evaluated in $n^{O(1)}\exp(O(\sqrt{d+1}))$ bit time, including exact evaluation at $d=n$. Then the entire law $P_V$ admits an exact polynomial-expected-time sampler. In particular this applies to the tensor pairs and fixed-inner-degree block products just considered, without an output shape condition. It also applies to the one-coordinate geometric spectral regimes of Section~6 whenever the same coefficient envelope holds. For products covered by the relative evaluation theorem (Theorem~\ref{thm:geometricproof}), the same procedure samples conditionally on any nonempty occupancy cylinder in polynomial expected time, uniformly in the conditioning probability and with $r$ part of the input.
\end{theorem}
\begin{proof}
Write $P=P_V$, let $P_d$ be its support-$d$ truncation, and put $q_s=p_{\ge2}(s)$. From $2|x|\le1+x^2$ and $\pi_n(\nu)\sum_{|\gamma|=s}X_{\gamma,n}(\nu)^2=\mathcal E_\nu(s)$ we obtain the positive error measure
\begin{equation}\label{proposal-envelope}
 |P(\mathcal C)-P_d(\mathcal C)|\le R_d(\mathcal C)=\tfrac12\sum_{s>d}M_s\bigl(q_s\pi_n(\mathcal C)+\sum_{\nu\in\mathcal C}\mathcal E_\nu(s)\bigr).
\end{equation}
It is exactly computable on cylinders by Theorem~\ref{thm:aggregate}, and orthogonality gives $R_d(\calP_n)=\sum_{s>d}M_sq_s=O(\omega_1^d)$ for some $\omega_1<1$.

For $0\le a\le b$, $b>0$, a choice with probability $a/b$ compares $a-Ub$ with zero for uniform $U\in[0,1]$. With errors at most $R$ in $a,b$ and $d$ bits of $U$, the decision is unresolved only if $|a-Ub|\le C(R+2^{-d}b)$, of probability at most $\min(1,C(R/b+2^{-d}))$. At exact evaluation refine only the bits of $U$.

There are three applications of this comparison.
\begin{enumerate}
\item For the abstract assertion, propose $\nu$ from $Q=\pi_n+R_0$ normalized by $Z=Q(\calP_n)=1+O(1)$, using occupancy-prefix sums. Accept with $a=P(\nu)$, $b=Q(\nu)$, $R=R_d(\{\nu\})$. Averaging against $Q/Z$ gives unresolved probability $O(R_d(\calP_n)+2^{-d})$, and the acceptance probability is $1/Z$.
\item When Corollary~\ref{cor:aggregatehead} supplies $P_d$ on cylinders, expose the occupancy bits directly, with $a=P(\mathcal C_0)$, $b=P(\mathcal C)$ and $R=R_d(\mathcal C)$ in a reached cylinder $\mathcal C$. Skip empty children by the site-count and extremal site-sum tests or determinant count. At each depth the reached cylinders partition the probability space, so averaging gives the same unresolved probability. This argument needs no lower bound on individual prefix masses.
\item For Theorem~\ref{thm:geometricproof}, nonnegativity transfers the individual relative main term error $\epsilon$ to $M(\mathcal C)=\sum_{\nu\in\mathcal C}f^\nu m_\nu$, computed by the aggregate target character. Start at any nonempty cylinder (all have positive mass). Use $a=M(\mathcal C_0)$, $b=M(\mathcal C)$ and $R=\epsilon b$, bounded computably by $\epsilon M_d(\mathcal C)/(1-\epsilon)$. Taking $\epsilon=2^{-d-2}$ gives unresolved probability $O(2^{-d})$ in each cylinder, independent of its mass.
\end{enumerate}
The ordinary, block ($M_s=C_0^ss^{-\lfloor s/12\rfloor}$) and one-coordinate envelopes of \eqref{onebasis} satisfy the hypotheses of the first two applications. At logarithmic-squared support \eqref{proposal-envelope} certifies absolute cumulative error $e^{-\Omega(\log^2 n)}$, or $e^{-\Omega(\log^2 n\log\log n)}$ for block products, uniformly in the outer labels. Apply the common refinement bound to all three procedures, with cost $n^{O(1)}e^{O(\sqrt{d+1})}$ (or $(nr)^{O(1)}$ times the exponential in the third case, by Theorem~\ref{thm:geometricproof}). Full support gives exact main terms, and the $O(n)$ decisions prove the asserted expected time and exactness, also for conditional sampling.
\end{proof}

\subsection{Output concentration and aggregate rank allocation}
There is also a direct tail estimate in terms of the sides of the two input diagrams.
\begin{lemma}[Prefix row projection and fixed-pair tails]\label{output}
Let $V$ be any representation of $S_n$, and first sample its shape under $P_V$, then a uniform tableau of that shape. For the rank-$k$ prefix $\zeta$, $h\le k\le n$,
\begin{equation}\label{prefix-row}
 \Prob(\zeta_1\ge h)\le\binom kh\frac1{h!}\sum_{\sigma\in S_h} r_V(\sigma).
\end{equation}
If $|r_V(\sigma)|\le x^{h-\ell(\sigma)}$ on $S_h$, the right side is at most $[e^2 k(1+hx)/h^2]^h$. For $V=S^\lambda\otimes S^\mu$ and $m=\min(L_\lambda,L_\mu)$, one also has
\[
 P_{\lambda,\mu}(L_\nu\ge h)\le2m^{2h}/(h!)^2.
\]
\end{lemma}
\begin{proof}
For a terminal tableau of shape $\nu$, record the entries of the first $h$ row boxes (all in $[k]$ on the event) and the remaining standardized tableau. This injection gives the conditional bound $\binom kh f^{\nu/(h)}/f^\nu$. Averaging, the branching projection onto the trivial representation of $S_h$ gives (\ref{prefix-row}). The insertion formula $\sum_{\sigma\in S_h}x^{h-\ell(\sigma)}=\prod_{j<h}(1+jx)$ gives the next assertion. For the tensor product, expand that projection by orthogonality as $\sum_{\tau\vdash h} f^{\lambda/\tau} f^{\mu/\tau}/(f^\lambda f^\mu)$. Assume $m=L_\lambda$. The square-enclosure inequality of Chan--Pak used in Lemma~\ref{river} with inner shape empty gives $f^{\lambda/\tau}/f^\lambda\le m^{2h}f^\tau/(h!(n)_h)$. Branching in $\mu$ and $k=n$ prove the row bound. All the bounds have a column counterpart by conjugation (or twisting $V$ by sign).
\end{proof}
For example, if $L_\lambda,L_\mu\le D\sqrt n$, the product window counts every output with $L_\nu\le c_0n^{2/3}/D^2$. The missed uniform fraction is $\exp(-\Omega_D(n^{1/6}))$ by Lemma~\ref{lem:tails}, and the missed dimension mass is $\exp(-\Omega_D(n^{2/3}\log n))$ by the preceding bound.

\subsection{A common reversible allocation}
The exact sampler uses a random comparison with a certified density. For a deterministic bijection we instead order finite populations by successively exposed intervals. This will serve both the global allocation of outputs and the local switch between adjacent ranks of Young's lattice.

\begin{lemma}[Staged interval matching]\label{lem:staged}\label{lem:synch}
Let two finite populations of equal size be partitioned into ordered cells of size $m_x$. At each stage expose an increasing initial interval of length $A_d(x)$ in each cell, from zero to the whole cell. Match equal ranks in the order (stage of first exposure, cell, internal ordinal). This is an exact reversible matching, computable through stage $d$ by prefix sums of $A_i$, $i\le d$, and internal cell ranks.

Suppose each eligible cell has $m_x\ge 4\cdot2^n$ and rational estimates $a_d(x)$ with $|a_d(x)-m_x|\le2^{-d-3}m_x$ for $1\le d<n$. Put $a_d(x)=0$ on the other cells. An exposure schedule, with $A_0=0$ and $A_n=m_x$, is
\begin{equation}\label{dyadicallocation}
 A_d(x)=\left\lfloor(1-2^{-d})\sum_{y\le x}a_d(y)\right\rfloor-\left\lfloor(1-2^{-d})\sum_{y<x}a_d(y)\right\rfloor.
\end{equation}
Its unexposed fraction in an eligible cell is at most $(9/8)2^{-d}+1/m_x$. If the two sides have equal main term totals and each permanent interval has length at least $(1-\epsilon)m_x$, the first exposed stage may be taken at $d_0$ with $2^{-d_0}\ge2\epsilon$ and $2^{-d_0}m_x\ge4$: the two totals agree and only permanent witnesses (those ranked in the permanent intervals of Lemma~\ref{lem:reserve}) are matched. For an initial synchronized match alone, rational estimates are unnecessary. On each side let $S=\sum_x L_x$ be the total permanent length, and let $T$ be the smaller of the two totals. If $T>0$, replace $(1-2^{-d})a_d(y)$ in \eqref{dyadicallocation} by $TL_y/S$; if $T=0$, expose nothing. This matches exactly $T$ permanent witnesses on each side. When all $L_x\ge(1-\epsilon)m_x$, it matches at least $(1-2\epsilon)m_x-1$ in each cell.

If the costs through stage $d$ are $n^{O(1)}e^{O(\sqrt{d+1}\log(d+2))}$, and the fraction of ineligible objects times the full enumeration cost $e^{O(\sqrt n\log(n+2))}$ is polynomially bounded, the matching has polynomial mean bit time in both directions.
\end{lemma}
\begin{proof}
Rank an object by the total previously exposed, the cumulative new lengths in its stage, and its ordinal in its new interval. These same prefix sums give the inverse by search. Since $|a_d(x)-m_x|\le2^{-d-3}m_x$, the unrounded increment from stage $d$ to stage $d+1$ in (\ref{dyadicallocation}) is at least
\[
 \bigl[(1-2^{-d-1})(1-2^{-d-4})-(1-2^{-d})(1+2^{-d-3})\bigr]m_x\ge\tfrac5{16}2^{-d}m_x\ge\tfrac52
\]
(also at the first and last stages), using $m_x\ge4\cdot2^n$ and $d\le n-1$. Rounding changes each increment by less than two, so every increment is positive. Hence the intervals are nested, with the asserted remaining fractions. At a synchronized stage prefix rounding telescopes to the same total on both sides, and $A_d(x)\le(1-(7/8)2^{-d})m_x+1\le L_x$ under the stated conditions. For the prefix-only match, cumulative rounding gives lengths between $0$ and $L_x$ summing to $T$. If the common full population is $M$, then $T\ge(1-\epsilon)M$ and $S\le M$, giving $A(x)\ge (T/S)L_x-1\ge(1-\epsilon)^2m_x-1$. This stage can be extended by any nested exposures without disturbing earlier partners. The ranks with both partners exposed form the interval of length equal to the smaller exposure total. The common refinement bound proves the mean claim, including the exact fallback.
\end{proof}

In both applications order each witness cell by the permanent prefix, accepted rounded blocks in increasing unpooled weight, then carry blocks. Theorem~\ref{thm:transfer} and Proposition~\ref{prop:compiler} give, after weight $u\ge d_*$,
\begin{equation}\label{exposure}
 \frac{\text{unexposed witnesses}}{m_x}\le C\omega^u+\frac{e^{O(\sqrt n\log(n+2))}}{m_x}.
\end{equation}
The right side bounds the remaining capacities divided by $m_x$. Enumerate actual labels and scan their accepted lengths to convert ordinals to witnesses and back, with the same mean bound by the common refinement estimate. Ineligible cells use the exact multiplicity interval. In either application the permanent ranks are accessed directly. For matching permanent witnesses through stage $d_0=\lceil c'\log^2 n\rceil$, only unpolarized main terms and their cumulative sums are needed; their cost $n^{O(1)}e^{O(\sqrt{d_0+1})}$ is polynomial by Proposition~\ref{prop:compiler}(1) and Corollary~\ref{cor:aggregatehead}.

\paragraph{Global allocation.}
\begin{theorem}[Constructive decomposition]\label{thm:decode}
Let $\lambda,\mu\in\calA_{n,3}(a)$ for sufficiently small fixed $a$, with $n$ sufficiently large. For outputs satisfying the exterior-area condition in Theorem~\ref{thm:geometry}, take $\mathcal W_\nu$ to be the witness set of Theorem~\ref{thm:transfer}; for other outputs use $[0,g(\lambda,\mu,\nu))$. There is a uniform deterministic bijection
\[
 \calT_\lambda\times\calT_\mu\longleftrightarrow\bigsqcup_{\nu\vdash n}\calT_\nu\times\calW_\nu
\]
with polynomial mean bit time in both directions for the respective uniform laws. On a decidable fraction $1-e^{-\Omega(\log^2 n)}$ of the source, and of the witnesses for each fixed eligible output tableau, both directions take worst-case polynomial bit time. For fixed-inner-degree block products with arbitrary outer labels, the corresponding ranked dimension interval admits the same reversible allocation, with witnesses from Theorem~\ref{thm:pleth} on $\calU_N$ and $N$ replacing $n$. In particular it gives an exact polynomial-expected-time sampler of the full plethystic law.
\end{theorem}
\begin{proof}
Take the fully exposed source interval of known dimension $B$ and output cells of sizes $f^\nu m_\nu$, where $m_\nu$ is the relevant multiplicity. On the condition $G$ of the theorem, Section~5 gives $m_\nu\ge e^{c n\log n}$ and relative main term error $C\omega^k$. Take $a_d(\nu)=f^\nu H_{\min(n,\lceil C_0(d+1)\rceil)}(\nu)$ for sufficiently large $C_0$, and zero off $G$. The aggregate queries (\ref{eventhead}) compute the prefix sums of (\ref{dyadicallocation}); the spectral envelope bounds the ineligible mass by $e^{-\Omega(n^{2/3-\eps}\log n)}$ ($\eps=0$ for ordinary tensors). Apply Lemma~\ref{lem:staged}. The quotient and remainder of an internal ordinal by $f^\nu$ give the witness ordinal and tableau rank; (\ref{exposure}) converts the former to an actual witness. The source ranks are product tableau ranks, or the dimension interval for block products. Full enumeration costs $e^{O(\sqrt n\log(n+2))}$ and the exceptional mass pays for it.

Through stage $d_0$ and on permanent witnesses use the common polynomial bound above. The lost fraction per eligible tableau is $O(2^{-d_0}+1/m_\nu)$ plus the permanent-prefix error from \eqref{exposure}. Uniform source ranks give exact sampling. For the square summands the same matching uses the main terms, trace errors and exceptional-mass bounds of Theorem~\ref{splittheorem}, with unordered tableau-pair ranks as source.
\end{proof}

In the block case even the ambient set of the witnesses fits in $\calT_\nu$: $M_0/f^\nu=\prod f^{\alpha_i}c_i^{m_i}/m_i!\le e^{-\Omega(N\log N)}$, while \eqref{pureblock} and \eqref{plethhead} change $M_0$ by at most $e^{O(N^{1/3})}$. This is the single-tableau realization of Lemma~\ref{host}, distinct from the dimension allocation.

\subsection{Branching-compatible witness growth}
We now build the correspondence \eqref{eq:bijection} one box at a time, in the spirit of growth diagrams: at each step one box is added to each input tableau and at most one to the output. Each step is an application of Lemma~\ref{lem:staged} whose cells are neighboring triples of shapes. For $\lambda,\mu\vdash k$ and $\tau\vdash k-1$, the main term $H_d$ retaining all two- and three-cycles and long support at most $d$ satisfies
\begin{equation}\label{branchconserve}
 \sum_{\alpha\nearrow\lambda,\,\beta\nearrow\mu}H_d(\alpha,\beta,\tau)
 =\sum_{\tau\nearrow\nu}H_d(\lambda,\mu,\nu).
\end{equation}
Restriction gives the predecessor character sums at $\rho\cup1$, while induction gives the factor $m_1(\rho)+1$ canceled by $z_{\rho\cup1}/z_\rho$. Adjoining a fixed point preserves the cutoff. The same identity on ribbon chains is $[p_1^\perp,p_j]=\one_{j=1}I$, counting the singleton ribbons. At full support it gives equality of the two total cell sizes.

Equal main terms give synchronization in Lemma~\ref{lem:staged}; its prefix-only variant also gives an initial match without rational approximations.

\begin{theorem}[Witness-preserving tableau growth]\label{thm:growth}
For terminal shapes $\lambda,\mu\vdash n$, fix at every rank the same deterministic geometric capacity test, with its positive witness population on success and the exact multiplicity interval otherwise. There is an exact reversible correspondence as in Theorem~\ref{thm:decode} that appends one box to the output tableau at each step while updating the witness. For fixed $C>0$ and $1/2<b<7/12$, if $L_\lambda,L_\mu\le Cn^b$, both directions have polynomial mean bit complexity. At a switch whose neighboring triples lie uniformly in the product window with a fixed margin, the synchronized stage at the logarithmic-squared cutoff matches a fraction $1-e^{-\Omega(\log^2 k)}$ in each cell, in worst-case polynomial bit time at rank $k$.
\end{theorem}
\begin{proof}
At rank $k$ fix the current input shapes and previous output $\tau$. The incoming cells are pairs of removed corners, the outgoing cells additions to $\tau$. Both totals agree by (\ref{branchconserve}). On a switch with every cell in the fixed-margin geometric window, use the schedule (\ref{dyadicallocation}) on both sides with $a_d(x)=H_{\min(k,\lceil C_0(d+1)\rceil)}(x)$, and start at $d_0=\lceil c'\log^2(k+2)\rceil$ for sufficiently small $c'>0$. The common relative estimates and (\ref{exposure}) ensure the permanent lengths satisfy the synchronized-stage hypothesis; the main term totals are equal at every cutoff. There are polynomially many cells and $\log m_x=\Omega(k\log k)$ in each. The common initial-stage and mean-time estimates for Lemma~\ref{lem:staged} apply at rank $k$. Use full exposure at small ranks and outside the certified margin. Starting with the unique empty witness, read the next input corners and match the incoming witness to the outgoing corner and updated witness. Reverse by deleting the last output entry and applying the inverse match. This proves the correspondence by induction, with the single-tableau witness carriers on certified cells.

For the mean bound choose $a>b$ and $c>1/2$ with $2a+c<5/3$. At rank $k$, if both input prefix sides are at most $k^a$ and the previous output side at most $(k-1)^c$, every neighboring triple is in the product window with a polynomial margin. We bound the exceptional switches under the uniform source law. Apply Lemma~\ref{output} to the two input representations and their tensor product for the output. By F\'eray--\'Sniady on permutations of $h$ letters, the input bound uses $x=ACk^{b-1}$ (the event is empty if $h>L_\lambda$), while the output uses $x=A^2\max(Ck^{b-1},h/k)^2$. Here $n^{b-1}\le k^{b-1}$ and $h/n\le h/k$; the same estimates apply to the column projections. At $h=\lceil k^a\rceil$ for inputs and $h=\lceil k^c\rceil$ for outputs this gives, respectively,
\[
 [C_2(k^{1-2a}+k^{b-a})]^h,\qquad
 [C_2(k^{1-2c}+k^{2\max(b,c)-1-c})]^h.
\]
All powers are negative for the chosen parameters. Since $\min(a,c)>1/2$, the exceptional probability $e^{-\Omega(k^{\min(a,c)}\log k)}$ times the full enumeration and scanning cost $e^{O(\sqrt k\log(k+2))}$ is bounded, uniformly in $k$.

Conditional on the current input shapes, their prefix tableaux are uniform since extension counts depend only on the shapes. Exactness at previous ranks identifies these uniformly with prior output tableaux and incoming cells; conditional on the previous output tableau the incoming object is uniform in the switch population. Thus the mean estimate of Lemma~\ref{lem:staged} applies without independence between ranks. The output-prefix tail follows from the exact final correspondence and its dimension law. Summing over $k\le n$ proves the mean bound, also for the inverse because matching preserves the uniform law.
\end{proof}
The global correspondence covers larger input families; the same interval matching now also preserves the branching paths. Figure~\ref{fig:growth-switch} gives a rank-three switch.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=6.7mm,y=6.7mm,font=\small,line width=.5pt]
\newcommand{\switchbox}[4]{\draw[#4] (#1,#2) rectangle ++(1,1);\node at (#1+.5,#2+.5) {$#3$};}
\node at (3.35,2.65) {$(2,1)\times(2,1)$};
\node at (12.1,2.65) {$\nu$};
\foreach \xx in {0,4.8}{
\switchbox{\xx}{1}{1}{black}
\switchbox{\xx+1}{1}{2}{black}
\fill[accentlight] (\xx,0) rectangle ++(1,1);
\switchbox{\xx}{0}{3}{black}
\switchbox{\xx}{-2.1}{1}{black}
\switchbox{\xx}{-3.1}{2}{black}
\fill[accentlight] (\xx+1,-2.1) rectangle ++(1,1);
\switchbox{\xx+1}{-2.1}{3}{black}
}
\node at (3.4,1.1) {$\times$};\node at (3.4,-2.0) {$\times$};
\draw[->] (7.45,1.05)--(10.25,1.05) node[midway,above,font=\footnotesize] {$0$};
\draw[->] (7.45,-2.05)--(10.25,-2.05) node[midway,above,font=\footnotesize] {$1$};
\switchbox{10.6}{1}{1}{black}\switchbox{11.6}{1}{2}{black}
\fill[accentlight] (12.6,1) rectangle ++(1,1);\switchbox{12.6}{1}{3}{black}
\switchbox{10.6}{-2.1}{1}{black}\switchbox{11.6}{-2.1}{2}{black}
\fill[accentlight] (10.6,-3.1) rectangle ++(1,1);\switchbox{10.6}{-3.1}{3}{black}
\end{tikzpicture}
\caption{One local switch in tableau growth at rank $3$, with $\lambda=\mu=(2,1)$ and previous output shape $\tau=(2)$. The two nonempty incoming cells have predecessor shapes $((2),(2))$ and $((1,1),(1,1))$; the outgoing cells have shapes $(3)$ and $(2,1)$. Each has multiplicity one. Ordering the cells as displayed and using full exposure matches ranks $0$ and $1$. The shaded boxes record the new entries; the previous output tableau is unchanged, and the unique witness in each incoming cell is sent to the unique witness in its matched outgoing cell.}\label{fig:growth-switch}
\end{figure}

\section{Final remarks and open problems}\label{sec:scope}
{\small

\subsection{Relation to character-sum methods}\label{sec:lineage}
Bounding a signed character sum by a dominant positive term is the method of Diaconis and Shahshahani's upper bound lemma \cite{DS} and of the character-ratio approach of Larsen and Shalev \cite{LS}. For tensor products of symmetric-group representations it underlies the positivity results of Pak, Panova and Vallejo \cite{PPV}, Sellke \cite{Sellke}, Harman and Ryba \cite{HR} and Slonim \cite{Slonim}. Here the same comparison is made exact: it produces witnesses, not only positivity. The reservation principle \eqref{eq:reservation} is the one step that turns ``the main term dominates'' into ``the main term reserves room for every correction'', and the two-grid refinement is the one step that makes this possible with rational terms.

\subsection{Related work}\label{sec:related}
Several rules for Kronecker coefficients appeared while this paper was being written. Lauda and Panova \cite{LP} count $g(\lambda,\mu,(n-k,k))$ by labelled Gaussian forests, and Pak, Panova and Swanson \cite{PPS} count rectangular cases by marked trees; these are rules on structured families, with named combinatorial objects. Coleman and Pasechnik \cite{CP26} bound the bit complexity in terms of the Durfee ranks of the three labels. Ganz \cite{Ganz} tiles three-way tables by relabelings and gives polynomial witnesses in several boundary regimes, and also shows that explicit highest vectors can require exponentially many tables on square margins, which lie inside the window of Theorem~\ref{thm:geometry}. Our witnesses are counted objects, not vectors, so that lower bound does not apply to them. In another direction, Christandl, Harrow, Panova, Posta and Walter \cite{CHPPW} place a broad class of multiplicities, including all plethysm coefficients, in $\#\mathrm{BQP}$ and in $\mathrm{GapP}$, with polynomial-time classical algorithms when certain parameters are fixed; Theorem~\ref{thm:main}(iii) gives classical $\sharpP$ witnesses for fixed inner degree on a density-one family of targets. Saxl's conjecture itself is now proved \cite{SlonimSaxl}; the refined splitting question of Bessenrodt and Bowman \cite{BB}, which Theorem~\ref{splittheorem} answers on a density-one family, remains open in general.

\subsection{Effectiveness}\label{sec:effective}
The constants $c,c_0$ of Theorem~\ref{thm:geometry}, Roichman's constants in Section~\ref{sec:rowsums}, and the thresholds ``for all sufficiently large $n$'' are not made explicit. This does not affect membership in $\sharpP$: finitely many ranks are evaluated directly. For Kronecker coefficients and plethysm there is a cleaner statement. The finite test \eqref{finitecount} is fully explicit, so the verifier is explicit on the domain where that test passes, and the analysis only shows that this domain has density tending to one. The asymptotic regime can also set in late. At $N=24$, about $65\%$ of the shapes $\nu$ with $L_\nu\le9$ and $\ell(\nu)\le8$ have $[s_\nu]h_8[h_3]=0$, while for inner shape $(2,1)$ the prediction of Table~\ref{tab:cubic} is already within $2\%$ of the exact coefficient in the median.

\subsection{Vanishing}
The product window proves positivity up to side product of order $n^{5/3}$, and the Plancherel slices give positive coefficients beyond that window. To compare these sufficient conditions with the vanishing locus we ask three questions: how small can the side product of a zero be, where do zeros occur for typical tensor factors, and how many positive triples must an efficient counting rule omit?

\subsection{The geometric frontier of positivity}\label{sec:frontier}
Theorem~\ref{thm:geometry} gives a uniform positive region determined by the product of the three longest sides, up to order $n^{5/3}$. We conjecture that the natural exponent is $2$.
\begin{conjecture}[Geometric vanishing threshold]\label{geomzero}
There is an absolute $c>0$ such that
\[
 g(\lambda,\mu,\nu)=0\quad\Longrightarrow\quad L_\lambda L_\mu L_\nu\ge cn^2.
\]
\end{conjecture}
The hook bound $f^\lambda f^\mu f^\nu/n!\ge (n!)^2/(L_\lambda L_\mu L_\nu)^n$ singles out the exponent $2$, although it does not control signed cancellation. The exponent cannot be increased: the rank inequality $\ell(\nu)\le\ell(\lambda)\ell(\mu)$ for nonzero coefficients gives zeros at $n=m^3$ with $\lambda=\mu=((m^2)^m)$ and $\nu=(m^{m^2-1},m-1,1)$, for which the side product is $(1+o(1))n^2$.

In fact the best constant in Conjecture~\ref{geomzero} is at most $1/2$. For integers $a<c$ with $ac$ even write
\[
 F(a,c)=g((c^a),((ac/2)^2),(a^c)).
\]
Rectangular complementation \cite{BOR} in dimensions $a,2,2a$ gives $F(a,c)=F(a,2a-c)$ when $a<c<2a$: complement the three labels in rectangles of widths $2a,a^2,a$, respectively. By symmetry this becomes $F(a,a+d)=F(a-d,a)$, where $d=c-a$. The terminal case $a<d$ vanishes by the rank inequality, and $a=d$ has multiplicity one by the determinant representation of $\mathrm{GL}_{2a}$. Hence $F(a,c)=\one_{d\mid a}$. Taking $a=3r+1$, $c=a+3$ yields vanishing triples with side product divided by $(ac)^2$ tending to $1/2$. A constructive strengthening would count every coefficient below $n^{2-\eps}$ in the side-product condition, for fixed $\eps>0$ and large rank. In particular, the conjecture alone would guarantee positivity for all triples with sides at most $n^{2/3-\eps}$, independently of typicality.

\subsection{The boundary of a typical tensor product}
Theorem~\ref{thm:slices} covers every output a fixed linear distance from the two extreme labels for Plancherel-typical inputs. For uniform inputs we ask whether the missing constituents can be localized by the actual overlap of the input diagrams. Set
\[
 D=n-|\lambda\cap\mu|,\qquad D'=n-|\lambda\cap\mu'|,\qquad \Delta=\max(D,D').
\]
Dvir's theorem \cite{Dvir} forbids all outputs with $\nu_1>n-D$ or $\nu'_1>n-D'$. If $0<\Delta<n/2$, the maximal defect $n-L_\nu$ of these outputs is exactly $\Delta-1$, and their number is $\sum_{j<D}p(j)+\sum_{j<D'}p(j)$, with empty sums interpreted as zero.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.94mm,y=-.94mm,font=\small]
\fill[ink!38] (0,0) rectangle (68,1);
\fill[ink!38] (69,0) rectangle (77,1);
\fill[ink!38] (0,1) rectangle (60,2);
\fill[ink!38] (61,1) rectangle (77,2);
\fill[ink!38] (0,2) rectangle (51,3);
\fill[ink!38] (52,2) rectangle (53,3);
\fill[ink!38] (55,2) rectangle (62,3);
\fill[ink!38] (63,2) rectangle (64,3);
\fill[ink!38] (72,2) rectangle (74,3);
\fill[ink!38] (76,2) rectangle (77,3);
\fill[ink!38] (0,3) rectangle (40,4);
\fill[ink!38] (41,3) rectangle (42,4);
\fill[ink!38] (44,3) rectangle (57,4);
\fill[ink!38] (66,3) rectangle (73,4);
\fill[ink!38] (75,3) rectangle (77,4);
\fill[ink!38] (0,4) rectangle (33,5);
\fill[ink!38] (37,4) rectangle (43,5);
\fill[accent] (45,4) rectangle (46,5);
\fill[ink!38] (47,4) rectangle (48,5);
\fill[ink!38] (56,4) rectangle (60,5);
\fill[ink!38] (72,4) rectangle (73,5);
\fill[ink!38] (0,5) rectangle (33,6);
\fill[accent] (33,5) rectangle (34,6);
\fill[ink!38] (37,5) rectangle (43,6);
\fill[ink!38] (47,5) rectangle (48,6);
\fill[ink!38] (56,5) rectangle (60,6);
\fill[ink!38] (72,5) rectangle (73,6);
\fill[ink!38] (0,6) rectangle (25,7);
\fill[accent] (28,6) rectangle (29,7);
\fill[ink!38] (29,6) rectangle (39,7);
\fill[ink!38] (47,6) rectangle (48,7);
\fill[ink!38] (52,6) rectangle (57,7);
\fill[ink!38] (69,6) rectangle (72,7);
\fill[ink!38] (76,6) rectangle (77,7);
\fill[ink!38] (0,7) rectangle (25,8);
\fill[ink!38] (29,7) rectangle (39,8);
\fill[ink!38] (47,7) rectangle (48,8);
\fill[accent] (50,7) rectangle (51,8);
\fill[ink!38] (52,7) rectangle (57,8);
\fill[ink!38] (69,7) rectangle (72,8);
\fill[ink!38] (76,7) rectangle (77,8);
\fill[ink!38] (0,8) rectangle (20,9);
\fill[accent] (23,8) rectangle (24,9);
\fill[ink!38] (24,8) rectangle (26,9);
\fill[accent] (26,8) rectangle (28,9);
\fill[accent] (29,8) rectangle (30,9);
\fill[ink!38] (30,8) rectangle (32,9);
\fill[ink!38] (38,8) rectangle (40,9);
\fill[ink!38] (0,9) rectangle (20,10);
\fill[ink!38] (24,9) rectangle (26,10);
\fill[ink!38] (30,9) rectangle (32,10);
\fill[ink!38] (38,9) rectangle (40,10);
\fill[ink!38] (0,10) rectangle (20,11);
\fill[accent] (20,10) rectangle (22,11);
\fill[accent] (23,10) rectangle (24,11);
\fill[ink!38] (24,10) rectangle (26,11);
\fill[accent] (26,10) rectangle (27,11);
\fill[ink!38] (30,10) rectangle (32,11);
\fill[ink!38] (38,10) rectangle (40,11);
\fill[ink!38] (0,11) rectangle (14,12);
\fill[accent] (14,11) rectangle (15,12);
\fill[accent] (16,11) rectangle (18,12);
\fill[ink!38] (18,11) rectangle (24,12);
\fill[ink!38] (30,11) rectangle (32,12);
\fill[accent] (35,11) rectangle (36,12);
\fill[ink!38] (36,11) rectangle (38,12);
\fill[ink!38] (55,11) rectangle (57,12);
\fill[ink!38] (0,12) rectangle (14,13);
\fill[ink!38] (18,12) rectangle (24,13);
\fill[ink!38] (30,12) rectangle (32,13);
\fill[ink!38] (36,12) rectangle (38,13);
\fill[ink!38] (55,12) rectangle (57,13);
\fill[ink!38] (0,13) rectangle (14,14);
\fill[accent] (14,13) rectangle (15,14);
\fill[ink!38] (18,13) rectangle (24,14);
\fill[ink!38] (30,13) rectangle (32,14);
\fill[accent] (32,13) rectangle (33,14);
\fill[accent] (34,13) rectangle (36,14);
\fill[ink!38] (36,13) rectangle (38,14);
\fill[ink!38] (55,13) rectangle (57,14);
\fill[ink!38] (0,14) rectangle (11,15);
\fill[accent] (11,14) rectangle (12,15);
\fill[accent] (13,14) rectangle (14,15);
\fill[ink!38] (14,14) rectangle (19,15);
\fill[ink!38] (24,14) rectangle (25,15);
\fill[accent] (25,14) rectangle (26,15);
\fill[accent] (30,14) rectangle (31,15);
\fill[ink!38] (38,14) rectangle (39,15);
\fill[ink!38] (0,15) rectangle (11,16);
\fill[ink!38] (14,15) rectangle (15,16);
\fill[accent] (15,15) rectangle (16,16);
\fill[accent] (18,15) rectangle (19,16);
\fill[ink!38] (24,15) rectangle (25,16);
\fill[ink!38] (38,15) rectangle (39,16);
\fill[ink!38] (0,16) rectangle (11,17);
\fill[accent] (11,16) rectangle (12,17);
\fill[ink!38] (14,16) rectangle (15,17);
\fill[accent] (18,16) rectangle (19,17);
\fill[ink!38] (24,16) rectangle (25,17);
\fill[ink!38] (38,16) rectangle (39,17);
\fill[ink!38] (0,17) rectangle (11,18);
\fill[accent] (11,17) rectangle (12,18);
\fill[ink!38] (14,17) rectangle (15,18);
\fill[ink!38] (24,17) rectangle (25,18);
\fill[ink!38] (38,17) rectangle (39,18);
\fill[ink!38] (0,18) rectangle (15,19);
\fill[accent] (15,18) rectangle (17,19);
\fill[accent] (18,18) rectangle (20,19);
\fill[ink!38] (24,18) rectangle (25,19);
\fill[ink!38] (38,18) rectangle (39,19);
\fill[ink!38] (0,19) rectangle (14,20);
\fill[accent] (18,19) rectangle (20,20);
\fill[accent] (21,19) rectangle (23,20);
\fill[ink!38] (23,19) rectangle (24,20);
\fill[ink!38] (37,19) rectangle (38,20);
\fill[ink!38] (56,19) rectangle (57,20);
\fill[ink!38] (0,20) rectangle (8,21);
\fill[accent] (10,20) rectangle (11,21);
\fill[ink!38] (11,20) rectangle (14,21);
\fill[ink!38] (23,20) rectangle (24,21);
\fill[ink!38] (37,20) rectangle (38,21);
\fill[ink!38] (56,20) rectangle (57,21);
\fill[ink!38] (0,21) rectangle (8,22);
\fill[accent] (10,21) rectangle (11,22);
\fill[ink!38] (11,21) rectangle (14,22);
\fill[accent] (19,21) rectangle (20,22);
\fill[ink!38] (23,21) rectangle (24,22);
\fill[ink!38] (37,21) rectangle (38,22);
\fill[ink!38] (56,21) rectangle (57,22);
\fill[ink!38] (0,22) rectangle (8,23);
\fill[ink!38] (11,22) rectangle (14,23);
\fill[accent] (19,22) rectangle (20,23);
\fill[accent] (22,22) rectangle (23,23);
\fill[ink!38] (23,22) rectangle (24,23);
\fill[ink!38] (37,22) rectangle (38,23);
\fill[ink!38] (56,22) rectangle (57,23);
\fill[ink!38] (0,23) rectangle (8,24);
\fill[accent] (8,23) rectangle (9,24);
\fill[accent] (10,23) rectangle (11,24);
\fill[ink!38] (11,23) rectangle (14,24);
\fill[ink!38] (19,23) rectangle (24,24);
\fill[accent] (31,23) rectangle (32,24);
\fill[accent] (36,23) rectangle (37,24);
\fill[ink!38] (37,23) rectangle (38,24);
\fill[ink!38] (56,23) rectangle (57,24);
\fill[ink!38] (0,24) rectangle (11,25);
\fill[ink!38] (14,24) rectangle (19,25);
\fill[ink!38] (24,24) rectangle (25,25);
\fill[ink!38] (38,24) rectangle (39,25);
\fill[ink!38] (0,25) rectangle (6,26);
\fill[ink!38] (8,25) rectangle (11,26);
\fill[accent] (14,25) rectangle (15,26);
\fill[ink!38] (0,26) rectangle (6,27);
\fill[accent] (8,26) rectangle (9,27);
\fill[accent] (10,26) rectangle (11,27);
\fill[ink!38] (0,27) rectangle (6,28);
\fill[accent] (8,27) rectangle (9,28);
\fill[ink!38] (0,28) rectangle (6,29);
\fill[accent] (6,28) rectangle (7,29);
\fill[ink!38] (0,29) rectangle (8,30);
\fill[accent] (8,29) rectangle (9,30);
\fill[ink!38] (0,30) rectangle (14,31);
\fill[accent] (14,30) rectangle (15,31);
\fill[ink!38] (0,31) rectangle (14,32);
\fill[accent] (23,31) rectangle (24,32);
\fill[ink!38] (0,32) rectangle (8,33);
\fill[accent] (13,32) rectangle (14,33);
\fill[ink!38] (0,33) rectangle (4,34);
\fill[accent] (5,33) rectangle (6,34);
\fill[ink!38] (6,33) rectangle (8,34);
\fill[ink!38] (0,34) rectangle (4,35);
\fill[ink!38] (6,34) rectangle (8,35);
\fill[accent] (13,34) rectangle (14,35);
\fill[ink!38] (0,35) rectangle (4,36);
\fill[ink!38] (6,35) rectangle (8,36);
\fill[accent] (11,35) rectangle (12,36);
\fill[accent] (13,35) rectangle (14,36);
\fill[ink!38] (0,36) rectangle (4,37);
\fill[ink!38] (6,36) rectangle (8,37);
\fill[ink!38] (11,36) rectangle (14,37);
\fill[accent] (23,36) rectangle (24,37);
\fill[ink!38] (0,37) rectangle (8,38);
\fill[ink!38] (11,37) rectangle (14,38);
\fill[ink!38] (19,37) rectangle (24,38);
\fill[ink!38] (37,37) rectangle (38,38);
\fill[ink!38] (56,37) rectangle (57,38);
\fill[ink!38] (0,38) rectangle (11,39);
\fill[ink!38] (14,38) rectangle (19,39);
\fill[ink!38] (24,38) rectangle (25,39);
\fill[ink!38] (38,38) rectangle (39,39);
\fill[accent] (56,38) rectangle (57,39);
\fill[ink!38] (0,39) rectangle (6,40);
\fill[ink!38] (8,39) rectangle (11,40);
\fill[ink!38] (0,40) rectangle (3,41);
\fill[ink!38] (4,40) rectangle (6,41);
\fill[ink!38] (0,41) rectangle (6,42);
\fill[ink!38] (0,42) rectangle (3,43);
\fill[ink!38] (4,42) rectangle (6,43);
\fill[ink!38] (0,43) rectangle (3,44);
\fill[ink!38] (0,44) rectangle (4,45);
\fill[ink!38] (0,45) rectangle (4,46);
\fill[accent] (4,45) rectangle (5,46);
\fill[ink!38] (0,46) rectangle (4,47);
\fill[ink!38] (0,47) rectangle (8,48);
\fill[ink!38] (0,48) rectangle (4,49);
\fill[ink!38] (0,49) rectangle (4,50);
\fill[ink!38] (0,50) rectangle (4,51);
\fill[accent] (7,50) rectangle (8,51);
\fill[ink!38] (0,51) rectangle (2,52);
\fill[ink!38] (3,51) rectangle (4,52);
\fill[ink!38] (0,52) rectangle (4,53);
\fill[ink!38] (6,52) rectangle (8,53);
\fill[ink!38] (0,53) rectangle (2,54);
\fill[ink!38] (3,53) rectangle (4,54);
\fill[ink!38] (6,53) rectangle (8,54);
\fill[ink!38] (0,54) rectangle (2,55);
\fill[ink!38] (3,54) rectangle (4,55);
\fill[ink!38] (6,54) rectangle (8,55);
\fill[ink!38] (0,55) rectangle (4,56);
\fill[ink!38] (6,55) rectangle (8,56);
\fill[ink!38] (11,55) rectangle (14,56);
\fill[ink!38] (0,56) rectangle (8,57);
\fill[ink!38] (11,56) rectangle (14,57);
\fill[ink!38] (19,56) rectangle (24,57);
\fill[ink!38] (37,56) rectangle (38,57);
\fill[accent] (38,56) rectangle (39,57);
\fill[ink!38] (56,56) rectangle (57,57);
\fill[ink!38] (0,57) rectangle (3,58);
\fill[ink!38] (4,57) rectangle (6,58);
\fill[ink!38] (0,58) rectangle (3,59);
\fill[ink!38] (4,58) rectangle (6,59);
\fill[ink!38] (0,59) rectangle (3,60);
\fill[ink!38] (4,59) rectangle (6,60);
\fill[ink!38] (0,60) rectangle (1,61);
\fill[ink!38] (2,60) rectangle (3,61);
\fill[ink!38] (0,61) rectangle (3,62);
\fill[ink!38] (0,62) rectangle (2,63);
\fill[ink!38] (0,63) rectangle (3,64);
\fill[ink!38] (0,64) rectangle (2,65);
\fill[ink!38] (0,65) rectangle (2,66);
\fill[ink!38] (0,66) rectangle (2,67);
\fill[ink!38] (3,66) rectangle (4,67);
\fill[ink!38] (0,67) rectangle (2,68);
\fill[ink!38] (3,67) rectangle (4,68);
\fill[ink!38] (1,68) rectangle (2,69);
\fill[ink!38] (3,68) rectangle (4,69);
\fill[ink!38] (0,69) rectangle (2,70);
\fill[ink!38] (3,69) rectangle (4,70);
\fill[ink!38] (6,69) rectangle (8,70);
\fill[ink!38] (0,70) rectangle (2,71);
\fill[ink!38] (3,70) rectangle (4,71);
\fill[ink!38] (6,70) rectangle (8,71);
\fill[ink!38] (0,71) rectangle (2,72);
\fill[ink!38] (3,71) rectangle (4,72);
\fill[ink!38] (6,71) rectangle (8,72);
\fill[ink!38] (0,72) rectangle (6,73);
\fill[ink!38] (0,73) rectangle (3,74);
\fill[ink!38] (0,74) rectangle (2,75);
\fill[ink!38] (0,75) rectangle (2,76);
\fill[ink!38] (3,75) rectangle (4,76);
\fill[ink!38] (0,76) rectangle (4,77);
\fill[ink!38] (6,76) rectangle (8,77);
\node[above=5pt,font=\scriptsize] at (1.0,0) {$0$};
\node[left=5pt,font=\scriptsize] at (0,1.0) {$0$};
\node[above=2pt,font=\scriptsize] at (3.0,0) {$1$};
\node[left=2pt,font=\scriptsize] at (0,3.0) {$1$};
\draw[black!45,line width=.25pt] (2,0)--(2,77) (0,2)--(77,2);
\node[above=2pt,font=\scriptsize] at (6.0,0) {$2$};
\node[left=2pt,font=\scriptsize] at (0,6.0) {$2$};
\draw[black!45,line width=.25pt] (4,0)--(4,77) (0,4)--(77,4);
\node[above=2pt,font=\scriptsize] at (11.0,0) {$3$};
\node[left=2pt,font=\scriptsize] at (0,11.0) {$3$};
\draw[black!45,line width=.25pt] (8,0)--(8,77) (0,8)--(77,8);
\node[above=2pt,font=\scriptsize] at (19.0,0) {$4$};
\node[left=2pt,font=\scriptsize] at (0,19.0) {$4$};
\draw[black!45,line width=.25pt] (14,0)--(14,77) (0,14)--(77,14);
\node[above=2pt,font=\scriptsize] at (31.0,0) {$5$};
\node[left=2pt,font=\scriptsize] at (0,31.0) {$5$};
\draw[black!45,line width=.25pt] (24,0)--(24,77) (0,24)--(77,24);
\node[above=2pt,font=\scriptsize] at (47.5,0) {$6$};
\node[left=2pt,font=\scriptsize] at (0,47.5) {$6$};
\draw[black!45,line width=.25pt] (38,0)--(38,77) (0,38)--(77,38);
\node[above=2pt,font=\scriptsize] at (64.5,0) {$7$};
\node[left=2pt,font=\scriptsize] at (0,64.5) {$7$};
\draw[black!45,line width=.25pt] (57,0)--(57,77) (0,57)--(77,57);
\node[above=2pt,font=\scriptsize] at (74.5,0) {$8$};
\node[left=2pt,font=\scriptsize] at (0,74.5) {$8$};
\draw[black!45,line width=.25pt] (72,0)--(72,77) (0,72)--(77,72);

\draw[line width=.6pt] (0,0) rectangle (77,77);
\node[above=15pt] at (38.5,0) {$12-L_\nu$};
\node[rotate=90] at (-10,38.5) {$12-L_\lambda$};
\end{tikzpicture}
\caption{Exact support of the tensoring matrix $\bigl(g(\lambda,\mu,\nu)\bigr)_{\lambda,\nu}$ for $\mu=(4,3,2,2,1)$ at $n=12$, computed by the character formula \eqref{eq:ladder} with $k=0$ and three factors. Both axes list the $77$ partitions in increasing order of defect $12-L$ (lexicographic order on ties). White: the $4767$ positive entries. Blue: the $1098$ zeros explained by a Dvir inequality after permuting the three labels and conjugating two of them. Red: the remaining $64$ zeros, for example $\lambda=(6,6)$, $\nu=(2^6)$.}\label{fig:matrixsupport}
\end{figure}
\begin{conjecture}[Boundary of a typical tensor product]\label{boundaryconj}
For independently uniform $\lambda,\mu\vdash n$, we have
\[
 \frac{\max_{\nu:g(\lambda,\mu,\nu)=0}(n-L_\nu)}{\Delta}\longrightarrow 1
 \quad\text{in probability}.
\]
Here an empty maximum or a ratio with zero denominator is assigned the value zero; $\Prob(\Delta=0)\le 1/p(n)$.
\end{conjecture}
Dvir supplies the lower bound on the maximal defect; the conjecture asks whether any other vanishing mechanism penetrates significantly further into a typical tensor product. There are obstructions for individual pairs: if $\lambda_1>\mu_1+\mu_2$, then every two-row $\nu$ has $|\mu\cap\nu|\le\mu_1+\mu_2<\lambda_1$, so $g(\lambda,\mu,\nu)=0$ by the same Dvir bound in another layer. This includes the two-row diagram of maximal defect. The conjecture is therefore a statement about the distribution of pairs; no exponential bound on its failure probability is asserted. Figure~\ref{fig:matrixsupport} separates the two kinds of zeros for one full tensoring matrix: the two caps for the given pair explain $914$ entries and the remaining Dvir inequalities another $184$. This finite calculation illustrates the question and does not test the conjecture asymptotically. The uniform-partition limit shape and its Gaussian fluctuations \cite{Pittel} suggest $\Delta=\Theta_{\Prob}(n^{3/4})$: the typical fluctuation in column height is of order $n^{1/4}$ over a horizontal scale $\sqrt n$. More precisely, writing $M_n=\#\{\nu:g(\lambda,\mu,\nu)=0\}$, the conjecture together with $\Delta\to\infty$, $\Delta=o_{\Prob}(n)$ gives, by Hardy--Ramanujan,
\[
 \log(1+M_n)\sim \pi\sqrt{2\Delta/3}\quad\text{in probability}.
\]
Indeed the Dvir caps give the lower bound, while the conjecture confines all zeros to two caps of defect at most $(1+\eps)\Delta$ with high probability for each fixed $\eps>0$. A joint overlap-area fluctuation theorem would then identify a limiting law for $n^{-3/8}\log(1+M_n)$ in terms of Gaussian diagram fluctuations. The corresponding constructive question asks for one rule covering every output beyond $(1+\eps)\Delta$ for almost every uniform input pair. Unlike the fixed margin in Theorem~\ref{thm:slices}, this margin depends on the actual diagrams and is predicted to be sublinear.

\subsection{Optimal positive counting}
Let $Z_n$ count all ordered vanishing Kronecker triples. Theorem~\ref{thm:main} gives a domain whose exceptional fraction among all triples tends to zero. Since a strictly positive domain must omit every zero, the zero population gives a sharper intrinsic benchmark.
\begin{conjecture}[Optimal counting]\label{optimalconj}
There is a polynomial-time decidable domain $\mathcal D$ of strictly positive Kronecker coefficients and a uniform polynomial-time witness predicate counting $g\,\one_{\mathcal D}$ such that, with $\mathcal D_n=\mathcal D\cap\calP_n^3$,
\[
 p(n)^3-|\mathcal D_n|\sim Z_n.
\]
\end{conjecture}
Equivalently, the number of uncovered positive triples is $o(Z_n)$. This would give an asymptotically optimal positive counting rule in the polynomial-witness sense, without asserting a rule for every coefficient. A first quantitative goal remains an exceptional fraction $e^{-c\sqrt n}$ under uniform counting, both for Kronecker coefficients and for simultaneous fixed-inner-degree plethysm.

There is a structural limitation to Cartesian domains. If $\calA_n$ has density tending to one and $g>0$ throughout $\calA_n^3$, choose $\mu\in\calA_n$ with $\mu_1=o(n)$. Every $\lambda$ with $2\lambda_1>n+\mu_1$ satisfies $|\lambda\cap\mu|\le n-\lambda_1+\mu_1<\lambda_1$, so $g(\lambda,\mu,\lambda)=0$. Appending a row of size $n/2+o(n)$ to arbitrary tails of the remaining size forces $|\calP_n\setminus\calA_n|\ge p(n)^{1/\sqrt2-o(1)}$. Thus any such cube omits at least $p(n)^{2+1/\sqrt2-o(1)}$ triples. If $Z_n$ has a smaller entropy exponent, optimal counting requires a joint domain. Determining the size of $Z_n$ is therefore relevant to the design of counting rules themselves; an optimal rule need not decide positivity on every input.

\subsection{Cancellation on the original tableaux}
Writing $T(a;\lambda,\mu)=\sum_{\eta_i\vdash a_i}c^\lambda_{\eta_1,\ldots,\eta_r}c^\mu_{\eta_1,\ldots,\eta_r}$ for paired chains of Littlewood--Richardson tableaux, with negative $a_i$ giving zero, Jacobi--Trudi and Frobenius reciprocity give
\[
 g(\lambda,\mu,\nu)=\sum_{\sigma\in S_r}\sgn(\sigma)\,T((\nu_i-i+\sigma(i))_{i=1}^r;\lambda,\mu),\quad r=\ell(\nu).
\]
Proposition~\ref{prop:giambellicancel} removes all signs from one Giambelli layer of the parity-constrained incidence arrays, and Proposition~\ref{prop:multishift} removes the hook shifts of a second layer and those of further layers away from the anchor blocks. What remains are the permutation signs $\sgn(\sigma_m)$, which the free-endpoint toggles do not change, and the blocked hook shifts of the further layers, as in Example~\ref{ex:signedkron}. Can cancellations respecting several layers, or an efficient sign-reversing involution on the paired Littlewood--Richardson multitableaux above, give a positive rule on a density-one domain? See \cite{HW} for a related crystal/bitableau framework. Theorem~\ref{ribbonpacking} gives such cancellation on original ribbon objects for integral character sums; Theorem~\ref{thm:growth} supplies a branching-compatible correspondence for Kronecker witnesses. A direct Littlewood--Richardson rule would go further by acting on the signed multitableaux themselves. There is an obstruction to demanding literal layer symmetry on all inputs: for $\lambda=\mu$, the signed count of objects fixed by interchange of the two tableau chains equals $g^+(\lambda,\nu)-g^-(\lambda,\nu)$ by the trace of interchange on Young-subgroup invariant spaces. A complete sign-reversing involution commuting with interchange would force this difference to be nonnegative. For nonlinear $S^\lambda$ it is negative for some $\nu$: otherwise $\sigma\mapsto\chi^\lambda(\sigma^2)$ would be a character on which all transpositions act trivially (their trace equals its dimension). Transpositions generate $S_n$, so $\chi^\lambda(\sigma^2)=f^\lambda$ for every $\sigma$; every square, in particular every three-cycle, acts trivially on $S^\lambda$, forcing $f^\lambda=1$. Hence a universal tableau pairing would have to accommodate this asymmetry. Exact polynomial-time evaluation on the bulk domains also remains open: a small relative error at factorial scale leaves many possible integers, and the integral refinement counts the corresponding witnesses without summing their contributions.

\paragraph{Restriction problems.} We expect the method to extend to restriction multiplicities. It needs only a signed class-sum expansion, local evaluation of its terms and a computable dominant term, and restriction coefficients have such an expansion; for $\mathrm{GL}_n\downarrow S_n$, for instance,
\[
 r^\mu_\lambda=[S^\mu:V_\lambda\downarrow_{S_n}]=\sum_{\rho\vdash n}\frac{\chi^\mu(\rho)\,s_\lambda(\xi_\rho)}{z_\rho},
\]
with $\xi_\rho$ the eigenvalues of a permutation of type $\rho$. The wreath-product and centralizer cases of Theorem~\ref{thm:pleth} and Corollary~\ref{cor:refinedrowsums} are first instances.

\paragraph{Reduced Kronecker coefficients.} Every Kronecker coefficient is a reduced Kronecker coefficient $\bar g(\lambda,\mu,\nu)$ of larger labels \cite{IkPa}, so the reduced problem is at least as hard. The generating series $\sum\bar g(\lambda,\mu,\nu)\,s_\lambda(X)s_\mu(Y)s_\nu(Z)=\sigma[XYZ+XY+XZ+YZ]$ \cite{BRR} adds three pair sectors to the triple sector of the Kronecker sum. For $|\lambda|=|\mu|=|\nu|=n$ the pair sectors have a common degree $d$ and the triple sector has degree $n-2d$. If $K$ takes the value $d$ with probability proportional to $1/(d!^3(n-2d)!)$, the shift $d\mapsto d+r$ gives $\mathbb E[(K)_r^3]=\mathbb E[(n-2K)_{2r}]\le n^{2r}$, so the pair degrees grow at rate $n^{2/3}$ per letter, the decay that two constrained characters supply under \eqref{budget}. We therefore expect the single-character route of Section~\ref{sec:tensors} to extend to almost all reduced coefficients, but have not carried out the refinement.

}
\Needspace{16\baselineskip}
\section*{Acknowledgments and AI statement}
The ideas here are heavily influenced by the work of Piotr \'Sniady and by the asymptotic representation theory developed by Philippe Biane, Valentin F\'eray, Sergei Kerov and Grigori Olshanski: approximate character factorization, character fluctuations and connected-component expansions shaped the approach. We are grateful to Igor Pak, whose formulation of combinatorial interpretations frames the paper, and to him and Greta Panova for the conjectures it addresses.

The original research direction was proposed by the author: to use asymptotic character estimates to obtain exact combinatorial rules for Stanley's problems on Kronecker coefficients and plethysm, initially on growing families of partitions. Earlier work had yielded proved rules on families of partitions whose relative sizes decreased with rank, as well as candidate rules that appeared to have much wider applicability but for which a general proof remained elusive. Drawing on the results, methods and insights accumulated in our earlier research on character asymptotics, computation and probability, GPT-6.3 found the key construction: isolate a computable positive part of the character expansion, control the signed remainder, and refine the rational contributions into locally computable integer corrections. The models ran at high reasoning effort. Given the same prompt, GPT-6.2 reached a deterministic approximation but no exact counting rule; GPT-6.3, which had our earlier analytic results in its working context, could concentrate on the rounding problem that the integer corrections resolve. The first version gave a rule on a Cartesian cube with exceptional fraction $\exp(-\Omega(n^{1/200}))$. Subsequent work with GPT-6.3 and GPT-6.2 improved the exponent to $1/6$, established content-free geometric domains and obtained the Plancherel regimes with uniform exceptional-set exponents $1/4$ and $1/2$. The approach also led to the unrestricted row-sum rule, simultaneous plethysm counting, and the computational and tableau-theoretic results of this paper.

The author directed the investigation, determined which results and approaches to pursue, and participated extensively in writing and revising every section, with particular attention to mathematical exposition, organization and coherence. Several AI models contributed to the development of the proofs, their subsequent audits, and computational verification of individual identities and finite cases. The author takes responsibility for the final statements and presentation.

\end{document}